\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,hmargin=0.80in,vmargin=0.78in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,esint,enumitem}
\usepackage{comment,placeins,needspace,tabularx,longtable}
\usepackage[dvipsnames]{xcolor}
\usepackage{amsmath,amssymb,mathtools,amsthm,booktabs,array,microtype,bm}
\microtypesetup{expansion=false}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,backref=page,linktoc=all,bookmarksdepth=3,pdfborder={0 0 0}]{hyperref}
\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\hypersetup{pdftitle={Sharp product Sobolev regularity and critical estimates for multilinear Fourier multiplier operators},pdfsubject={Multilinear harmonic analysis},pdfauthor={Xi Cen}}
\makeatletter
\g@addto@macro\normalsize{%
  \setlength{\abovedisplayskip}{3.5pt plus 1.5pt minus 1pt}%
  \setlength{\belowdisplayskip}{3.5pt plus 1.5pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{2pt plus 1pt}%
  \setlength{\belowdisplayshortskip}{2.5pt plus 1pt minus 1pt}%
  \setlength{\jot}{2.5pt}%
}
\makeatother
\allowdisplaybreaks[4]
\newcommand{\proofcase}[2]{\par\smallskip\noindent{\bfseries\boldmath Case #1. #2.}\enspace\ignorespaces}
\newcommand{\passage}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\proofdirection}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}{Open Problem}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\N}{\mathbb N_0}
\newcommand{\norm}[1]{\lVert #1\rVert}\newcommand{\supp}{\operatorname{supp}}
\newcommand{\E}{\mathbb E}\newcommand{\va}{\vec a}\newcommand{\vk}{\vec k}\newcommand{\vu}{\vec u}
\newcommand{\M}{\mathcal M}\newcommand{\RF}{\mathcal R_r}

\title[Sharp product Sobolev regularity]{Sharp product Sobolev regularity and critical estimates for multilinear Fourier multiplier operators}
\author[X. Cen]{Xi Cen}
\address{Xi Cen, School of Science, China University of Mining and Technology-Beijing, Beijing 100083, \mbox{People's Republic of China}}
\email{xicenmath@gmail.com}
\date{}
\renewcommand{\eqref}[1]{\textup{\hyperref[#1]{(\ref*{#1})}}}
\DeclareRobustCommand{\Eqref}[1]{\eqref{#1}}
\DeclareRobustCommand{\Thmref}[1]{\mbox{\hyperref[#1]{Theorem~\ref*{#1}}}}
\DeclareRobustCommand{\ThmPartref}[2]{\mbox{\hyperref[#1]{Theorem~\ref*{#1}\textup{(#2)}}}}
\DeclareRobustCommand{\Lemref}[1]{\mbox{\hyperref[#1]{Lemma~\ref*{#1}}}}
\DeclareRobustCommand{\Propref}[1]{\mbox{\hyperref[#1]{Proposition~\ref*{#1}}}}
\DeclareRobustCommand{\PropPartref}[2]{\mbox{\hyperref[#1]{Proposition~\ref*{#1}\textup{(#2)}}}}
\DeclareRobustCommand{\Corref}[1]{\mbox{\hyperref[#1]{Corollary~\ref*{#1}}}}
\DeclareRobustCommand{\Remref}[1]{\mbox{\hyperref[#1]{Remark~\ref*{#1}}}}
\DeclareRobustCommand{\Probref}[1]{\mbox{\hyperref[#1]{Open Problem~\ref*{#1}}}}
\DeclareRobustCommand{\Secref}[1]{\mbox{\hyperref[#1]{Section~\ref*{#1}}}}
\renewcommand*{\backref}[1]{}

\renewcommand*{\backrefalt}[4]{\ifnum#1>0\space{\footnotesize\color{blue}#2}\fi}
\DeclareRobustCommand{\Subsecref}[1]{\mbox{\hyperref[#1]{Subsection~\ref*{#1}}}}
\DeclareRobustCommand{\Subsubsecref}[1]{\mbox{\hyperref[#1]{Section~\ref*{#1}}}}
\makeatletter
\DeclareRobustCommand{\Fullcite}[2][]{%
  \hyper@linkstart{cite}{cite.#2}%
  \begingroup
    \def\hyper@@link[##1]##2##3##4{##4}%
    \if\relax\detokenize{#1}\relax\cite{#2}\else\cite[#1]{#2}\fi
  \endgroup
  \hyper@linkend}
\DeclareRobustCommand{\Groupcite}[1]{{\color{blue}\cite{#1}}}
\makeatother
\makeatletter
\renewcommand\l@section{\@tocline{1}{.05em}{0pt}{}{\bfseries}}
\renewcommand\l@subsection{\@tocline{2}{0pt}{1.5pc}{5pc}{}}
\renewcommand\l@subsubsection{\@tocline{3}{0pt}{3pc}{5.5pc}{}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {.85\baselineskip plus .2\baselineskip minus .1\baselineskip}%
  {.22\baselineskip}%
  {\normalfont\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {.6\baselineskip plus .2\baselineskip minus .1\baselineskip}%
  {.14\baselineskip}%
  {\normalfont\bfseries}}
\makeatother
\begin{document}
\begin{abstract}
Let $m,d\in\mathbb N$ with $m\geq2$, $2<r<\infty$, $s_i\geq0$, $0<p_i\leq\infty$, and $0<1/p=\sum_i1/p_i<\infty$. Answering a question of Grafakos and Park~\Fullcite[Trans. Amer. Math. Soc., 2021]{GP}, we prove that the uniform product Sobolev estimate for $\norm{T_\sigma(\vec f)}_p$ on $f_i\in\mathcal S\cap H^{p_i}$ holds if and only if
\[
 s_i/{d}>\max\{1/r,1/2-1/p_i\}\quad(1\leq i\leq m)
 \quad\text{and}\quad
 \textstyle\sum_{i=1}^m\big(\max\{1/p_i,1/2\}-s_i/{d}\big)_+<1/2.
\]
Here $t_+=\max\{t,0\}$. Strong and weak product Sobolev norms give the same criterion. If every $p_i$ is finite, boundedness extends by density to $\prod_{i=1}^m H^{p_i}$. At infinite exponents we use Schwartz tests with the $L^\infty$ norm. For each $0<S<m{d}/2$, the isotropic Lorentz--Sobolev estimate of Grafakos and Park~\Fullcite[Ann. Mat. Pura Appl., 2022]{GPL} fails even in weak type for a suitable Banach tuple. For $p_i=2$, let ${d}/r<s_i^0<{d}/2$ and $\sum_i s_i^0=(m-1){d}/2$. Along $s_i=s_i^0+\varepsilon/m$, the best product Sobolev constant is comparable to $\varepsilon^{-(m-1)/2}$ as $\varepsilon\downarrow0$. At $\varepsilon=0$ the largest Besov fine index is $2/m$ and the logarithmic square-function bound holds exactly for $\beta>(m-1)/2$.
\end{abstract}
\maketitle
\vspace{-1.35\baselineskip}
{\setlength{\parskip}{0pt}
\renewcommand{\contentsname}{Contents}
\renewcommand{\Propref}[1]{Proposition~\ref*{#1}}
\renewcommand{\Thmref}[1]{Theorem~\ref*{#1}}
\renewcommand{\Lemref}[1]{Lemma~\ref*{#1}}
\renewcommand{\Corref}[1]{Corollary~\ref*{#1}}
\renewcommand{\Remref}[1]{Remark~\ref*{#1}}
\renewcommand{\Probref}[1]{Open Problem~\ref*{#1}}
\renewcommand{\Eqref}[1]{\textup{(\ref*{#1})}}
\tableofcontents}
\section{Introduction}\label{sec:intro}
\subsection{Background and motivations}\label{subsec:background}
How should regularity be distributed among the frequency variables of a multilinear multiplier, and what happens at the limiting orders? We determine the admissible product regularities for $r>2$, use the same obstructions to study the isotropic Lorentz--Sobolev estimate, and quantify the limiting behavior at the $(L^2)^m$ point.

Write $\Z$ for the integers, $\mathbb N=\{1,2,\ldots\}$, and $\N=\{0,1,\ldots\}$. For the definitions below let $m,d\in\mathbb N$. We assume $m\geq2$ in the main results and their proofs unless explicitly stated otherwise. Let $\sigma\colon(\R^{d})^m\to\mathbb C$ be bounded and measurable.
For $\vec f=(f_1,\ldots,f_m)\in\mathcal S(\R^{d})^m$ and $x\in\R^{d}$, define the multilinear Fourier multiplier operator
\begin{equation}\label{eq:operator}
 T_\sigma(f_1,\ldots,f_m)(x)\coloneqq
 \int_{(\R^{d})^m}\sigma(\vec\xi)\prod_{i=1}^m\widehat f_i(\xi_i)
 e^{2\pi i x\cdot(\xi_1+\cdots+\xi_m)}\,\mathrm d\vec\xi,
\end{equation}
where $\vec\xi=(\xi_1,\ldots,\xi_m)\in(\R^{d})^m$, $\mathrm d\vec\xi=\mathrm d\xi_1\cdots\mathrm d\xi_m$, and $\widehat f(\xi)=\int_{\R^{d}}f(x)e^{-2\pi i x\cdot\xi}\,\mathrm dx$. Fix $\psi\in C_c^\infty((\R^{d})^m)$ supported in $\{1/2\leq|\vec\xi|\leq2\}$ with $\sum_{j\in\Z}\psi(2^{-j}\vec\xi)=1$ for $\vec\xi\ne0$. For $1<r<\infty$ and $\vec s=(s_1,\ldots,s_m)\in[0,\infty)^m$, the product Sobolev norm is
\begin{equation}\label{eq:sobdef}
 \norm v_{L^r_{\vec s}}\coloneqq
 \left\|\prod_{i=1}^m(I-\Delta_{\xi_i})^{s_i/2}v\right\|_{L^r((\R^{d})^m)}.
\end{equation}
We write $L^{r,\infty}_{\vec s}$ when the differentiated function in \eqref{eq:sobdef} is measured in weak $L^r$. Here $\Delta_{\xi_i}$ is the Laplacian in $\xi_i$. For $0<q<\infty$ we use $\|h\|_{q,\infty}=\sup_{\lambda>0}\lambda|\{|h|>\lambda\}|^{1/q}$. The uniform dyadic product Sobolev norm of $\sigma$ is $\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}$, with $L^{r,\infty}_{\vec s}$ in the weak case. More generally, localization in a symbol quasi-norm $\mathcal N$ refers to the quantities $\mathcal N(\sigma(2^j\cdot)\psi)$ for $j\in\Z$.
Let $0<p_i\leq\infty$ and $0<1/p=\sum_{i=1}^m1/p_i<\infty$, with $1/\infty=0$. Write $t_+=\max\{t,0\}$. We use the real Hardy space $H^q$ for $0<q\leq1$ and $H^q=L^q$ for $1<q\leq\infty$.

For $m=3$ and $\sigma(\xi_1,\xi_2,\xi_3)=\tau(\xi_1,\xi_2)\chi(\xi_3)$, we have $T_\sigma(\vec f)=T_\tau(f_1,f_2)T_\chi f_3$. This motivates the subset restriction $s_1+s_2>{d}/2$ for the general estimate on $(L^2)^3$, independently of $s_3$ (\Thmref{thm:local}).

In 1960 H\"ormander~\Fullcite{Hor} proved the linear $L^p$ multiplier theorem under uniform dyadic $L^2$ Sobolev regularity of order greater than ${d}/2$. Calder\'on and Torchinsky~\Fullcite{CT} extended the theory to $L^r$ regularity and Hardy spaces in 1977. For multilinear operators (Coifman and Meyer~\Fullcite{CM}, 1978), one distinguishes an isotropic order $S$ on $\R^{m{d}}$ from the separate orders in \eqref{eq:sobdef}.

Tomita~\Fullcite{Tomita} (2010) proved sufficiency of $S>m{d}/2$ for $r=2$ and $1<p_i,p<\infty$. Grafakos and Si~\Fullcite{GS} (2012) obtained the condition $S>m{d}/r$ for $1<r\leq2$ in the exponent range given in \hyperref[tab:history]{Table~\ref*{tab:history}}.

Miyachi and Tomita~\Fullcite{MT} (2013) exhibited the joint restriction on $s_1+s_2$ in addition to individual bounds. The subsequent works~\Groupcite{GMT,GN,GMNT} (2013--2017) established the product criterion for $r=2$.

Grafakos, He, and Honz\'ik~\Fullcite[Theorem~2]{GHH} (2018) obtained the necessary isotropic condition for finite domain exponents
\begin{equation}\label{eq:isothreshold}
 S\geq S_*\coloneqq\max\{m{d}/r,(m-1){d}/2\}.
\end{equation}
The first term comes from concentration, and the second from counting sums of lattice frequencies. Fujita and Tomita~\Fullcite{FT} (2018) obtained weighted estimates under a product Besov condition of order ${d}/2$.

Grafakos, He, Nguyen, and Yan~\Fullcite{GHNY} (2019) obtained product estimates for a restricted Lebesgue range. Grafakos and Park~\Fullcite{GP} (2021) characterized boundedness on products of Hardy spaces for $1<r\leq2$, and left sufficiency open for $r>2$.

Park~\Fullcite{ParkEnd} (2022) treated equality in the subset conditions at $r=2$. In the same year, Grafakos and Park~\Fullcite{GPL} proved the isotropic estimate with $L^{m{d}/S,1}$ derivatives for $m{d}/2<S<m{d}$ and asked whether the estimate persists at lower orders.

In 2023 Grafakos, He, Honz\'ik, and Park~\Fullcite[Theorem~1.3]{GHHP} proved that $S>S_*$ suffices for the isotropic estimate on $m$ copies of $L^2$. For $S=\sum_{i=1}^m s_i$, the comparison in~\Fullcite{GP} gives
\begin{equation}\label{eq:isoembed}
 \norm{v}_{L^r_{\vec s}}\lesssim
 \norm{(I-\Delta_{\vec\xi})^{S/2}v}_{L^r((\R^{d})^m)},\qquad 1<r<\infty.
\end{equation}
By \eqref{eq:isoembed} and \eqref{eq:isothreshold}, the product estimate on $(L^2)^m$ requires $\sum_{i=1}^m s_i\geq S_*$. The example in \Remref{rem:originalrange} shows why a condition on the total order alone is insufficient.
\hyperref[tab:history]{Table~\ref*{tab:history}} concerns a single dilation of all variables. For separate dilations see~\Fullcite{CHLPZ}, and for dilates of one kernel see~\Fullcite{DPS}.

\begin{table}[!ht]
\centering
\caption{Isotropic and product Sobolev conditions for multilinear Fourier multiplier operators.}\label{tab:history}
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{.397\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Year & Reference & Range and conclusion\\
\midrule
\multicolumn{3}{@{}l}{\textit{One order $S$ on $\R^{m{d}}$}}\\[2pt]
2010 & Tomita~\Fullcite{Tomita} & $r=2$, $1<p_i,p<\infty$. Sufficiency of $S>m{d}/2$.\\[2pt]
2012 & Grafakos--Si~\Fullcite{GS} & $1<r\leq2$, $S>m{d}/r$. Sufficiency for $r-\delta<p_i<\infty$ with some $0<\delta\leq r-1$.\\[2pt]
2018 & Grafakos--He--Honz\'ik~\Fullcite{GHH} & For finite $p_i$, necessity of $S\geq S_*$. For $m=2$ and $p_1=p_2=2$, sufficiency of $S>S_*$.\\[2pt]
2022 & Grafakos--Park~\Fullcite{GPL} & $m{d}/2<S<m{d}$. Critical Lorentz--Sobolev estimate in a range including $1<p_i,p<\infty$. Lower orders: \Probref{prob:lorentz}.\\[2pt]
2023 & Grafakos--He--Honz\'ik--Park~\Fullcite{GHHP} & $p_i=2$. Sufficiency of $S>S_*$ for all $m$.\\
\midrule
\multicolumn{3}{@{}l}{\textit{Separate orders $s_i$ in the variables $\xi_i$}}\\[2pt]
2013 & Miyachi--Tomita~\Fullcite{MT} & $m=2$, $r=2$. Conditions on $s_1$, $s_2$, and $s_1+s_2$.\\[2pt]
2013 & Grafakos--Miyachi--Tomita~\Fullcite{GMT} & $r=2$, $s_i>{d}/2$. Boundedness from $L^2\times L^\infty\times\cdots\times L^\infty$ to $L^2$.\\[2pt]
2016 & Grafakos--Nguyen~\Fullcite{GN} & $r=2$. Hardy space estimates for $0<p_i\leq1$.\\[2pt]
2017 & Grafakos--Miyachi--Nguyen--Tomita~\Fullcite{GMNT} & $r=2$. Sufficiency of \eqref{eq:GPconditions} for $0<p_i\leq\infty$ and $p<\infty$.\\[2pt]
2019 & Grafakos--He--Nguyen--Yan~\Fullcite{GHNY} & $1\leq r\leq2$, $1<p_i<\infty$. Sufficiency for $s_i>{d}/r$ and $\min_{1\leq i\leq m} p_i>\max_{1\leq i\leq m} {d}/s_i$.\\[2pt]
2021 & Grafakos--Park~\Fullcite{GP} & Conditions \eqref{eq:GPconditions} characterize boundedness for $1<r\leq2$ and remain necessary for $r>2$.\\[2pt]
2022 & Park~\Fullcite{ParkEnd} & $r=2$. Failure at a subset endpoint in \eqref{eq:GPconditions}.\\
\midrule
\multicolumn{3}{@{}l}{\textit{Results of the present paper}}\\[2pt]
\multicolumn{2}{@{}l}{\Thmref{thm:local} and \Corref{cor:originalprecise}} & Exact product criterion for $r>2$, including weak $L^r$ sufficiency and fixed strong-norm counterexamples at the excluded orders.\\[2pt]
\multicolumn{2}{@{}l}{\Thmref{thm:isotropic}} & Weak-type failure for suitable Banach tuples at every $0<S<m{d}/2$. Partial exclusion outside the convex hull, with strong-type failure at the boundary in \eqref{eq:lorentzoutside}.\\[2pt]
\multicolumn{2}{@{}l}{\Thmref{thm:sobolevgrowth} and \Thmref{thm:jointbesov}} & $p_i=2$. Sharp growth above the critical total order and optimal summability at equality.\\
\bottomrule
\end{tabularx}
\par\smallskip
\begin{minipage}{\linewidth}\small
Here $S_*=\max\{m{d}/r,(m-1){d}/2\}$ and $1/p=\sum_{i=1}^m1/p_i$.
\end{minipage}
\end{table}
\FloatBarrier

\subsection{The original problems and main results}\label{subsec:mainresults}
\subsubsection{The product Sobolev criterion}\label{subsubsec:gp}
For $1<r\leq2$, Grafakos and Park~\Fullcite[Theorem~1.1]{GP} proved that the uniform product Sobolev estimate holds precisely under the conditions
\begin{equation}\label{eq:GPconditions}
 \begin{cases}
 s_i>{d}/r &\text{for }1\leq i\leq m,\\
 \displaystyle\sum_{i\in I}\left(\frac{s_i}{{d}}-\frac1{p_i}\right)>-\frac1{r'}
 &\text{for every }\varnothing\ne I\subseteq\{1,\ldots,m\},
 \end{cases}
\end{equation}
where $1/r+1/r'=1$. Grafakos and Park~\Fullcite[Propositions~1.2 and~1.3]{GP} established necessity also for $r>2$.
\begin{problem}[{Grafakos and Park~\Fullcite[Section~10, (1.7) $\Rightarrow$ (1.8)]{GP}}]\label{prob:original}
For $2<r<\infty$, do the conditions in \eqref{eq:GPconditions} imply
\begin{equation}\label{eq:general}
 \norm{T_\sigma(\vec f)}_p
 \lesssim \left(\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}\right)\prod_{i=1}^m\norm{f_i}_{H^{p_i}}
\end{equation}
uniformly for all bounded measurable multipliers $\sigma$ with $\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\infty$ and all $f_i\in\mathcal S\cap H^{p_i}$?
\end{problem}
For $r>2$, the subset thresholds in \eqref{eq:GPconditions} can fall below the necessary isotropic order in \eqref{eq:isothreshold}. The sharp replacement below answers \Probref{prob:original} and describes its boundary.
Write $C_0((\R^{d})^m)$ for the continuous functions vanishing at infinity.
\begin{theorem}\leavevmode\label{thm:local}
Let $m,d\in\mathbb N$ with $m\geq2$, $2<r<\infty$, $\vec s\in[0,\infty)^m$, $0<p_i\leq\infty$, and $0<1/p=\sum_{i=1}^m1/p_i<\infty$. Then the following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item The orders satisfy
\begin{equation}\label{eq:local}
 \frac{s_i}{{d}}>\max\left\{\frac1r,\frac12-\frac1{p_i}\right\}\quad(1\leq i\leq m)
 \quad\text{and}\quad
 \sum_{l=1}^m\left(\max\left\{\frac1{p_l},\frac12\right\}-\frac{s_l}{{d}}\right)_+<\frac12.
\end{equation}
\item The estimate with a weak product Sobolev norm of the multiplier
\begin{equation}\label{eq:mainweak}
 \norm{T_\sigma(\vec f)}_p\lesssim
 \left(\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^{r,\infty}_{\vec s}}\right)\prod_{i=1}^m\norm{f_i}_{H^{p_i}}
\end{equation}
holds uniformly for bounded measurable $\sigma$ with $\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^{r,\infty}_{\vec s}}<\infty$ and all $f_i\in\mathcal S\cap H^{p_i}$.
\item Estimate \eqref{eq:general} holds uniformly for bounded measurable $\sigma$ with $\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\infty$ and all $f_i\in\mathcal S\cap H^{p_i}$.
\item For each bounded measurable $\sigma$ with $\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\infty$, there is a constant $C_\sigma<\infty$ such that
\[
 \norm{T_\sigma(\vec f)}_p\leq C_\sigma\prod_{i=1}^m\norm{f_i}_{H^{p_i}}
 \qquad(f_i\in\mathcal S\cap H^{p_i},\ 1\leq i\leq m).
\]
\end{enumerate}
In \textup{(ii)}--\textup{(iv)} we use Schwartz tests, with the $L^\infty$ norm at each infinite exponent. If all $p_i<\infty$, the estimates give a unique bounded extension from $\prod_{i=1}^m H^{p_i}$ to $L^p$.
If \eqref{eq:local} fails, there exist a single multiplier $\sigma\in C^\infty\cap C_0$ and tuples $\vec g_k$ with $g_{i,k}\in\mathcal S\cap H^{p_i}$ and $\norm{g_{i,k}}_{H^{p_i}}=1$ for every $i,k$ such that
\begin{equation}\label{eq:mainfixedsum}
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\infty
 \quad\text{and}\quad
 \norm{T_\sigma(\vec g_k)}_p\longrightarrow\infty.
\end{equation}
\end{theorem}

Writing $v_i\coloneqq\max\{1/p_i,1/2\}$, the positive-part inequality in \eqref{eq:local} is equivalent to
\begin{equation}\label{eq:subsetreader}
 \sum_{i\in I}\frac{s_i}{{d}}>\sum_{i\in I}\max\{1/p_i,1/2\}-\frac12
 \qquad(\varnothing\ne I\subseteq\{1,\ldots,m\}).
\end{equation}
The maximum of the subset deficits, including the empty subset, is the positive-part sum in \eqref{eq:local}. The singleton cases of \eqref{eq:subsetreader} and the first inequality in \eqref{eq:local} give $s_i/{d}>\max\{1/r,|1/p_i-1/2|\}$.
\begin{corollary}\label{cor:originalprecise}
Fix $2<r<\infty$ and $0<p_i\leq\infty$ with $\sum_{i=1}^m1/p_i>0$. Then the implication \eqref{eq:GPconditions} $\Rightarrow$ \eqref{eq:general} holds for every $\vec s$ if and only if
\begin{align}
 \max_{1\leq i\leq m}(1/2-1/p_i)&\leq1/r,\label{eq:originalprecisehigh}\\
 \text{and}\quad \sum_{i=1}^m\max\{1/p_i,1/2\}&\leq m/r+1/2.\label{eq:originalprecise}
\end{align}
If either condition fails, there exist orders satisfying \eqref{eq:GPconditions} and a multiplier $\sigma\in C^\infty\cap C_0$ satisfying \eqref{eq:mainfixedsum} with $L^{p,\infty}$ in place of $L^p$.
\end{corollary}
\begin{remark}[Comparison with the product criterion of Grafakos and Park]\label{rem:exactranges}\label{rem:originalrange}
Relative to \eqref{eq:GPconditions}, the subset threshold increases by
\[
 1/2-1/r+\sum_{i\in I}(1/2-1/p_i)_+.
\]
Together with the individual bounds, this gives the sharp criterion for every $L^r\hookrightarrow X\hookrightarrow L^{r,\infty}$ in \eqref{eq:sobdef}. For $p_i=2$, \Corref{cor:originalprecise} recovers the original implication exactly for $2<r\leq2m/(m-1)$. Above this range, equal orders $s_i=(m-1){d}/(2m)$ satisfy \eqref{eq:GPconditions} but fail even weak type. For $p_i=2$, the estimate
\begin{equation}\label{eq:main}
 \norm{T_\sigma}_{(L^2)^m\to L^{2/m}}\lesssim\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^{r,\infty}_{\vec s}}
\end{equation}
holds precisely when
\begin{equation}\label{eq:conditions}
 s_i>{d}/r\ (1\leq i\leq m)\quad\text{and}\quad\sum_{i\in I}s_i>(|I|-1){d}/2\quad(2\leq |I|\leq m).
\end{equation}
For equal orders $s_i=s$, \eqref{eq:conditions} reduces to
\begin{equation}\label{eq:equalorders}
 \eqref{eq:main}\quad\Longleftrightarrow\quad s>{d}\max\{1/r,(m-1)/(2m)\}.
\end{equation}
For $m=2$ and $r=4$, this includes $s=3{d}/8$. Unlike the isotropic criterion, \eqref{eq:conditions} also controls every proper subset.
\end{remark}
\begin{remark}[Sharpness at equality]\label{rem:boundary}
Park~\cite{ParkEnd} proved failure at a subset endpoint for $r=2$. For $r>2$, failure of the first inequality in \eqref{eq:local} or a strict violation of \eqref{eq:subsetreader} rules out even weak type. Suppose the first inequality holds and write $S_I=\sum_{i\in I}s_i/{d}$, $D_I=\sum_{i\in I}(1/p_i-1/2)_+$, and $J_I=(|I|-1)/2+D_I$. At $S_I=J_I$ there exist a fixed smooth symbol $\sigma$ with summable strong Sobolev norms and tuples $\vec g_k$ with $g_{i,k}\in\mathcal S\cap H^{p_i}$ and $\norm{g_{i,k}}_{H^{p_i}}=1$ for every $i,k$, satisfying
\[
 \norm{T_\sigma(\vec g_k)}_Y\longrightarrow\infty\quad\text{and}\quad
 Y=\begin{cases}
 L^{p,\infty},&D_I=0\ \text{or some }p_i=\infty\ (i\in I),\\
 L^p,&D_I>0\ \text{and all }p_i<\infty\ (i\in I).
 \end{cases}
\]
When all exponents are finite and the only violations are equalities with $D_I>0$, the weak-type question remains undecided here.
\end{remark}
\begin{remark}[Optimal regularity increments]\label{rem:compensation}\label{rem:distribution}
Fix $2<r<\infty$, $s_i>{d}/r$, and $e_i\geq0$. Increasing the orders to $t_i=s_i+{d}e_i$ gives \eqref{eq:mainweak} for every exponent tuple satisfying \eqref{eq:GPconditions} at $\vec s$ if and only if
\begin{equation}\label{eq:repair}
 \min_{1\leq i\leq m}e_i\geq1/2-1/r.
\end{equation}
The same criterion holds for \eqref{eq:general}. For fixed exponents and a nonempty subset $I$, let $b_i=\max\{1/r,|1/p_i-1/2|\}$, $v_i=\max\{1/p_i,1/2\}$, and $\tau=1/2-\sum_{j\notin I}(v_j-s_j/{d})_+$. If $s_j/{d}>b_j$ for $j\notin I$ and $\tau>0$, a prescribed total order on $I$ admits a distribution satisfying \eqref{eq:local} exactly when
\begin{equation}\label{eq:distribute}
 \frac1{d}\sum_{i\in I}s_i>\max\left\{\sum_{i\in I}b_i,\ \sum_{i\in I}v_i-\tau\right\}.
\end{equation}
For $(L^2)^m$, the infimum of the admissible total orders is $S_*$, in agreement with~\cite{GHHP}. The separate inequalities above specify which allocations of that total order are admissible.
\end{remark}

\subsubsection{Obstructions at the critical Lorentz--Sobolev index}\label{subsubsec:critical}
The regularity obstructions also constrain the isotropic estimate at the critical Lorentz index of Grafakos and Park~\cite{GPL}. For $0<S<m{d}$, write $u=m{d}/S$, $J^S=(I-\Delta_{\vec\xi})^{S/2}$, and $h=J^Sv$. With $h^*$ the decreasing rearrangement of $|h|$,
\[
 \|v\|_{L^{u,1}_S}\coloneqq\int_0^\infty t^{1/u}h^*(t)\,\frac{\mathrm dt}{t}
 =u\int_0^\infty |\{\vec\xi:|h(\vec\xi)|>\lambda\}|^{1/u}\,\mathrm d\lambda .
\]
For $x_i=1/p_i$ and $a=S/(m{d})$, set
\[
 Q_a\coloneqq(0,a)^m\quad\text{and}\quad P\coloneqq\{\vec x\in(0,\infty)^m:\textstyle\sum_{i=1}^m x_i<1\}.
\]
For $m{d}/2<S<m{d}$, Grafakos and Park~\Fullcite[Theorem~1.1 and Figure~1]{GPL} proved
\begin{equation}\label{eq:gpLor}
 \|T_\sigma\|_{\prod_i L^{p_i}\to L^p}
 \lesssim\sup_{j\in\Z}\|\sigma(2^j\cdot)\psi\|_{L^{m{d}/S,1}_S}
\end{equation}
on $\mathcal H_a\coloneqq\operatorname{conv}(Q_a\cup P)$, with $\psi=\widehat{\Psi^{(m)}}$ in their notation. The second Lorentz index one is sharp by Grafakos and Park~\Fullcite[Theorem~1.2]{GPL}. Their subsequent remark asks whether the estimate extends to lower orders. We consider this question for Banach tuples.
\begin{problem}[{Grafakos and Park~\Fullcite[Remark after Theorem~1.2, (1.5)]{GPL}}]\label{prob:lorentz}
For $0<S\leq m{d}/2$, does \eqref{eq:gpLor} hold for every tuple with $1<p_1,\ldots,p_m,p<\infty$?
\end{problem}
The following theorem identifies obstructions to \eqref{eq:gpLor} for fixed exponents.
\begin{theorem}\label{thm:isotropic}\label{rem:symmetric}
Let $m\geq2$, ${d}\geq1$, $1<p_i<\infty$, $1/p=\sum_{i=1}^m1/p_i$, and $S_0=(m-1){d}/2$. Define
\[
 J(\vec x)\coloneqq\sum_{i=1}^m\max\{x_i,1/2\}-1/2
 \quad\text{and}\quad
 S_{\vec p}\coloneqq S_0+{d}\max_{0\leq i\leq m}(1/p_i-1/2)_+
\]
with $p_0=p'$ in the second definition, used only for $p>1$. We construct symbols $\sigma\in C^\infty\cap C_0$ satisfying
\begin{equation}\label{eq:lorcounter}
 \sum_{j\in\Z}\|\sigma(2^j\cdot)\psi\|_{L^{m{d}/S,1}_S}<\infty
 \quad\text{and}\quad \|T_\sigma\|_{\prod_i L^{p_i}\to Y}=\infty.
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item For $Y=L^{p,\infty}$, one symbol works for all $0<S\leq S_0$ and all tuples with $p>1$ simultaneously.
\item Fix $p>1$ and a tuple with $S_0<S\leq S_{\vec p}$. There exists such a symbol with
\[
 Y=\begin{cases}
 L^{p,\infty},& S<S_{\vec p}\ \text{or }p'<2,\\
 L^p,& S=S_{\vec p}\ \text{and some }p_i<2\ (1\leq i\leq m).
 \end{cases}
\]
\item For each tuple and order with $m{d}/2\leq S<m{d}$ and $S\leq {d}J(\vec x)$ there exists such a symbol with
\begin{equation}\label{eq:lorentzoutside}
 Y=\begin{cases}
 L^{p,\infty},&S<{d}J(\vec x),\\
 L^p,&S={d}J(\vec x).
 \end{cases}
\end{equation}
Part~\textup{(iii)} leaves weak type at $S={d}J(\vec x)$ undecided.
\end{enumerate}
\end{theorem}

For Banach tuples, the supremum of $S_{\vec p}$ is $m{d}/2$.
\begin{remark}[Obstructions to the Lorentz--Sobolev estimate]\label{rem:lorentzproblems}
Grafakos, He, and Honz\'ik~\Fullcite[Theorems~2 and~3]{GHH} established the ordinary Sobolev obstruction $S\geq {d}J(\vec x)$, with $S\geq S_{\vec p}$ for $p>1$ by duality. \Thmref{thm:isotropic} gives obstructions even at the critical Lorentz index one.

For \Probref{prob:lorentz}, every $0<S<m{d}/2$ admits Banach tuples for which even weak type fails. The Banach case $S=m{d}/2$ remains undecided here.

For $m{d}/2<S<m{d}$, \ThmPartref{thm:isotropic}{iii} further excludes strong type on $\{\vec x\in(0,1)^m:{d}J(\vec x)\geq S\}$, a subset of the complement of the convex-hull range $\mathcal H_a$ of Grafakos and Park~\Fullcite[Remark after Theorem~1.2]{GPL}. Strict inequality ${d}J(\vec x)>S$ also excludes weak type.
\end{remark}

\subsubsection{Best constants at the critical total order}\label{subsubsec:productboundary}
For $p_i=2$, the total-order threshold $S_0=(m-1){d}/2$ from \eqref{eq:conditions} agrees with the isotropic threshold in \eqref{eq:isothreshold} when $r>2m/(m-1)$. At the critical face
\begin{equation}\label{eq:face}
 \mathcal F_{m,{d},r}\coloneqq\left\{\vec s^{\,0}: {d}/r<s_i^0<{d}/2\ (1\leq i\leq m),\ \sum_{i=1}^m s_i^0=S_0\right\}
\end{equation}
every proper subset still satisfies a strict inequality. We quantify the blow-up as the total order approaches this face. For $\vec s^{\,0}\in\mathcal F_{m,{d},r}$ let
\begin{equation}\label{eq:approach}
 s_i=s_i^0+\varepsilon/m\ (1\leq i\leq m)\quad\text{and}\quad \sum_{i=1}^m s_i=S_0+\varepsilon.
\end{equation}
For a symbol quasi-norm $\mathcal N$, let $C(\mathcal N)\in[0,\infty]$ be the best constant in
\begin{equation}\label{eq:bestconstant}
 \norm{T_\sigma}_{(L^2)^m\to L^{2/m}}\leq C(\mathcal N)\sup_{j\in\Z}\mathcal N(\sigma(2^j\cdot)\psi),
\end{equation}
over bounded measurable $\sigma$ with $\sup_{j\in\Z}\mathcal N(\sigma(2^j\cdot)\psi)<\infty$.
\begin{theorem}\label{thm:sobolevgrowth}
Let $r>2m/(m-1)$ be finite, $\vec s^{\,0}\in\mathcal F_{m,{d},r}$, and $0<\varepsilon\leq1/2$. For $\vec s$ as in \eqref{eq:approach},
\begin{equation}\label{eq:sobolevgrowth}
 C(L^{r,\infty}_{\vec s})\eqsim C(L^r_{\vec s})\eqsim\varepsilon^{-(m-1)/2}.
\end{equation}
In particular,
\begin{equation}\label{eq:sobolevestimate}
 \norm{T_\sigma}_{(L^2)^m\to L^{2/m}}\lesssim\varepsilon^{-(m-1)/2}\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^{r,\infty}_{\vec s}}.
\end{equation}
The comparisons are uniform for $0<\varepsilon\leq1/2$ and $\vec s^{\,0}$ in compact subsets of $\mathcal F_{m,{d},r}$. The lower bound in \eqref{eq:sobolevgrowth} can be realized by smooth symbols supported in $\{1/2<|\vec\xi|<2\}$, with one fixed $L^2$-normalized Schwartz function in all $m$ positions.
\end{theorem}

\Thmref{thm:sobolevgrowth} quantifies the divergence of the product Sobolev constant at the total-order threshold in~\cite{GHHP}. At equality, finer summability in the product resolution restores boundedness. Fix a smooth inhomogeneous dyadic partition $\sum_{a\in\N}\varphi_a=1$ on $\R^{d}$, where $\varphi_0$ is supported in a ball and $\varphi_a=\varphi(2^{-a}\cdot)$ for $a\geq1$ with $\supp\varphi\subseteq\{c_\varphi\leq|\zeta|\leq C_\varphi\}$ and $c_\varphi>0$. For $\vec a\in\N^m$ define the product Littlewood--Paley projection by
\[
 \widehat{\Delta_{\vec a}v}(\vec\zeta)\coloneqq\widehat v(\vec\zeta)\prod_{i=1}^m\varphi_{a_i}(\zeta_i).
\]

For $\vec s\in[0,\infty)^m$, $0<q\leq\infty$, and $\beta\in\R$, let
\begin{equation}\label{eq:besovdef}
 \norm{v}_{B^{\vec s,\beta}_{r,q}}
 \coloneqq\left\|\left((1+\max_{1\leq i\leq m} a_i)^\beta 2^{\sum_{i=1}^m s_i a_i}
 \norm{\Delta_{\vec a}v}_{L^r((\R^{d})^m)}\right)_{\vec a\in\N^m}\right\|_{\ell^q}.
\end{equation}
 For $\beta=0$ we write $B^{\vec s}_{r,q}$. Replacing $L^r$ by $L^{r,\infty}$ in \eqref{eq:besovdef} defines $B^{\vec s,\beta}_{(r,\infty),q}$, with the same convention at $\beta=0$.

At $\vec s^{\,0}\in\mathcal F_{m,{d},r}$ define the logarithmic square-function norm
\begin{equation}\label{eq:logsquaredef}
 \mathcal Q_\beta(v)\coloneqq\left\|\left(\sum_{\vec a\in\N^m}(1+\max_{1\leq i\leq m} a_i)^{2\beta}
 2^{2\sum_{i=1}^m s_i^0 a_i}|\Delta_{\vec a}v|^2\right)^{1/2}\right\|_{L^r((\R^{d})^m)}.
\end{equation}

\begin{theorem}\label{thm:jointbesov}
Let $2m/(m-1)<r<\infty$, $\vec s^{\,0}\in\mathcal F_{m,{d},r}$, and $\beta\in\R$. Each estimate below is uniform over bounded measurable $\sigma$ for which the supremum on its right-hand side is finite.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item For $0<q\leq\infty$,
\begin{equation}\label{eq:besovbound}
 \norm{T_\sigma}_{(L^2)^m\to L^{2/m}}\lesssim\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{B^{\vec s^{\,0},\beta}_{r,q}}
\end{equation}
holds if and only if
\begin{equation}\label{eq:besovcriterion}
 \begin{cases}
 \beta\geq0,&0<q\leq 2/m,\\
 \beta>m/2-1/q,&2/m<q\leq\infty.
 \end{cases}
\end{equation}
The same criterion holds with the weak Besov norm $B^{\vec s^{\,0},\beta}_{(r,\infty),q}$. For $q>2/m$, write $\alpha=m/2-1/q$ and let $C_{q,\beta}$ denote the best constant in either version of \eqref{eq:besovbound}. Then
\begin{equation}\label{eq:besovgrowth}
 C_{q,\beta}\eqsim(\beta-\alpha)^{-\alpha}\qquad(0<\beta-\alpha\leq1).
\end{equation}
\item The estimate
\[
 \norm{T_\sigma}_{(L^2)^m\to L^{2/m}}\lesssim\sup_{j\in\Z}\mathcal Q_\beta(\sigma(2^j\cdot)\psi)
\]
holds precisely for $\beta>\alpha=(m-1)/2$, with best constant $C(\mathcal Q_\beta)\eqsim(\beta-\alpha)^{-\alpha}$ for $0<\beta-\alpha\leq1$.
\end{enumerate}
For each excluded choice of parameters there exists $\sigma\in C^\infty\cap C_0$ with $\sum_{j\in\Z}\mathcal N(\sigma(2^j\cdot)\psi)<\infty$, where $\mathcal N(v)=\norm v_{B^{\vec s^{\,0},\beta}_{r,q}}$ in \textup{(i)} and $\mathcal N=\mathcal Q_\beta$ in \textup{(ii)}, for which $T_\sigma$ is unbounded from $(L^2)^m$ to $L^{2/m}$.
\end{theorem}

For $\vec s^{\,0}\in\mathcal F_{m,{d},r}$, $X=L^r$ or $L^{r,\infty}$, $0<q\leq\infty$, and a positive sequence $w=(w_k)_{k\in\N}$, define
\begin{align}
 \mathcal B_{X,q,w}(h)&\coloneqq\left\|\left(w_{\max_{1\leq i\leq m} a_i}\,2^{\sum_{i=1}^m s_i^0 a_i}\norm{\Delta_{\va}h}_X\right)_{\va\in\N^m}\right\|_{\ell^q},\notag\\
 \text{and}\quad \mathcal T_{X,q,w}(h)&\coloneqq\left\|\left\|\left(w_{\max_{1\leq i\leq m} a_i}\,2^{\sum_{i=1}^m s_i^0 a_i}\Delta_{\va}h\right)_{\va\in\N^m}\right\|_{\ell^q}\right\|_X.\label{eq:commonweightnorms}
\end{align}
For $w_k=(1+k)^\beta$, these include $B^{\vec s^{\,0},\beta}_{r,q}$ and $\mathcal Q_\beta$ when $X=L^r$ (with $q=2$ for $\mathcal T$).

\begin{remark}[Order of summation and sharp weighted bounds]\label{rem:twoscales}\label{rem:additionalweights}
\Thmref{thm:jointbesov} gives the sharp replacement for the critical Sobolev estimate: the largest unweighted Besov fine index is $2/m$, but the logarithmic square function requires $\beta>(m-1)/2$. The difference comes from the order of the function norm and the sequence norm. For $D^{-1}\leq w_{k+1}/w_k\leq D$ with $k\in\N$ and $D\geq1$, set $\alpha_B=(m/2-1/q)_+$ and $\alpha_T=m/2-1/\max\{q,2\}$. The best constants are
\[
 C(\mathcal B_{X,q,w})\eqsim\norm{(w_k^{-1})_{k\in\N}}_{\ell^{1/\alpha_B}}
 \quad\text{and}\quad C(\mathcal T_{X,q,w})\eqsim\norm{(w_k^{-1})_{k\in\N}}_{\ell^{1/\alpha_T}},
\]
with $\ell^{1/0}=\ell^\infty$. The comparisons are locally uniform on the critical face, with lower bounds depending on $D$. If the sequence norm on either right-hand side is infinite, \Propref{prop:critical} gives a fixed smooth counterexample with summable localized norms for the corresponding choice $X=L^r$. For $q\geq2$ the criteria coincide. For $q<2$ the pointwise sequence norm has the same threshold as the square function.

For either positive exponent $\alpha=\alpha_B$ or $\alpha_T$, the weight $(1+k)^\alpha[\log(e+k)]^\gamma$ gives boundedness exactly for $\gamma>\alpha$. The sharp constants for this weight and for mixed exponential--polynomial weights are evaluated directly from the sequence norms in \Subsecref{subsec:endpointmain}.
\end{remark}
\subsection{Organization}\label{subsec:organization}
\Secref{sec:mainproofs} derives the main results from four propositions. We prove the product upper bound in \Secref{sec:aux} and construct the counterexamples in \Secref{sec:counterexamples}. \Secref{sec:isotropic} uses these constructions with the isotropic Lorentz--Sobolev norm. In \Secref{sec:critical} the upper and lower bounds reduce to the same sequence norms.
\subsection{Notation}\label{subsec:notation}
\begin{itemize}[label=\raisebox{.23ex}{\scriptsize$\bullet$},leftmargin=1.3em,itemsep=2pt,topsep=3pt,parsep=0pt]
\item \textit{Indices.}
Unless stated otherwise, $1\leq i\leq m$, $\vec a\in\N^m$, and $\vec k,\vec u\in(\Z^{d})^m$. We write $\vec p=(p_1,\ldots,p_m)$ and $\vec f=(f_1,\ldots,f_m)$.
\item \textit{Fourier transform.}
The inverse Fourier transform of $h$ is denoted by $\check h$ or $h^\vee$. We write $\mathcal S_0(\R^{d})=\{f\in\mathcal S(\R^{d}):\supp\widehat f\text{ is a compact subset of }\R^{d}\setminus\{0\}\}$ and abbreviate it by $\mathcal S_0$. The space $C_0$ consists of continuous functions vanishing at infinity on the underlying Euclidean space.

\item \textit{Dyadic localization.}
The cutoff $\psi$ fixed above satisfies
\begin{equation}\label{eq:partition}
 \sum_{j\in\Z}\psi(2^{-j}\vec\xi)=1,\qquad \vec\xi\ne0.
\end{equation}
For $j\in\Z$ write $\sigma_j\coloneqq\sigma(2^j\cdot)\psi$. The values of $\sigma_j$ depend only on the restriction of $\sigma$ to $\{2^{j-1}\leq|\vec\xi|\leq2^{j+1}\}$.

\item \textit{Product Sobolev norms.}
With $\langle z\rangle=(1+4\pi^2|z|^2)^{1/2}$, the product Bessel potential in \eqref{eq:sobdef} has Fourier multiplier $\prod_{i=1}^m\langle\zeta_i\rangle^{s_i}$ for $\vec\zeta\in(\R^{d})^m$.
For the isotropic norm in \Probref{prob:lorentz} write $J^S\coloneqq(I-\Delta_{\vec\xi})^{S/2}$.
The product Littlewood--Paley equivalence \eqref{eq:productsynthesis} and Minkowski's inequality in $L^{r/2}$ give, respectively,
\[
 \mathcal Q_0(v)\eqsim\norm v_{L^r_{\vec s^{\,0}}}
 \quad\text{and}\quad
 \mathcal Q_\beta(v)\leq\norm{v}_{B^{\vec s^{\,0},\beta}_{r,2}}.
\]
\item \textit{Function spaces.}
We write $\|v\|_q=\|v\|_{L^q}$ and use $\|v\|_{q,\infty}$ as in \Subsecref{subsec:background}. For $1<q<\infty$, $\|v\|_{L^{q,1}}=q\int_0^\infty|\{|v|>t\}|^{1/q}\,\mathrm dt$.
Sequences use counting measure.
We write $B(x,t)=\{y\in\R^N:|x-y|<t\}$ for the open ball of radius $t>0$. For $h\in L^1_{\mathrm{loc}}(\R^N)$, define the Hardy--Littlewood maximal operator by
\[
 \M h(x)\coloneqq\sup_{t>0}\frac1{|B(x,t)|}\int_{B(x,t)}|h(y)|\,\mathrm dy,\qquad x\in\R^N.
\]
For $0<q\leq1$, we use $\norm f_{H^q}=\norm{\sup_{t>0}|\Phi_t*f|}_q$, where $\Phi_t(x)=t^{-{d}}\Phi(x/t)$ for a fixed $\Phi\in\mathcal S(\R^{d})$ with $\int_{\R^{d}}\Phi(x)\,\mathrm dx=1$~\Fullcite[Chapter~2]{MFA}. For $R>0$, dilation gives $\norm{R^{{d}/q}f(R\cdot)}_{H^q}=\norm f_{H^q}$ for $0<q\leq\infty$.

\item \textit{Operator norms.}
For $0<p_i<\infty$ $(1\leq i\leq m)$ and $Y=L^p$ or $L^{p,\infty}$, $\norm{T_\sigma}_{\prod_{i=1}^m H^{p_i}\to Y}$ denotes the usual operator norm (quasi-norm for quasi-Banach spaces) of the unique bounded extension from $\mathcal S\cap H^{p_i}$, when it exists. The notation $\norm{T_\sigma}_{\prod_{i=1}^m H^{p_i}\to Y}=\infty$ means that no bounded extension exists. If some $p_i=\infty$, we state estimates directly for $f_i\in\mathcal S\cap H^{p_i}$, with the $L^\infty$ norm at those positions.
\item \textit{Constants.} We write $A\lesssim B$ if $A\leq CB$ independently of the multiplier $\sigma$, the functions $f_1,\ldots,f_m$, and the number of scales. Unless uniformity is specified, $C$ may depend on $m,{d}$, the fixed exponents, orders, and cutoffs. We write $A\eqsim B$ if $A\lesssim B\lesssim A$.

\item \textit{Regularity indices.}
For $1\leq i\leq m$ and $\varnothing\ne I\subseteq\{1,\ldots,m\}$ let
\begin{align*}
 d_i&\coloneqq(1/p_i-1/2)_+,\quad h_i\coloneqq(1/2-1/p_i)_+,
 \quad\text{and}\quad v_i\coloneqq1/2+d_i,\\
 D_I&\coloneqq\sum_{i\in I}d_i,\quad S_I\coloneqq\sum_{i\in I}s_i/{d},
 \quad\text{and}\quad J_I\coloneqq (|I|-1)/2+D_I.
\end{align*}
By \eqref{eq:subsetreader}, the criterion \eqref{eq:local} is equivalent to
\[
 s_i/{d}>\max\{1/r,h_i\}\quad(1\leq i\leq m)\quad\text{and}\quad S_I>J_I\quad(\varnothing\ne I\subseteq\{1,\ldots,m\}).
\]

\item \textit{The critical total order.}
By $s_i^0>{d}/r$ and the choice $s_i^0=(m-1){d}/(2m)$, $\mathcal F_{m,{d},r}\ne\varnothing$ if and only if $r>2m/(m-1)$. For $\vec s^{\,0}\in\mathcal F_{m,{d},r}$ and every nonempty proper subset $I\subsetneq\{1,\ldots,m\}$,
\begin{equation}\label{eq:propergap}
 \sum_{i\in I}s_i^0-\frac{(|I|-1){d}}{2}
 =\sum_{\substack{1\leq i\leq m\\i\notin I}}({d}/2-s_i^0)>0.
\end{equation}
\end{itemize}
\section{Proofs of the main results}\label{sec:mainproofs}
\subsection{Auxiliary propositions}\label{subsec:keypropositions}
The main results follow from four propositions.
\begin{align*}
 &\Propref{prop:upper}\ \text{and}\ \Propref{prop:lower}\Longrightarrow\Thmref{thm:local}\Longrightarrow\Corref{cor:originalprecise},\\
 &\Propref{prop:isotropic}\Longrightarrow\Thmref{thm:isotropic},\\
 &\text{and}\quad\Propref{prop:critical}\Longrightarrow\Thmref{thm:sobolevgrowth}\ \text{and}\ \Thmref{thm:jointbesov}.
\end{align*}
\Propref{prop:upper} gives sufficiency and \Propref{prop:lower} gives necessity. The Lorentz--Sobolev obstructions follow from \Propref{prop:isotropic}. The critical constants in \Propref{prop:critical} follow from matching sequence-norm bounds.
Unless otherwise specified, $0<p_i\leq\infty$ $(1\leq i\leq m)$ and $0<1/p=\sum_{i=1}^m1/p_i<\infty$.
For $j\in\Z$ and $\va=(a_1,\ldots,a_m)\in\N^m$, the localized symbol and its product Littlewood--Paley projection are
\[
 \sigma_j=\sigma(2^j\cdot)\psi\quad\text{and}\quad
 \widehat{\Delta_{\va}\sigma_j}(\vec\zeta)=\widehat\sigma_j(\vec\zeta)\prod_{i=1}^m\varphi_{a_i}(\zeta_i).
\]
Here $j$ indexes the joint dilation and $a_i$ the resolution in $\xi_i$. These blocks are used in the upper bound \eqref{eq:strictprop} and in \Propref{prop:critical}.

\begin{proposition}\label{prop:upper}
Assume \eqref{eq:local} and $2<r<\infty$. For every bounded measurable $\sigma$ and $f_i\in\mathcal S\cap H^{p_i}$, we have
\begin{align}
 \norm{T_\sigma(\vec f)}_p&\lesssim\left(\sup_{\substack{j\in\Z\\ \va\in\N^m}}
 2^{\sum_{i=1}^m s_i a_i}\norm{\Delta_{\va}[\sigma(2^j\cdot)\psi]}_{L^{r,\infty}}\right)\prod_{i=1}^m\norm{f_i}_{H^{p_i}}\notag\\
 &\lesssim\left(\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^{r,\infty}_{\vec s}}\right)\prod_{i=1}^m\norm{f_i}_{H^{p_i}}.\label{eq:strictprop}
\end{align}
\end{proposition}

\begin{proposition}\label{prop:lower}
Fix $2<r<\infty$, $\vec s\in[0,\infty)^m$, and the exponents above. In each case below one can choose a single $\sigma\in C^\infty\cap C_0$ and Schwartz tuples $\vec g_k$ with $\norm{g_{i,k}}_{H^{p_i}}=1$ for all $i,k$ such that
\begin{equation}\label{eq:failprop}
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\infty
 \quad\text{and}\quad
 \norm{T_\sigma(\vec g_k)}_Y\longrightarrow\infty.
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=1pt,topsep=2pt]
\item If $s_i/{d}\leq\max\{1/r,1/2-1/p_i\}$ for some $i$, take $Y=L^{p,\infty}$.
\item If $\sum_{i\in I}s_i/{d}<\sum_{i\in I}\max\{1/p_i,1/2\}-1/2$ for some nonempty $I\subseteq\{1,\ldots,m\}$, take $Y=L^{p,\infty}$.
\item If $\sum_{i\in I}s_i/{d}=\sum_{i\in I}\max\{1/p_i,1/2\}-1/2$ for some nonempty $I\subseteq\{1,\ldots,m\}$, take $Y=L^p$. One may take $Y=L^{p,\infty}$ if all $p_i\geq2$ on $I$ or some $p_i=\infty$ on $I$.
\end{enumerate}
For some $0<c<C$ and a sequence of integers $J_k$, the joint Fourier supports of the tests $\vec g_k$ lie in the pairwise disjoint sets $\{c2^{J_k}\leq|\vec\xi|\leq C2^{J_k}\}$.
\end{proposition}

\begin{proposition}\label{prop:isotropic}
Let $m\geq2$, ${d}\geq1$, and $S_0=(m-1){d}/2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
\item There exists a single $\sigma\in C^\infty\cap C_0$ such that for every $0<S\leq S_0$ and every $1<p_1,\ldots,p_m,p<\infty$ with $1/p=\sum_{i=1}^m1/p_i$,
\begin{equation}\label{eq:isotropicfixed}
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^{m{d}/S,1}_S}<\infty
 \quad\text{and}\quad
 \norm{T_\sigma}_{\prod_{i=1}^m L^{p_i}\to L^{p,\infty}}=\infty.
\end{equation}
\item Fix such a tuple and set $p_0=p'$ and $S_{\vec p}=S_0+{d}\max_{0\leq i\leq m}(1/p_i-1/2)_+$. If $S_0<S<S_{\vec p}$, a single smooth multiplier satisfies \eqref{eq:isotropicfixed}. If $S=S_{\vec p}>S_0$, \eqref{eq:isotropicfixed} holds with $L^p$ in place of $L^{p,\infty}$, and with $L^{p,\infty}$ itself when $p'<2$.
\item Let $m{d}/2\leq S<m{d}$, $1<p_i<\infty$, $x_i=1/p_i$, and $1/p=\sum_i x_i$. If $S<{d}J(\vec x)$, then \eqref{eq:isotropicfixed} holds for a single symbol. At $S={d}J(\vec x)$ the conclusion holds with $L^p$ in place of $L^{p,\infty}$.
\end{enumerate}
In \textup{(ii)} and \textup{(iii)} one can take $\sigma\in C^\infty\cap C_0$ for each fixed tuple and order $S$.
\end{proposition}

For \Propref{prop:critical}, assume $2m/(m-1)<r<\infty$, $\vec s^{\,0}\in\mathcal F_{m,{d},r}$, and $p=2/m$. We use the weighted norms $\mathcal B_{X,q,w}$ and $\mathcal T_{X,q,w}$ defined in \eqref{eq:commonweightnorms} and the best constant $C(\mathcal N)$ from \eqref{eq:bestconstant}.

\begin{proposition}\label{prop:critical}
Let $0<q\leq\infty$ and $X=L^r$ or $L^{r,\infty}$. Suppose $D^{-1}\leq w_{k+1}/w_k\leq D$ for all $k\geq0$ and some $D\geq1$. Set $1/v_q=(m/2-1/q)_+$. Then the best constants in \eqref{eq:bestconstant} satisfy
\begin{equation}\label{eq:weightedconstants}
 C(\mathcal B_{X,q,w})\eqsim \norm{(w_k^{-1})_{k\geq0}}_{\ell^{v_q}}
 \qquad\text{and}\qquad
 C(\mathcal T_{X,q,w})\eqsim \norm{(w_k^{-1})_{k\geq0}}_{\ell^{\min\{v_q,\,2/(m-1)\}}}.
\end{equation}
The upper bounds hold for arbitrary positive $w$. The lower bounds may depend on $D$ and are uniform over all $w$ satisfying the ratio condition. If such a weight gives an infinite sequence norm, there exists $\sigma\in C^\infty\cap C_0$ with
\[
 \sum_{j\in\Z}\mathcal N(\sigma(2^j\cdot)\psi)<\infty
 \quad\text{and}\quad
 \norm{T_\sigma}_{(L^2)^m\to L^{2/m}}=\infty,
\]
where $\mathcal N$ is the corresponding norm in \eqref{eq:commonweightnorms} with $X=L^r$.

For $s_i=s_i^0+\varepsilon/m$ $(1\leq i\leq m)$ and $0<\varepsilon\leq1/2$,
\[
 C(L^{r,\infty}_{\vec s})\eqsim C(L^r_{\vec s})\eqsim\norm{(2^{-\varepsilon k})_{k\geq0}}_{\ell^{2/(m-1)}}.
\]
The lower bound can be realized by smooth $\sigma$ with $\supp\sigma\subsetneq\{\vec\xi:1/2<|\vec\xi|<2\}$, using a fixed $L^2$-normalized Schwartz function in all $m$ positions. For fixed $D,m,{d},r,q$ and cutoffs, the comparisons are uniform on compact subsets of $\mathcal F_{m,{d},r}$ and, in the Sobolev comparison, for $0<\varepsilon\leq1/2$.
\end{proposition}

\subsection[Proof of Theorem~\ref*{thm:local} and Corollary~\ref*{cor:originalprecise}]{\texorpdfstring{Proof of \Thmref{thm:local} and \Corref{cor:originalprecise}}{Proof of Theorem~\ref*{thm:local} and Corollary~\ref*{cor:originalprecise}}}\label{sec:sharpness}
\Propref{prop:upper} and \Propref{prop:lower} give the sufficiency and necessity of the product criterion, respectively. We then compare \eqref{eq:local} with \eqref{eq:GPconditions}.
\begin{proof}[Proof of \Thmref{thm:local}]
\proofdirection{Sufficiency}
Assume \textup{(i)}. By \Propref{prop:upper} we obtain \textup{(ii)}. The embedding $L^r\hookrightarrow L^{r,\infty}$ then gives for every $f_i\in\mathcal S\cap H^{p_i}$
\[
 \norm{T_\sigma(\vec f)}_p\lesssim
 \left(\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}\right)\prod_{i=1}^m\norm{f_i}_{H^{p_i}}.
\]
Consequently, $\textup{(i)}\Longrightarrow\textup{(ii)}\Longrightarrow\textup{(iii)}\Longrightarrow\textup{(iv)}$, with a constant depending on $\sigma$ in \textup{(iv)}.

\proofdirection{Necessity}
Assume \textup{(iv)}. If \textup{(i)} fails, then by \eqref{eq:subsetreader} either
\[
 s_i/{d}\leq\max\{1/r,1/2-1/p_i\}\quad\text{or}\quad
 \sum_{i\in I}s_i/{d}\leq\sum_{i\in I}\max\{1/p_i,1/2\}-1/2
\]
for some $i$ or $\varnothing\ne I\subseteq\{1,\ldots,m\}$. By \Propref{prop:lower}, there exist $\sigma\in C^\infty\cap C_0$ and Schwartz tuples $\vec g_k$ with $\norm{g_{i,k}}_{H^{p_i}}=1$ for all $i,k$ such that
\begin{align*}
 \sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}&\leq\sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\infty,\\
 \text{and}\quad \norm{T_\sigma(\vec g_k)}_{L^p}&\geq\norm{T_\sigma(\vec g_k)}_Y\longrightarrow\infty,
 \qquad Y\in\{L^p,L^{p,\infty}\}.
\end{align*}
Thus \eqref{eq:mainfixedsum} holds for this fixed $\sigma$, contradicting \textup{(iv)}.
\end{proof}

\begin{proof}[Proof of \Corref{cor:originalprecise}]
\proofdirection{Sufficiency}
Assume \eqref{eq:originalprecisehigh} and \eqref{eq:originalprecise}. Let $\vec s$ satisfy \eqref{eq:GPconditions}. As in \eqref{eq:subsetreader}, the subset conditions in \eqref{eq:GPconditions} amount to $\sum_i(1/p_i-s_i/{d})_+<1/r'$. Recall $v_i=\max\{1/p_i,1/2\}$ for $1\leq i\leq m$. For each $i$, we have
\[
 \frac{s_i}{{d}}>\frac1r\geq\frac12-\frac1{p_i},
 \qquad\text{hence}\qquad
 \frac{s_i}{{d}}>\max\left\{\frac1r,\frac12-\frac1{p_i}\right\}.
\]
Since $s_i/{d}>1/r$ and $v_i>1/r$ for every $i$,
\[
 \sum_{i=1}^m(v_i-s_i/{d})_+
 <\sum_{i=1}^m(v_i-1/r) \overset{\eqref{eq:originalprecise}}{\leq}1/2.
\]
By \eqref{eq:local} and \Thmref{thm:local}, we obtain \eqref{eq:mainweak}. The embedding $L^r\hookrightarrow L^{r,\infty}$ gives
\[
 \sup_{j\in\Z}\|\sigma_j\|_{L^{r,\infty}_{\vec s}}\leq
 \sup_{j\in\Z}\|\sigma_j\|_{L^r_{\vec s}}.
\]
Thus \eqref{eq:general} follows from \eqref{eq:mainweak} and the embedding.

\proofdirection{Necessity}
Suppose first that \eqref{eq:originalprecisehigh} fails. Fix $i$ with $1/2-1/p_i>1/r$ and choose
\[
 1/r<s_i/{d}<1/2-1/p_i\quad\text{and}\quad s_j/{d}>\max\{1/r,1/p_j\}\quad(j\ne i).
\]
Then
\[
 \sum_{j=1}^m(1/p_j-s_j/{d})_+=(1/p_i-s_i/{d})_+<1/2<1/r'.
\]
Thus \eqref{eq:GPconditions} holds, while \PropPartref{prop:lower}{i} gives \eqref{eq:failprop} with $Y=L^{p,\infty}$.

If \eqref{eq:originalprecise} fails, set $D\coloneqq\sum_{i=1}^m(v_i-1/r)>1/2$. Choose $1/2<t<\min\{D,1/r'\}$ and set
\[
 \frac{s_i}{{d}}=v_i-\frac{t}{D}\left(v_i-\frac1r\right)
 \qquad (1\leq i\leq m).
\]
Then $1/r<s_i/{d}<v_i$ for every $i$, and
\[
 \sum_{i=1}^m(1/p_i-s_i/{d})_+
 \leq\sum_{i=1}^m(v_i-s_i/{d}) =\frac{t}{D}\sum_{i=1}^m(v_i-1/r)
 =t<1/r'.
\]
Thus \eqref{eq:GPconditions} holds. However, $\sum_{i=1}^m(v_i-s_i/{d})_+=t>1/2$, and hence \PropPartref{prop:lower}{ii} with $I=\{1,\ldots,m\}$ again gives \eqref{eq:failprop} with $Y=L^{p,\infty}$.

In either case, \eqref{eq:failprop} gives one $\sigma\in C^\infty\cap C_0$ and Schwartz tuples $\vec g_k$ with $\norm{g_{i,k}}_{H^{p_i}}=1$ for every $i,k$ such that
\[
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\infty
 \quad\text{and}\quad
 \norm{T_\sigma(\vec g_k)}_p
 \geq\norm{T_\sigma(\vec g_k)}_{p,\infty}\longrightarrow\infty.
\]
Hence \eqref{eq:GPconditions} does not imply \eqref{eq:general}, even for a fixed multiplier.
\end{proof}

\subsection[Proof of Remark~\ref*{rem:boundary} and Remark~\ref*{rem:distribution}]{\texorpdfstring{Proof of \Remref{rem:boundary} and \Remref{rem:distribution}}{Proof of Remark~\ref*{rem:boundary} and Remark~\ref*{rem:distribution}}}
The boundary assertions follow from \Propref{prop:lower}. The two regularity comparisons reduce to the individual and subset inequalities in \eqref{eq:local}.
\begin{proof}[Proof of \Remref{rem:boundary}]
Failure of an individual inequality in \eqref{eq:local} or a strict violation of \eqref{eq:subsetreader} gives weak-type failure by \PropPartref{prop:lower}{i} or \PropPartref{prop:lower}{ii}, respectively.
At $S_I=J_I$, \PropPartref{prop:lower}{iii} gives weak-type failure if $D_I=0$ or some $p_i=\infty$ on $I$, and strong-type failure in the remaining case. The same symbol satisfies $\sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\infty$ by \eqref{eq:failprop}.
\end{proof}

\begin{proof}[Proof of \Remref{rem:distribution}]
\passage{Uniform increments}
\proofdirection{Sufficiency}
Assume \eqref{eq:repair} and set $\delta=1/2-1/r$. For $1\leq i\leq m$, we have $s_i/{d}+e_i>1/2\geq\max\{1/r,1/2-1/p_i\}$, and only $1/p_i>1/2$ can contribute to the positive parts. For real $a_i$ and $\delta\geq0$, set $F=\{1\leq i\leq m:a_i>\delta\}$. If $F\ne\varnothing$, then
\[
 \sum_{i=1}^m(a_i-\delta)_+=\sum_{i\in F}a_i-|F|\delta\leq\left(\sum_{i=1}^m(a_i)_+-\delta\right)_+.
\]
The same inequality holds for $F=\varnothing$. Therefore
\begin{align*}
 \sum_{i=1}^m\big(\max\{1/p_i,1/2\}-s_i/{d}-e_i\big)_+
 &=\sum_{i=1}^m(1/p_i-s_i/{d}-e_i)_+\\
 &\leq\left(\sum_{i=1}^m(1/p_i-s_i/{d})_+-\delta\right)_+ <1/r'-\delta=1/2.
\end{align*}
Thus \eqref{eq:local} holds at the increased orders, giving \eqref{eq:mainweak} and \eqref{eq:general}.

\proofdirection{Necessity}
If $e_i<1/2-1/r$ for some $i$, choose $1/2+e_i<t<1/r'$ and take $1/p_j=s_j/{d}+t\boldsymbol1_{\{i\}}(j)$ for $1\leq j\leq m$. Then \eqref{eq:GPconditions} holds at the original orders, but $1/p_i-(s_i/{d}+e_i)=t-e_i>1/2$. By \PropPartref{prop:lower}{ii} with $I=\{i\}$, \eqref{eq:failprop} holds at the increased orders with $Y=L^{p,\infty}$. This proves necessity.

\passage{Distribution of a prescribed total order}
\proofdirection{Necessity}
By \eqref{eq:local} and the singleton cases of \eqref{eq:subsetreader}, $s_i/{d}>b_i$ for $i\in I$ and $\sum_{i\in I}(v_i-s_i/{d})_+<\tau$. Hence
\[
 \sum_{i\in I}s_i/{d}>\sum_{i\in I}b_i
 \quad\text{and}\quad
 \sum_{i\in I}s_i/{d}>\sum_{i\in I}v_i-\tau,
\]
which gives \eqref{eq:distribute}.

\proofdirection{Sufficiency}
Assume \eqref{eq:distribute} and write $S=\sum_{i\in I}s_i/{d}$. Since $v_i=\max\{1/p_i,1/2\}\geq b_i$, set $D=\sum_{i\in I}(v_i-b_i)\geq0$. Define
\[
 \lambda=\begin{cases}(1-\tau/D)_+,&D>0,\\0,&D=0,\end{cases}
 \qquad\text{and}\qquad \rho=S-\sum_{i\in I}b_i-(D-\tau)_+>0,
\]
by \eqref{eq:distribute}. For $i\in I$ choose $s_i/{d}=b_i+\lambda(v_i-b_i)+\rho/|I|>b_i$. Since $\lambda D=(D-\tau)_+$, the total is $\sum_{i\in I}s_i/{d}=\sum_{i\in I}b_i+\lambda D+\rho=S$. The preceding positive-part inequality, with decrement $\rho/|I|$, gives
\begin{align*}
 \sum_{i\in I}(v_i-s_i/{d})_+
 &=\sum_{i\in I}\big((1-\lambda)(v_i-b_i)-\rho/|I|\big)_+\\
 &\leq\big((1-\lambda)D-\rho/|I|\big)_+=\big(\min\{D,\tau\}-\rho/|I|\big)_+<\tau.
\end{align*}
Together with the orders outside $I$, this gives \eqref{eq:local}, hence \eqref{eq:mainweak} and \eqref{eq:general} by \Thmref{thm:local}.
\end{proof}

\subsection[Proof of Theorem~\ref*{thm:isotropic} and Remark~\ref*{rem:lorentzproblems}]{\texorpdfstring{Proof of \Thmref{thm:isotropic} and \Remref{rem:lorentzproblems}}{Proof of Theorem~\ref*{thm:isotropic} and Remark~\ref*{rem:lorentzproblems}}}\label{subsec:lorentzmain}
\Propref{prop:isotropic} gives the counterexamples in \eqref{eq:lorcounter} and \eqref{eq:lorentzoutside}. Convexity of $J$ locates the excluded exponents relative to $\mathcal H_a$.
\begin{proof}[Proof of \Thmref{thm:isotropic}]
\proofdirection{Banach tuples}
Since $p_0=p'$ and $\sum_{i=0}^m1/p_i=1$, at most one exponent is below two. For $0<S\leq S_0$, \PropPartref{prop:isotropic}{i} gives \eqref{eq:lorcounter} with a common symbol. For $S_0<S\leq S_{\vec p}$, \PropPartref{prop:isotropic}{ii} gives \eqref{eq:lorcounter} with $Y=L^{p,\infty}$ when $S<S_{\vec p}$ or $p'<2$, and with $Y=L^p$ when $S=S_{\vec p}$ and some $p_i<2$ ($1\leq i\leq m$).
\proofdirection{Orders $m{d}/2\leq S\leq {d}J(\vec x)$}
By \PropPartref{prop:isotropic}{iii}, \eqref{eq:lorcounter} holds with $Y=L^{p,\infty}$ if $S<{d}J(\vec x)$ and $Y=L^p$ if $S={d}J(\vec x)$. This proves \eqref{eq:lorentzoutside}.
\end{proof}

\begin{proof}[Proof of \Remref{rem:lorentzproblems}]
\proofdirection{\Probref{prob:lorentz}}
For each $0<S<m{d}/2$ choose $p>\max\{2,{d}/(m{d}/2-S)\}$ and $p_i=mp$ for $1\leq i\leq m$. Then
\[
 \sum_{i=1}^m1/p_i=1/p,\qquad p'<2,\qquad\text{and}\qquad S_{\vec p}=m{d}/2-{d}/p>S .
\]
Parts~\textup{(i)} and~\textup{(ii)} of \Thmref{thm:isotropic} give a fixed symbol with finite right-hand side in \eqref{eq:gpLor} and unbounded weak $L^p$ norm. This disproves the assertion in \Probref{prob:lorentz} for this $S$.
\proofdirection{The convex-hull obstruction in \Remref{rem:lorentzproblems}}
For $1<p_i<\infty$ and $m{d}/2\leq S\leq {d}J(\vec x)$, let $A=\{i:x_i>1/2\}$. Then
\[
 \sum_{i\in A}(x_i-1/2)=J(\vec x)-(m-1)/2\geq S/{d}-(m-1)/2\geq1/2.
\]
Since $0<x_i<1$, we have $|A|\geq2$ and $S/{d}\leq J(\vec x)<m-1/2$. Thus $1/p\geq |A|/2+S/{d}-(m-1)/2\geq3/2$, with $1/p>3/2$ when $S>m{d}/2$.

For $a=S/(m{d})>1/2$, the convex function $J$ satisfies
\[
 J(\vec x)<ma-1/2\quad(\vec x\in Q_a)\qquad\text{and}\qquad
 J(\vec x)<m/2\quad(\vec x\in P).
\]
Indeed, at most one coordinate of a point in $P$ exceeds $1/2$. Thus $J<S/{d}$ throughout $\mathcal H_a$, and \ThmPartref{thm:isotropic}{iii} excludes the stated portion of its complement. For $m{d}/2\leq S<(m-1/2){d}$ and $1/2<b<1$, the tuple $x_i=b$ satisfies $J(\vec x)=mb-1/2$. It realizes equality for $b=(S/{d}+1/2)/m$ and the strict obstruction for larger $b<1$. At $S=m{d}/2$ these examples have $p\leq2/3$. Thus \ThmPartref{thm:isotropic}{iii} gives the convex-hull restriction in \Remref{rem:lorentzproblems}.
\end{proof}
\subsection[Proof of Theorem~\ref*{thm:sobolevgrowth}]{\texorpdfstring{Proof of \Thmref{thm:sobolevgrowth}}{Proof of Theorem~\ref*{thm:sobolevgrowth}}}\label{sec:jointbesov}
\begin{proof}[Proof of \Thmref{thm:sobolevgrowth}]
Let $v_2=2/(m-1)$. Since $0<\varepsilon v_2\leq1$, we have $1-2^{-\varepsilon v_2}\eqsim\varepsilon v_2$. By \Propref{prop:critical},
\begin{align*}
 C(L^r_{\vec s})\leq C(L^{r,\infty}_{\vec s})
 &\lesssim\left(\sum_{k\geq0}2^{-\varepsilon k v_2}\right)^{1/v_2}
 =(1-2^{-\varepsilon v_2})^{-1/v_2}\eqsim\varepsilon^{-(m-1)/2},\\
 \text{and}\quad C(L^r_{\vec s})&\gtrsim (1-2^{-\varepsilon v_2})^{-1/v_2}.
\end{align*}
The first line gives \eqref{eq:sobolevestimate}. The second follows on the fixed test in \Propref{prop:critical}, proving sharpness in \eqref{eq:sobolevgrowth} for both symbol norms.
\end{proof}

\subsection[Proof of Theorem~\ref*{thm:jointbesov} and Remark~\ref*{rem:twoscales}]{\texorpdfstring{Proof of \Thmref{thm:jointbesov} and \Remref{rem:twoscales}}{Proof of Theorem~\ref*{thm:jointbesov} and Remark~\ref*{rem:twoscales}}}\label{subsec:endpointmain}
The sequence norms in \Propref{prop:critical} give the criteria and the sharp constants for both results.
\begin{proof}[Proof of \Thmref{thm:jointbesov}]
Set $p=2/m$ and $w_k=(1+k)^\beta$. Then $2^{-|\beta|}\leq w_{k+1}/w_k\leq2^{|\beta|}$.

\proofdirection{Besov norms}
For $X=L^r$ or $L^{r,\infty}$, \eqref{eq:weightedconstants} with $\alpha=(1/p-1/q)_+$ gives
\[
 C(\mathcal B_{X,q,w})\eqsim
 \begin{cases}
 \sup_{k\geq0}(1+k)^{-\beta},&q\leq p,\\
 \big(\sum_{k\geq0}(1+k)^{-\beta/\alpha}\big)^\alpha,&p<q\leq\infty.
 \end{cases}
\]
The supremum is finite exactly for $\beta\geq0$. The series converges exactly for $\beta>\alpha$. This proves \eqref{eq:besovcriterion} for both versions of \eqref{eq:besovbound}. In particular, $\beta=0$ includes $q=p$ and excludes every $q>p$.

\proofdirection{Square function}
For $\mathcal Q_\beta=\mathcal T_{L^r,2,w}$, take $\alpha=1/p-1/2=(m-1)/2$ in \eqref{eq:weightedconstants}. Then
\[
 C(\mathcal Q_\beta)\eqsim\left(\sum_{k\geq0}(1+k)^{-\beta/\alpha}\right)^\alpha
 \quad\text{and}\quad C(\mathcal Q_\beta)<\infty\ \Longleftrightarrow\ \beta>(m-1)/2.
\]
For $q>p$, the Besov series and the square-function series diverge at their respective harmonic endpoints. For $0<\beta-\alpha\leq1$, the ratio bound $D\leq2^{\alpha+1}$ is uniform. The integral test gives
\[
 \left(\sum_{k\geq0}(1+k)^{-\beta/\alpha}\right)^\alpha
 \eqsim\left(1+\frac{\alpha}{\beta-\alpha}\right)^\alpha
 \eqsim(\beta-\alpha)^{-\alpha}.
\]
This yields \eqref{eq:besovgrowth} for $q>p$ and the sharp constant for $\mathcal Q_\beta$. At each excluded parameter, \Propref{prop:critical} gives the fixed-symbol failure in \Thmref{thm:jointbesov}, with summability in the strong symbol norm specified there. For the Besov estimates, $L^r\hookrightarrow L^{r,\infty}$ transfers the strong-norm summability to the weak Besov norm without changing the symbol.
\end{proof}

\begin{proof}[Proof of \Remref{rem:twoscales}]
In \eqref{eq:weightedconstants}, $v_{\max\{q,2\}}=\min\{v_q,2/(m-1)\}$. Thus for $w_k=(1+k)^\beta$ and $q<2$, the condition for $\mathcal T$ is $\beta>(m-1)/2$, while that for $\mathcal B$ is \eqref{eq:besovcriterion}. The fixed symbol follows from \Propref{prop:critical}.

For both weights below, the ratio bound is uniform near the indicated limits. With $w_k=(1+k)^\alpha[\log(e+k)]^\gamma$ and $\alpha>0$, the integral test gives
\[
 C^{1/\alpha}\eqsim\sum_{k=0}^\infty\frac{1}{(1+k)[\log(e+k)]^{\gamma/\alpha}}
 \eqsim1+\int_1^\infty u^{-\gamma/\alpha}\,\mathrm du.
\]
Thus finiteness is equivalent to $\gamma>\alpha$, and $C\eqsim(\gamma-\alpha)^{-\alpha}$ as $\gamma\downarrow\alpha$.

For $w_k=2^{\varepsilon k}(1+k)^\beta$, set $K=\lfloor1/\varepsilon\rfloor$ with $0<\varepsilon\leq1/2$. Since $\varepsilon K\geq1/2$ and $2^{\varepsilon k}\eqsim1$ for $k\leq K$,
\begin{align*}
 \sum_{k>K}w_k^{-1/\alpha}&\lesssim\sum_{j=0}^\infty2^{-2^j/(2\alpha)}(2^jK)^{1-\beta/\alpha}\lesssim\sum_{K/2\leq k\leq K}w_k^{-1/\alpha},\\
 \text{and}\quad C&\eqsim\left(\sum_{k=0}^{K}(1+k)^{-\beta/\alpha}\right)^\alpha
 \eqsim\begin{cases}\varepsilon^{\beta-\alpha},&\beta<\alpha,\\ [\log(e/\varepsilon)]^\alpha,&\beta=\alpha,\\1,&\beta>\alpha.\end{cases}
\end{align*}
For sequence exponent $\infty$, $w_0^{-1}=1$ and, when $\beta<0$,
\[
 \sup_{k\geq0}2^{-\varepsilon k}(1+k)^{-\beta}\eqsim\varepsilon^\beta
\]
by the boundedness of $2^{-t}(1+t)^{-\beta}$ on $t\geq0$ and the test $k=K$. When $\beta\geq0$ the supremum is one. This proves all the weighted comparisons.
\end{proof}

\section[Proof of Proposition \ref*{prop:upper}]{\texorpdfstring{Proof of \Propref{prop:upper}}{Proof of Proposition \ref*{prop:upper}}}\label{sec:aux}
The coefficient bound in \Lemref{lem:coeff}, the reconstruction in \Lemref{lem:annularreconstruction}, and the array estimate in \Lemref{prop:interpolation} imply \Propref{prop:upper}. For the array estimate we combine \Lemref{lem:degreestrata} with the interpolation and adjoint estimates below. The remaining lemmas control annular sums, coefficient fibers, and projections. We prove the proposition from the following lemmas, then prove them in numerical order.

Fix $2<r<\infty$ and a finite nonempty $\mathcal J\subseteq\Z$. For $j\in\Z$ and $\va\in\N^m$ write
\begin{equation}\label{eq:U}
 \sigma_j=\sigma(2^j\cdot)\psi,\quad U_{j,\va}=\Delta_{\va}\sigma_j,\quad\text{and}\quad
 \widehat{U_{j,\va}}(\vec\zeta)=\widehat\sigma_j(\vec\zeta)\prod_{i=1}^m\varphi_{a_i}(\zeta_i).
\end{equation}
To control the Fourier coefficients in \eqref{eq:coeffbound}, define the normalized block size
\[
 A_*\coloneqq\sup_{\substack{j\in\Z\\ \va\in\N^m}}2^{\sum_{i=1}^m s_i a_i}\norm{U_{j,\va}}_{L^{r,\infty}}.
\]
Choose $\theta\in C_c^\infty((-1,1)^{d})$ and $\chi_{\rm loc}\in C_c^\infty((-2,2)^{d})$ such that $\sum_{k\in\Z^{d}}\theta(t-k)=1$ and $\chi_{\rm loc}=1$ on $[-1,1]^{d}$. For $a\in\N$ and $k,u\in\Z^{d}$, let
\[
 I_{a,k}\coloneqq2^{-a}(k+[-2,2]^{d})\quad\text{and}\quad e_u(t)\coloneqq\chi_{\rm loc}(t)e^{2\pi i u\cdot t/4}.
\]
On the rectangle $Q_{\va,\vk}\coloneqq\prod_{i=1}^m I_{a_i,k_i}$, use the coordinates $y_i=2^{a_i}\xi_i-k_i$. For $\vk,\vu\in(\Z^{d})^m$, define
\begin{equation}\label{eq:coeff}
 c_{j,\vk}^{\va,\vu}\coloneqq 4^{-m{d}}\int_{[-2,2]^{m{d}}}U_{j,\va}\left(\big(2^{-a_i}(k_i+y_i)\big)_{i=1}^m\right) \prod_{i=1}^m\big(\theta(y_i)e^{-2\pi i u_i\cdot y_i/4}\big)\,\mathrm d\vec y.
\end{equation}
\begin{lemma}\label{lem:coeff}
For each integer $M\geq1$, uniformly in $j$, $\va$, and $\vu$,
\begin{equation}
 \norm{c_{j,\cdot}^{\va,\vu}}_{\ell^{r,\infty}}
\lesssim_M A_*\prod_{i=1}^m 2^{-(s_i-{d}/r)a_i}(1+|u_i|)^{-2M}.\label{eq:coeffbound}
\end{equation}
If $2<b<r$ and $F\subsetneq(\Z^{d})^m$ contains at most $C_0 2^{{d}a_i}$ distinct values of each coordinate $k_i$, then
\begin{equation}\label{eq:strongrestricted}
 \norm{c_{j,\cdot}^{\va,\vu}}_{\ell^b(F)}
\lesssim_{b,r,C_0,M}A_*\prod_{i=1}^m 2^{-(s_i-{d}/b)a_i}(1+|u_i|)^{-2M}.
\end{equation}
\end{lemma}

For the reconstruction \eqref{eq:reconstructfinite}, choose smooth radial cutoffs $L$, $H$, and $C$ with values in $[0,1]$ and $\delta=1/(100m)$ such that
\begin{align*}
 &L=1\text{ on }|\xi|\leq\delta/2\quad\text{and}\quad\supp L\subseteq\{|\xi|\leq\delta\},\\
 &H=1-L\text{ on }|\xi|\leq2\quad\text{and}\quad\supp H\subseteq\{|\xi|\leq3\},\\
 &C=1\text{ on }3/8\leq|\xi|\leq2\quad\text{and}\quad\supp C\subseteq\{1/4\leq|\xi|\leq3\}.
\end{align*}
On $\supp\psi$,
\begin{equation}\label{eq:mask}
 1=\sum_{i=1}^m C(\xi_i)\prod_{\substack{1\leq l\leq m\\l\ne i}}L(\xi_l)
 +\sum_{\substack{I_0\subseteq\{1,\ldots,m\}\\ |I_0|\geq2}}
 \prod_{i\in I_0}H(\xi_i)\prod_{\substack{1\leq i\leq m\\i\notin I_0}}L(\xi_i).
\end{equation}
For the term indexed by $\varnothing\ne I_0\subseteq\{1,\ldots,m\}$, take
\[
 M_i\coloneqq L\ (i\notin I_0),\qquad M_i\coloneqq C\ (I_0=\{i\}),\qquad\text{and}\qquad
 M_i\coloneqq H\ (i\in I_0,\ |I_0|\geq2).
\]
Fix $\va,\vu$, and $I_0$. For $k\in\Z^{d}$ define the projection $P_{i,j,k}$ by
\begin{equation}\label{eq:P}
 \widehat{P_{i,j,k}f}(\xi)\coloneqq M_i(2^{-j}\xi)e_{u_i}(2^{a_i-j}\xi-k)\widehat f(\xi).
\end{equation}
Its symbol is supported in $2^j(I_{a_i,k}\cap\supp M_i)$. At most $5^{d}$ cubes overlap, and compact support of $M_i$ leaves at most $C_0 2^{{d}a_i}$ active indices $k$. Write
\begin{equation}\label{eq:W}
 W_j(\vec f)\coloneqq\sum_{\vk\in(\Z^{d})^m}c_{j,\vk}^{\va,\vu}\prod_{i=1}^m P_{i,j,k_i}f_i.
\end{equation}
\begin{lemma}\label{lem:annularreconstruction}
Suppose $s_i>{d}/r$ for each $i$ and $A_*<\infty$. For Schwartz functions $f_i$,
\begin{equation}\label{eq:reconstructfinite}
 T_{\sum_{j\in\mathcal J}\sigma\psi(2^{-j}\cdot)}(\vec f)
 =\sum_{\varnothing\ne I_0\subseteq\{1,\ldots,m\}}\sum_{\substack{\va\in\N^m\\\vu\in(\Z^{d})^m}}\sum_{j\in\mathcal J}W_j(\vec f),
\end{equation}
where the series converges pointwise. For $\kappa\coloneqq\min(1,p)$ and finite sets $\mathcal A\subsetneq\N^m$ and $\mathcal U\subsetneq(\Z^{d})^m$,
\begin{equation}\label{eq:reconstructquasi}
 \left\|\sum_{\varnothing\ne I_0\subseteq\{1,\ldots,m\}}\sum_{\substack{\va\in\mathcal A\\\vu\in\mathcal U}}\sum_{j\in\mathcal J}W_j(\vec f)\right\|_p^\kappa
 \leq\sum_{\varnothing\ne I_0\subseteq\{1,\ldots,m\}}\sum_{\substack{\va\in\mathcal A\\\vu\in\mathcal U}}\left\|\sum_{j\in\mathcal J}W_j(\vec f)\right\|_p^\kappa.
\end{equation}
If the right-hand side is bounded uniformly in $\mathcal J$ and in the truncations by $C^\kappa\prod_{i=1}^m\norm{f_i}_{H^{p_i}}^\kappa$, then $\norm{T_\sigma(\vec f)}_p\leq C\prod_{i=1}^m\norm{f_i}_{H^{p_i}}$ for every $f_i\in\mathcal S\cap H^{p_i}$.
\end{lemma}

To estimate the sum over $j$ in \eqref{eq:reconstructfinite}, fix $\va,\vu,I_0$, and $\mathcal J$. In \eqref{eq:W} allow arbitrary coefficients $c=(c_{j,\vk})$, zero whenever a projection in the product vanishes. Define
\begin{equation}\label{eq:arraynorm}
B(c,\vec f)\coloneqq\sum_{j\in\mathcal J}W_j(\vec f)\quad\text{and}\quad X_\rho(c)\coloneqq\sup_{j\in\mathcal J}\norm{c_{j,\cdot}}_{\ell^\rho}.
\end{equation}
Write $P(\va,\vu)$ for a polynomial in $1+\sum_i a_i$ and $1+\sum_i|u_i|$ whose degree and coefficients are uniform in $\va,\vu,c,\mathcal J$ but may vary between estimates. Recall
\[
 h_i=(1/2-1/p_i)_+,\qquad d_i=(1/p_i-1/2)_+,\qquad\text{and}\qquad J_I=(|I|-1)/2+\sum_{i\in I}d_i.
\]
\begin{lemma}\label{prop:interpolation}
Let $2<\rho<\infty$, $0<p_i\leq\infty$, $0<p<\infty$, and $1/p=\sum_{i=1}^m 1/p_i$. Let $z_i>0$ satisfy, for each $i$ and each nonempty $I\subseteq\{1,\ldots,m\}$,
\begin{equation}\label{eq:arraybudget}
 z_i>h_i-1/\rho\quad\text{and}\quad
 \sum_{i\in I}z_i>J_I-|I|/\rho.
\end{equation}
Then for $f_i\in\mathcal S\cap H^{p_i}$,
\begin{equation}\label{eq:sharp-array}
 \norm{B(c,\vec f)}_p\lesssim X_\rho(c)P(\va,\vu)2^{{d}\sum_{i=1}^m z_i a_i}\prod_{i=1}^m\norm{f_i}_{H^{p_i}}.
\end{equation}
\end{lemma}

\begin{lemma}\label{lem:annularsynthesis}
For $0<c<C$, $0<t<\infty$, and $z_j\in\mathcal S$ with $\supp\widehat z_j\subseteq\{c2^j\leq|\zeta|\leq C2^j\}$ $(j\in\mathcal J)$, we have
\begin{equation}\label{eq:synthesis}
 \norm{\sum_{j\in\mathcal J} z_j}_{H^t}\lesssim_{t,c,C}\norm{(\sum_{j\in\mathcal J} |z_j|^2)^{1/2}}_{L^t}.
\end{equation}
In particular, if $\supp\widehat z\subseteq\{c2^j\leq|\zeta|\leq C2^j\}$ for some $j$, then $\norm z_{H^t}\eqsim\norm z_t$ uniformly in $j$.
\end{lemma}

\begin{lemma}\label{lem:L2endpoint}
Let $0<q_i\leq\infty$, $0<q<\infty$, and $1/q=\sum_{i=1}^m 1/q_i$. Choose $\lambda_i>{d}/2$ satisfying $\sum_{i\in I}(\lambda_i/{d}-1/q_i)>-1/2$ for all nonempty $I\subseteq\{1,\ldots,m\}$. Then for any positive integer $M_0$ with $2M_0>\max_{1\leq i\leq m}\lambda_i$ and $f_i\in\mathcal S\cap H^{q_i}$,
\begin{equation}\label{eq:localend2}
 \norm{B(c,\vec f)}_q\lesssim X_2(c)\prod_{i=1}^m\norm{f_i}_{H^{q_i}} \cdot\prod_{i=1}^m 2^{(\lambda_i-{d}/2)a_i}(1+|u_i|)^{2M_0}.
\end{equation}
\end{lemma}

\begin{lemma}\label{lem:finitearrayinterp}
Let $c(z)$ have fixed finite support and bounded continuous entries on $0\leq\Re z\leq1$, analytic in the interior. For $b=0,1$ let $0<q_i^b\leq\infty$ with $0<1/q^b=\sum_{i=1}^m 1/q_i^b<\infty$. Suppose $\{i:q_i^0=\infty\}=\{i:q_i^1=\infty\}$ or $q_i^b\geq2$ for all $i,b$. Assume that for $f_i\in\mathcal S\cap H^{q_i^b}$, uniformly in $y\in\R$,
\[
 \norm{B(c(b+iy),\vec f)}_{q^b}\leq K_b\prod_{i=1}^m\norm{f_i}_{H^{q_i^b}}.
\]
If $0<\theta<1$, $1/p_i=(1-\theta)/q_i^0+\theta/q_i^1$, and $1/p=\sum_{i=1}^m 1/p_i$, then
\begin{equation}\label{eq:finitearrayinterp}
 \norm{B(c(\theta),\vec f)}_p\lesssim K_0^{1-\theta}K_1^\theta\prod_{i=1}^m\norm{f_i}_{H^{p_i}}.
\end{equation}
The implicit constant depends only on the exponents and the dimension.
\end{lemma}

\begin{lemma}\label{lem:degreestrata}
Let $2\leq p_i\leq\infty$, $\sum_i1/p_i\geq1/2$, and $2<\rho<\infty$. Then \eqref{eq:sharp-array} holds if $z_i>0$ and, for every nonempty $I\subseteq\{1,\ldots,m\}$,
\begin{equation}\label{eq:highbudgets}
 \sum_{i\in I}z_i>c_\rho|I|-\min\{1/2,\textstyle\sum_{i\in I}1/p_i\},\quad\text{where}\quad c_\rho=1/2-1/\rho.
\end{equation}
\end{lemma}

\begin{lemma}\label{lem:budgetallocation}
Let $2<\rho<\infty$, $z_i>0$, and assume \eqref{eq:arraybudget} with some $p_i<2$. Then there exist $0<\theta<1$, $\rho_1>2$, and reciprocal domain exponents $v_i^0,v_i^1$ with $0\leq v_i^0\leq1/2$, $v_i^1\geq0$, and $\sum_{i=1}^m v_i^0\geq1/2$ such that
\[
 \frac1\rho=\frac{1-\theta}{\rho_1}+\frac\theta2
 \quad\text{and}\quad \frac1{p_i}=(1-\theta)v_i^0+\theta v_i^1 .
\]
Both $v_i^0$ and $v_i^1$ are positive for $p_i<\infty$ and vanish for $p_i=\infty$. There exist positive $z_i^0$ satisfying \eqref{eq:arraybudget} at $(\rho_1,(1/v_i^0)_i)$ and orders $\lambda_i$ such that for each $i$ and each nonempty $I\subseteq\{1,\ldots,m\}$,
\[
 \lambda_i>{d}/2,\qquad
 \sum_{i\in I}(\lambda_i/{d}-v_i^1)>-1/2,\quad\text{and}\quad (1-\theta)z_i^0+\theta(\lambda_i/{d}-1/2)=z_i.
\]
\end{lemma}

For the partial adjoint, write $W_j=T_{G_j(2^{-j}\cdot)}$, where
\[
 G_j(\vec\xi)\coloneqq\prod_{l=1}^m M_l(\xi_l)\sum_{\vk\in(\Z^{d})^m}c_{j,\vk}\prod_{l=1}^m e_{u_l}(2^{a_l}\xi_l-k_l).
\]
With respect to the bilinear pairing $\int_{\R^{d}} f(x)g(x)\,\mathrm dx$, the $i$th partial adjoint has normalized multiplier $G_j\circ\mathsf S_i$, where
\begin{equation}\label{eq:adjointmap}
(\mathsf S_i\vec\eta)_l\coloneqq\eta_l\ (l\ne i)\quad\text{and}\quad (\mathsf S_i\vec\eta)_i\coloneqq-\sum_{l=1}^m\eta_l.
\end{equation}
\begin{lemma}\label{prop:adjoints}
Let $i$ satisfy $a_i=\min_{1\leq l\leq m}a_l$. There are constants $0<c_*<C_*$ independent of $j$, $\va$, and $\vu$ such that $\supp(G_j\circ\mathsf S_i)\subseteq\{c_*\leq|\vec\eta|\leq C_*\}$. The transformed multiplier $G_j\circ\mathsf S_i$ admits the expansion
\begin{equation}\label{eq:preserveexpansion}
 G_j(\mathsf S_i\vec\eta)=\sum_{\vk,\vec U\in(\Z^{d})^m}\widetilde c_{j,\vk}^{\vec U}\prod_{l=1}^m e_{U_l}(2^{a_l}\eta_l-k_l).
\end{equation}
For $1\leq\rho<\infty$ and every integer $N\geq1$,
\begin{equation}\label{eq:preservecoeff}
 X_\rho(\widetilde c^{\vec U})\lesssim_N X_\rho(c)(1+\sum_{l=1}^m|u_l|)^{2mN}\prod_{l=1}^m(1+|U_l|)^{-2N}.
\end{equation}
One may insert a partition of the form \eqref{eq:mask} on this annulus with fixed cutoffs depending only on $m,{d}$ and the original cutoffs.
\end{lemma}

\begin{lemma}[Localization and product square function]\label{lem:localizationtools}
Let $1<q<\infty$, $t_i\geq0$ $(1\leq i\leq m)$, and $\chi_0\in\mathcal S((\R^{d})^m)$. For $V\in L^q_{\vec t}$ and $\lambda$ in a compact subinterval of $(0,\infty)$,
\[
 \norm{\chi_0 V}_{L^q_{\vec t}}\lesssim\norm V_{L^q_{\vec t}}
 \quad\text{and}\quad \norm{V(\lambda\cdot)}_{L^q_{\vec t}}\lesssim\norm V_{L^q_{\vec t}}.
\]
The embedding \eqref{eq:isoembed} holds. The quantities $\sup_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^q_{\vec t}}$ for different fixed dyadic cutoffs satisfying \eqref{eq:partition} are equivalent, with constants locally uniform in $\vec t$. For $1<r<\infty$, $s_i\geq0$, and $v\in\mathcal S'((\R^{d})^m)$, whenever either side is finite,
\begin{equation}\label{eq:productsynthesis}
 \norm v_{L^r_{\vec s}}\eqsim\left\|\left(\sum_{\vec a\in\N^m}2^{2\sum_{i=1}^m s_i a_i}|\Delta_{\vec a}v|^2\right)^{1/2}\right\|_r.
\end{equation}
\end{lemma}

To quantify the loss in the annular estimate \eqref{eq:assembly} and the coefficient estimate \eqref{eq:degreebound}, set $\gamma_q=((q-1)/2-q/r)_+$ for $0\leq q\leq m$. For $\varnothing\ne I\subseteq\{1,\ldots,m\}$ define
\begin{equation}\label{eq:restrictedRF}
 \mathcal R_{r,I}(\va)\coloneqq2^{{d}\int_0^\infty\gamma_{\#\{i\in I:a_i>t\}}\,\mathrm dt}
 \quad\text{and}\quad \RF(\va)\coloneqq\mathcal R_{r,\{1,\ldots,m\}}(\va).
\end{equation}
Ordering $a_{i_1}\geq\cdots\geq a_{i_m}\geq a_{i_{m+1}}\coloneqq0$ gives
\begin{equation}\label{eq:readerfactor}
 \log_2\RF(\vec a)={d}\sum_{k=1}^m \gamma_k(a_{i_k}-a_{i_{k+1}}).
\end{equation}
Indeed, the integrand in \eqref{eq:restrictedRF} equals $\gamma_k$ on $[a_{i_{k+1}},a_{i_k})$.
\begin{lemma}\label{lem:assembly}
If $f_i\in L^2(\R^{d})$ for $1\leq i\leq m$ and $\sup_{j\in\mathcal J}\norm{c_{j,\cdot}}_{\ell^{r,\infty}}\leq D$, then
\begin{equation}
 \norm{\sum_{j\in\mathcal J}W_j(\vec f)}_{2/m}
 \lesssim D\RF(\va)\prod_{i=1}^m(1+a_i)^{1/2}
 \prod_{i=1}^m(1+|u_i|)^Q\prod_{i=1}^m\norm{f_i}_2,\label{eq:assembly}
\end{equation}
where $Q>{d}$ is a fixed even integer. The constant is independent of $\mathcal J$ and $c$.
\end{lemma}
For \eqref{eq:assembly}, we apply Plancherel in one coordinate and Cauchy--Schwarz in the others. Let $I$ and $\Lambda_i$ $(i\in I)$ be nonempty finite sets. For $J\subseteq I$ write $\vk_J=(k_l)_{l\in J}$ and $\Lambda_J=\prod_{l\in J}\Lambda_l$, with $\Lambda_\varnothing=\{()\}$. For an array $c$ on $\Lambda_I$, set
\begin{equation}\label{eq:capacity}
 \mathcal C(c)^2\coloneqq
 \max_{(E_i)}\frac{\sum_{\vk\in\prod_{i\in I} E_i}|c_{\vk}|^2}{\sum_{i\in I}|E_i|},
 \qquad \varnothing\ne E_i\subseteq\Lambda_i\quad(i\in I).
\end{equation}
The denominator counts the coordinate values $(i,k_i)$ available for distributing $|c_{\vk}|^2$. The next lemma splits the complex array with square sums bounded by $\mathcal C(c)^2$.
\begin{lemma}\label{lem:degree}
There is a decomposition $c=\sum_{i\in I}c^{(i)}$ such that, for every $i\in I$,
\begin{equation}\label{eq:load}
 \max_{k_i\in\Lambda_i}\sum_{\vk_{I\setminus\{i\}}\in\Lambda_{I\setminus\{i\}}}|c^{(i)}_{\vk}|^2\leq\mathcal C(c)^2.
\end{equation}

\end{lemma}
\begin{lemma}\label{lem:counting}
Let $2<r<\infty$, $\va\in\N^m$, and $\varnothing\ne I\subseteq\{1,\ldots,m\}$. Suppose $c$ is a complex array on $\prod_{i\in I}\Lambda_i$ with $1\leq|\Lambda_i|\leq C_0 2^{{d}a_i}$ for $i\in I$. Then
\begin{equation}\label{eq:degreebound}
 \mathcal C(c)\lesssim_{m,r,C_0}\norm c_{\ell^{r,\infty}}
 2^{{d}\int_0^\infty\gamma_{\#\{i\in I:a_i>t\}}\,\mathrm dt}.
\end{equation}
\end{lemma}

To combine the projection bounds in \eqref{eq:factorassembly}, fix a nonempty mask $I_0$ and a group of indices with
\[
 Z=\{i\notin I_0:|k_i|\leq2\sqrt {d}+2\}\quad\text{and}\quad I=\{1,\ldots,m\}\setminus Z,
\]
and fixed $(k_l)_{l\in Z}$. For $i\in I$, let $\Lambda_i$ be the set of $k\in\Z^{d}$ for which $M_i(\cdot)e_{u_i}(2^{a_i}\cdot-k)$ is nonzero, restricted to $|k|>2\sqrt {d}+2$ when $i\notin I_0$. In this group, write $W_j$ for the corresponding part of \eqref{eq:W} and $S_{i,j}=(\sum_{k_i\in\Lambda_i}|P_{i,j,k_i}f_i|^2)^{1/2}$.
\begin{lemma}\label{lem:highprojection}
Let $2\leq q<\infty$ and $N>{d}+2$. Then
\begin{equation}\label{eq:highprojectionsquare}
 \norm{(\sum_{j\in\mathcal J} S_{i,j}^2)^{1/2}}_q\lesssim_{N,q} (1+a_i)^{1/2}(1+|u_i|)^{N/2}\norm{f_i}_q.
\end{equation}
\end{lemma}

For $q_i=\infty$, we establish a local Carleson estimate for the square sum over scales bounded by the side length of each cube. Let $\mathcal D_j$ consist of the half-open dyadic cubes in $\R^{d}$ of side $2^{-j}$ and $\mathcal D=\bigcup_{j\in\Z}\mathcal D_j$.
\begin{lemma}\label{lem:carlesonemb}
Let $b_Q\geq0$ for $Q\in\mathcal D$ and suppose
\begin{equation}\label{eq:carlesonbudget}
 \sum_{\substack{Q\in\mathcal D\\Q\subseteq Q_0}}b_Q^2|Q|\leq B^2|Q_0|\qquad(Q_0\in\mathcal D).
\end{equation}
Then for nonnegative $a_Q,g_Q$ and every $0<t<\infty$,
\begin{align}
 \norm{\sum_{Q\in\mathcal D} a_Q b_Q\boldsymbol{1}_Q}_t
 &\lesssim_t B\norm{(\sum_{Q\in\mathcal D} a_Q^2\boldsymbol{1}_Q)^{1/2}}_t,\label{eq:carlesonpair}\\
 \text{and}\quad \norm{\sum_{Q\in\mathcal D} g_Q b_Q^2\boldsymbol{1}_Q}_t
 &\lesssim_t B^2\norm{\sup_{Q\in\mathcal D} g_Q\boldsymbol{1}_Q}_t.\label{eq:carlesonmax}
\end{align}
In particular, with $g_Q^2$ in place of $g_Q$ and $t/2$ in place of $t$,
\begin{equation}\label{eq:carlesonsquare}
 \norm{(\sum_{Q\in\mathcal D} g_Q^2 b_Q^2\boldsymbol{1}_Q)^{1/2}}_t
 \lesssim_t B\norm{\sup_{Q\in\mathcal D} g_Q\boldsymbol{1}_Q}_t.
\end{equation}
\end{lemma}

For an $L^\infty$ factor the following local estimate supplies the Carleson measure condition \eqref{eq:carlesonbudget}.
For functions with compact Fourier support we use their smooth representatives.
\begin{lemma}\leavevmode\label{lem:infiniteprojection}
For $i\in I$ let $S_{i,j}$ be as in \Lemref{lem:highprojection} and set $b_Q=\sup_{x\in Q}S_{i,j}(x)$ for $Q\in\mathcal D_j$. Then
\begin{equation}\label{eq:infiniteprojection}
 \sum_{\substack{Q\in\mathcal D\\Q\subseteq Q_0}}b_Q^2|Q|\lesssim_N (1+a_i)(1+|u_i|)^N\norm{f_i}_\infty^2|Q_0|\qquad(N>{d}+2).
\end{equation}
For $Q\in\mathcal D_j$, $i\in Z$, and fixed $|k_i|\leq2\sqrt {d}+2$,
\begin{equation}\label{eq:localcentral}
 \sup_{y\in Q}|P_{i,j,k_i}f_i(y)|\lesssim P(\va,\vu)\inf_{x\in Q}\M f_i(x).
\end{equation}
If $V_j$ is the Euclidean norm of a finite vector of functions with Fourier supports in $\{|\xi|\leq C2^j\}$, then for $2\leq t<\infty$,
\begin{equation}\label{eq:localsquare}
 \left\|\left(\sum_{j\in\Z}\sum_{Q\in\mathcal D_j}(\sup_Q V_j)^2\boldsymbol{1}_Q\right)^{1/2}\right\|_t\lesssim_t\norm{(\sum_{j\in\Z} V_j^2)^{1/2}}_t.
\end{equation}
\end{lemma}

\begin{lemma}\label{lem:factorassembly}
Let $Z$, $I\ne\varnothing$, and the restricted $W_j$ be the groups and terms of the preceding frequency decomposition. For $2\leq q_l\leq\infty$ and $0<1/q=\sum_{l=1}^m 1/q_l<\infty$, suppose
\[
 |W_j|\leq D\prod_{l\in I}V_{l,j}\prod_{l\in Z}|P_{l,j,k_l}f_l|.
\]
For $l\in I$ with $q_l<\infty$, assume $V_{l,j}$ is the Euclidean norm of a finite vector of functions with Fourier supports in $\{|\xi|\leq C2^j\}$ and $\norm{(\sum_{j\in\mathcal J} V_{l,j}^2)^{1/2}}_{q_l}\lesssim P(\va,\vu)\norm{f_l}_{q_l}$. For $l\in I$ with $q_l=\infty$ take $V_{l,j}=S_{l,j}$. If $|I|=1$, assume also $\supp\widehat W_j\subseteq\{c2^j\leq|\xi|\leq C2^j\}$ for fixed $0<c<C$. Then
\begin{equation}\label{eq:factorassembly}
 \norm{\sum_{j\in\mathcal J} W_j}_q\lesssim DP(\va,\vu)\prod_{l=1}^m\norm{f_l}_{q_l}.
\end{equation}
\end{lemma}

\begin{lemma}\label{lem:vertexendpoint}
If $q_i=2$, $2\leq q_l\leq\infty$ for $l\ne i$, and $1/q=\sum_{l=1}^m 1/q_l$, then
\begin{equation}\label{eq:vertexendpoint}
 \norm{B(c,\vec f)}_q\lesssim P(\va,\vu)\sup_{\substack{j\in\mathcal J\\ k_i\in\Z^{d}}}\Big(\sum_{(k_l)_{l\ne i}\in(\Z^{d})^{m-1}}|c_{j,\vk}|^2\Big)^{1/2}\prod_{l=1}^m\norm{f_l}_{q_l}.
\end{equation}
If $|c_{j,\vk}|\leq\lambda$ and $\sup_{\substack{j\in\mathcal J\\ k_i\in\Z^{d}}}\#\{(k_l)_{l\ne i}\in(\Z^{d})^{m-1}:c_{j,\vk}\ne0\}\leq D_i$, then the supremum in \eqref{eq:vertexendpoint} is at most $\lambda D_i^{1/2}$.
\end{lemma}

\subsection[Proof of Proposition~\ref*{prop:upper}]{\texorpdfstring{Proof of \Propref{prop:upper}}{Proof of Proposition~\ref*{prop:upper}}}\label{subsec:upperconclusion}
\Lemref{lem:coeff} and \Lemref{prop:interpolation} yield the resolution estimate \eqref{eq:localtarget}. Summation by \Lemref{lem:annularreconstruction} then gives \eqref{eq:strictprop}.
\begin{proof}[Proof of \Propref{prop:upper}]
Assume $A_*<\infty$. By \eqref{eq:local}, choose $2<\rho<r$ so close to $r$ that $1/\rho<\min_i s_i/{d}$. Write $S_I=\sum_{i\in I}s_i/{d}$. By \eqref{eq:subsetreader} we can take
\[
 0<\epsilon<\min\left\{\min_i\big(s_i/{d}-\max\{h_i,1/\rho\}\big),\
               \min_{\varnothing\ne I\subseteq\{1,\ldots,m\}}\frac{S_I-J_I}{|I|}\right\}.
\]
For $z_i\coloneqq s_i/{d}-1/\rho-\epsilon$ we have
\[
 z_i>\max\{0,h_i-1/\rho\},\quad
 \sum_{i\in I}z_i>J_I-|I|/\rho,\quad\text{and}\quad {d}z_i-s_i+{d}/\rho=-{d}\epsilon.
\]
For each mask and $j$ retain only the indices with nonzero projections in \eqref{eq:P}. This leaves $W_j$ unchanged. By \eqref{eq:sharp-array} and \eqref{eq:strongrestricted} with $b=\rho$, we obtain the required decay in $\va$ and $\vu$, where ${D_P}$ is the maximum degree of $P$ over the masks:
\begin{align}
 \norm{B(c,\vec f)}_p
 &\lesssim X_\rho(c)P(\va,\vu)2^{{d}\sum_{i=1}^m z_i a_i}\prod_{i=1}^m\norm{f_i}_{H^{p_i}}\notag\\
 &\lesssim A_*P(\va,\vu)\prod_{i=1}^m 2^{({d}z_i-s_i+{d}/\rho)a_i}(1+|u_i|)^{-2M}\norm{f_i}_{H^{p_i}}\notag\\
 &\lesssim A_*2^{-({d}\epsilon/2)\sum_{i=1}^m a_i}\prod_{i=1}^m(1+|u_i|)^{{D_P}-2M}\norm{f_i}_{H^{p_i}}.\label{eq:localtarget}
\end{align}
Here $(1+\sum_i a_i)^{D_P}\lesssim_{\epsilon,{D_P}}2^{({d}\epsilon/2)\sum_i a_i}$ and $1+\sum_i|u_i|\leq\prod_i(1+|u_i|)$.
Set $\kappa=\min(1,p)$ and now choose $M$ with $\kappa(2M-{D_P})>{d}$. For $f_i\in\mathcal S\cap H^{p_i}$ with $\norm{f_i}_{H^{p_i}}\leq1$, \eqref{eq:localtarget} and \eqref{eq:reconstructquasi} bound the $\kappa$th power of $\norm{T_{\sum_{j\in\mathcal J}\sigma\psi(2^{-j}\cdot)}(\vec f)}_p$ by a constant times
\[
 A_*^\kappa\left(\sum_{a=0}^\infty 2^{-\kappa {d}\epsilon a/2}
        \sum_{u\in\Z^{d}}(1+|u|)^{-\kappa(2M-{D_P})}\right)^m\lesssim A_*^\kappa.
\]
Thus \Lemref{lem:annularreconstruction} gives the first bound in \eqref{eq:strictprop}.
For the second inequality in \eqref{eq:strictprop}, we claim that for each $\vec\beta\in(\N^{d})^m$ (with $\partial_i$ acting in $\xi_i$),
\begin{equation}\label{eq:derivative}
 \norm{\prod_{i=1}^m\partial_i^{\beta_i}U_{j,\va}}_{L^{r,\infty}}
\lesssim_{\vec\beta}\norm{\sigma_j}_{L^{r,\infty}_{\vec s}}\prod_{i=1}^m 2^{a_i(|\beta_i|-s_i)}.
\end{equation}
\par
To prove \eqref{eq:derivative}, fix $a\in\N$, $\beta\in\N^{d}$, and $s\geq0$. The normalized derivative multiplier
\[
 m_{a,\beta,s}(\zeta)\coloneqq2^{-a(|\beta|-s)}(2\pi i\zeta)^\beta\varphi_a(\zeta)(1+4\pi^2|\zeta|^2)^{-s/2}
\]
has a uniformly bounded $L^1$ kernel. Indeed, $a=0$ gives a fixed smooth cutoff, and for $a\geq1$ the rescaled symbol $m_{a,\beta,s}(2^a\cdot)$ has uniformly bounded derivatives on a fixed annulus, giving integrable kernel decay by integration by parts. For $1<r<\infty$, the standard Lorentz norm comparison on $\R^N$ (cf.~\Fullcite[Section~1.4]{CFA}) is
\begin{equation}\label{eq:weakequiv}
 \norm v_{r,\infty}\leq \sup_{\substack{E\subseteq\R^N\text{ measurable}\\0<|E|<\infty}}|E|^{1/r-1}\int_E|v(x)|\,\mathrm dx\leq r'\norm v_{r,\infty}.
\end{equation}
Translation invariance and Fubini give $\norm{K*v}_{r,\infty}\leq r'\norm K_1\norm v_{r,\infty}$ for $K\in L^1$. Applying the tensor product of the kernels for $m_{a_i,\beta_i,s_i}$ to $\prod_{i=1}^m(I-\Delta_{\xi_i})^{s_i/2}\sigma_j$ gives \eqref{eq:derivative}.

At $\vec\beta=0$, \eqref{eq:derivative} yields $A_*\lesssim\sup_{j\in\Z}\norm{\sigma_j}_{L^{r,\infty}_{\vec s}}$, proving the second bound in \eqref{eq:strictprop} and completing \Propref{prop:upper}.
\label{endproof:upper}
\end{proof}

\subsection[Proof of Lemma~\ref*{lem:coeff} and Lemma~\ref*{lem:annularreconstruction}]{\texorpdfstring{Proof of \Lemref{lem:coeff} and \Lemref{lem:annularreconstruction}}{Proof of Lemma~\ref*{lem:coeff} and Lemma~\ref*{lem:annularreconstruction}}}\label{sec:coeffsection}
We first prove \eqref{eq:coeffbound} and \eqref{eq:strongrestricted}. The decay in \eqref{eq:coeffbound} then justifies the reconstruction in \Lemref{lem:annularreconstruction}.

\begin{proof}[Proof of \Lemref{lem:coeff}]
Choose $\eta\in C_c^\infty(\R^{d})$ equal to one on $\supp\varphi_0\cup\supp\varphi$. By \eqref{eq:U}, the multiplier $\prod_i\eta(2^{-a_i}\zeta_i)$ fixes $U_{j,\va}$. Its kernel differentiated to order $\beta_i$ in each variable has $L^1$ norm $O_{\vec\beta}(2^{\sum_i a_i|\beta_i|})$ by dilation. Thus \eqref{eq:weakequiv} gives
\[
 \Big\|\prod_{i=1}^m\partial_i^{\beta_i}U_{j,\va}\Big\|_{L^{r,\infty}}
 \lesssim_{\vec\beta} 2^{\sum_{i=1}^m a_i|\beta_i|}\norm{U_{j,\va}}_{L^{r,\infty}}
 \leq A_*2^{\sum_{i=1}^m a_i(|\beta_i|-s_i)}.
\]
For a finite nonempty $F\subsetneq(\Z^{d})^m$, set
\[
 N=|F|,\qquad Q_{\va,\vk}=\prod_{i=1}^m I_{a_i,k_i},\qquad E=\bigcup_{\vk\in F}Q_{\va,\vk},\qquad\text{and}\qquad V=2^{-{d}\sum_{i=1}^m a_i}.
\]
Integration by parts in \eqref{eq:coeff} with $\prod_{i=1}^m(1-\Delta_{y_i})^M$, the substitution $\xi_i=2^{-a_i}(k_i+y_i)$, bounded overlap, and $|E|\leq4^{m{d}}NV$ give
\begin{align*}
 \prod_{i=1}^m(1+|u_i|)^{2M}\sum_{\vk\in F}|c_{j,\vk}^{\va,\vu}|
 &\lesssim_M V^{-1}\sum_{\substack{\vec\beta\in(\N^{d})^m\\|\beta_i|\leq2M,\ 1\leq i\leq m}}
  \int_E\left|\prod_{i=1}^m\big(2^{-a_i|\beta_i|}\partial_i^{\beta_i}\big)U_{j,\va}\right|\,\mathrm d\vec\xi\\
 &\lesssim_M V^{-1}(NV)^{1-1/r} A_*\prod_{i=1}^m 2^{-s_i a_i}\\
 &=A_*N^{1-1/r}\prod_{i=1}^m2^{-(s_i-{d}/r)a_i}.
\end{align*}
The counting-measure version of \eqref{eq:weakequiv} gives
\[
 \norm c_{\ell^{r,\infty}}\eqsim_r\sup_{\substack{F\subsetneq(\Z^{d})^m\\0<|F|<\infty}} |F|^{1/r-1}\sum_{\vk\in F}|c_{\vk}|.
\]
This proves \eqref{eq:coeffbound}. For \eqref{eq:strongrestricted} the empty set is immediate. Otherwise let $K=|F|$ and $c=c_{j,\cdot}^{\va,\vu}$. Counting the choices of each $k_i$ and rearranging $c$ on $F$ give
\[
 K\leq\prod_{i=1}^m(C_0 2^{{d}a_i})\quad\text{and}\quad
 c_F^*(N)\leq N^{-1/r}\norm c_{\ell^{r,\infty}}\quad(1\leq N\leq K).
\]
Since $b<r$, $\sum_{N=1}^K N^{-b/r}\leq rK^{1-b/r}/(r-b)$. Hence
\[
 \norm c_{\ell^b(F)}\lesssim_{b,r} K^{1/b-1/r}\norm c_{\ell^{r,\infty}}
 \lesssim\norm c_{\ell^{r,\infty}}\prod_i2^{{d}a_i(1/b-1/r)}.
\]
Combining with \eqref{eq:coeffbound} gives \eqref{eq:strongrestricted}.
\end{proof}

\begin{proof}[Proof of \Lemref{lem:annularreconstruction}]
For fixed $j,\va,\vk$, the function of $\vec y$ in \eqref{eq:coeff} before modulation is smooth and supported in $(-1,1)^{m{d}}$. Its period-four Fourier series has coefficients $c_{j,\vk}^{\va,\vu}$ with normalization $4^{-m{d}}$ and converges absolutely. Multiplication by $\prod_i\chi_{\rm loc}(y_i)$ keeps the original copy and removes every nonzero translate by $4\Z^{m{d}}$. Thus at $y_i=2^{a_i}\xi_i-k_i$,
\[
 \sum_{\vu\in(\Z^{d})^m}c_{j,\vk}^{\va,\vu}\prod_{i=1}^m e_{u_i}(2^{a_i}\xi_i-k_i)
 =U_{j,\va}(\vec\xi)\prod_{i=1}^m\theta(2^{a_i}\xi_i-k_i).
\]
Summing in $\vk$ yields
\begin{equation}\label{eq:expand}
 U_{j,\va}(\vec\xi)=\sum_{\vk,\vu\in(\Z^{d})^m}c_{j,\vk}^{\va,\vu}\prod_{i=1}^m e_{u_i}(2^{a_i}\xi_i-k_i).
\end{equation}
Fix $j\in\mathcal J$. By \eqref{eq:coeffbound} and the bounded rectangle overlap, for $s_i>{d}/r$ and $2M>{d}$,
\[
 \sup_{\vec\xi\in(\R^{d})^m}\sum_{\substack{\va\in\N^m\\\vu,\vk\in(\Z^{d})^m}}|c_{j,\vk}^{\va,\vu}|\prod_{i=1}^m|e_{u_i}(2^{a_i}\xi_i-k_i)|
 \lesssim A_*\prod_{i=1}^m\left(\sum_{a=0}^\infty2^{-(s_i-{d}/r)a}\sum_{u\in\Z^{d}}(1+|u|)^{-2M}\right)<\infty.
\]
For fixed $j,\va,\vu$ and $\lambda>0$,
\[
 \#\{\vk:|c_{j,\vk}^{\va,\vu}|>\lambda\}\leq
 \lambda^{-r}\norm{c_{j,\cdot}^{\va,\vu}}_{\ell^{r,\infty}}^r<\infty .
\]
Thus $\sup_{|\vk|>K}|c_{j,\vk}^{\va,\vu}|\to0$. At most $5^{m{d}}$ rectangles meet any point, giving a uniform tail bound in $\vk$. The summable majorant in $\va,\vu$ now gives uniform convergence of the full series.
For $h\in\mathcal S((\R^{d})^m)$, the partition in each variable gives
\[
 \left\langle\sum_{\va\in\{0,\ldots,L\}^m}\Delta_{\va}\sigma_j,h\right\rangle
 =\int_{(\R^{d})^m}\widehat\sigma_j(\vec\zeta)\widehat h(-\vec\zeta)\prod_{i=1}^m\left(\sum_{a_i=0}^L\varphi_{a_i}(\zeta_i)\right)\,\mathrm d\vec\zeta\longrightarrow\langle\sigma_j,h\rangle,
\]
by dominated convergence with majorant $C\norm{\sigma_j}_1|\widehat h(-\vec\zeta)|$. This identifies the uniform limit with $\sigma_j$ a.e. We may now multiply the series by the right-hand side of \eqref{eq:mask}. Indeed, on $\supp\psi$ the product $\prod_i L(\xi_i)$ vanishes since $\sqrt m\,\delta<1/2$. Whenever $L(\xi_l)\ne0$ for all $l\ne i$, we have
\[
 2\geq|\xi_i|\geq(1/4-(m-1)\delta^2)^{1/2}>3/8\quad\text{and}\quad H(\xi_i)=C(\xi_i)=1.
\]
This proves \eqref{eq:mask} by expanding $\prod_i(L(\xi_i)+H(\xi_i))$. Dilating by $2^{-j}$, integrating against the Schwartz factors in \eqref{eq:operator}, and summing in $j\in\mathcal J$ gives \eqref{eq:reconstructfinite}. The $\kappa$-triangle inequality gives \eqref{eq:reconstructquasi}.
Assume the uniform bound in \Lemref{lem:annularreconstruction}. First fix $\mathcal J$ and let $\mathcal A,\mathcal U$ exhaust their index sets. By \eqref{eq:reconstructfinite} and Fatou's lemma,
\[
 \norm{T_{\sum_{j\in\mathcal J}\sigma\psi(2^{-j}\cdot)}(\vec f)}_p\leq C\prod_i\norm{f_i}_{H^{p_i}}.
\]
Next take $\mathcal J=\{-N,\ldots,N\}$. By \eqref{eq:partition} and bounded overlap, $C_\psi\norm\sigma_\infty\prod_i|\widehat f_i(\xi_i)|$ dominates the integrand in \eqref{eq:operator}. Dominated convergence and Fatou's lemma give $\norm{T_\sigma(\vec f)}_p\leq C\prod_i\norm{f_i}_{H^{p_i}}$ on Schwartz tests, also when some $p_i=\infty$.

Suppose now that every $p_i<\infty$. By the Frazier--Jawerth analysis and synthesis theorem~\Fullcite[Theorem~2.2]{FJ}, finite sums of the synthesis functions are dense in $H^{p_i}$. Indeed, the square functions of the coefficient tails tend to zero in $L^{p_i}$ by dominated convergence. These finite sums lie in $\mathcal S_0$.
For approximating tuples $\vec f^{\,N},\vec f^{\,M}$ with $B_l=\sup_N\norm{f_l^N}_{H^{p_l}}<\infty$,
\[
 \norm{T_\sigma(\vec f^{\,N})-T_\sigma(\vec f^{\,M})}_{p}^{\kappa}
 \lesssim C^\kappa\sum_{i=1}^m\norm{f_i^N-f_i^M}_{H^{p_i}}^\kappa\prod_{l\ne i}B_l^\kappa\longrightarrow0.
\]
Completeness of $L^p$ gives existence, and comparison of two sequences gives uniqueness.
\end{proof}

\subsection[Proof of Lemma~\ref*{prop:interpolation}]{\texorpdfstring{Proof of \Lemref{prop:interpolation}}{Proof of Lemma~\ref*{prop:interpolation}}}\label{sec:vertexdegree}
\Lemref{lem:degreestrata} gives \eqref{eq:sharp-array} for $p_i\geq2$ and $p\leq2$. If some $p_i<2$, \Lemref{lem:budgetallocation} and \Lemref{lem:finitearrayinterp} interpolate \eqref{eq:sharp-array} in the range $p_i\geq2$ with \eqref{eq:localend2}. For $p>2$, \Lemref{prop:adjoints} reduces to the second case.

\begin{proof}[Proof of \Lemref{prop:interpolation}]
Fix $\va,\vu$, and $I_0$. We prove \eqref{eq:sharp-array} for all fixed annular cutoffs as in \eqref{eq:mask}, allowing the annulus to vary with the cutoffs. We keep the same finite $\mathcal J$ in both endpoint estimates. All constants are independent of $\mathcal J$ and $c$.
\proofcase{1}{$p_i\geq2$ for every $i$ and $p\leq2$}
Here $d_i=0$ and $h_i=1/2-1/p_i$. For each nonempty $I$, the right-hand side of \eqref{eq:highbudgets} is
\[
 \max\left\{\frac{|I|-1}{2}-\frac{|I|}{\rho},\ \sum_{i\in I}(h_i-1/\rho)\right\}.
\]
The first term is controlled by the subset condition in \eqref{eq:arraybudget}, and the second by summing its individual conditions. Thus \Lemref{lem:degreestrata} applies.
\proofcase{2}{Some $p_i<2$}
With the parameters of \Lemref{lem:budgetallocation} set $1/q_i^b=v_i^b$ and $1/q^b=\sum_{i=1}^m v_i^b$ for $b=0,1$. Since $q_i^0\geq2$ and $q^0\leq2$, Case~1 applies at $(\rho_1,\vec z^{\,0})$. On the other line $\lambda_i>{d}/2$ and $\sum_{i\in I}(\lambda_i/{d}-v_i^1)>-1/2$ for every nonempty $I$, as required by \Lemref{lem:L2endpoint}. We obtain
\begin{align*}
 \norm{B(c,\vec f)}_{q^0}&\lesssim X_{\rho_1}(c)P(\va,\vu)2^{{d}\sum_{i=1}^m z_i^0a_i}\prod_{i=1}^m\norm{f_i}_{H^{q_i^0}},\\
 \text{and}\quad \norm{B(c,\vec f)}_{q^1}&\lesssim X_2(c)P(\va,\vu)2^{\sum_{i=1}^m(\lambda_i-{d}/2)a_i}\prod_{i=1}^m\norm{f_i}_{H^{q_i^1}}.
\end{align*}
By homogeneity assume $X_\rho(c)=1$, the zero case being immediate. Keep the zero entries zero and set
\[
 c_{j,\vk}(z)\coloneqq \frac{c_{j,\vk}}{|c_{j,\vk}|}
 |c_{j,\vk}|^{\rho((1-z)/\rho_1+z/2)}\qquad(c_{j,\vk}\ne0).
\]
This finite analytic family is bounded on $0\leq\Re z\leq1$. For every $j$ and $y\in\R$,
\[
 c(\theta)=c\quad\text{and}\quad
 \sum_{\vk}|c_{j,\vk}(iy)|^{\rho_1}=\sum_{\vk}|c_{j,\vk}(1+iy)|^2
 =\sum_{\vk}|c_{j,\vk}|^\rho\leq1.
\]
By \Lemref{lem:budgetallocation}, $v_i^0,v_i^1$ are both positive for finite $p_i$ and both zero otherwise. Each $f_i$ with $p_i=\infty$ stays fixed on both lines. Since $(1-\theta)z_i^0+\theta(\lambda_i/{d}-1/2)=z_i$, \Lemref{lem:finitearrayinterp} gives
\[
 \norm{B(c,\vec f)}_p\lesssim X_\rho(c)P(\va,\vu)2^{{d}\sum_i z_i a_i}\prod_i\norm{f_i}_{H^{p_i}},
\]
where we have restored $X_\rho(c)$ by homogeneity.
\proofcase{3}{$p>2$}
Here $p_l\geq p>2$ for all $l$. Choose $i$ with $a_i=\min_l a_l$, even if $p_i=\infty$, and take $\mathsf S_i$ from \eqref{eq:adjointmap}.
Since $\mathsf S_i^{-1}=\mathsf S_i$ and $|\det\mathsf S_i|=1$, substitution in the pairing of \eqref{eq:operator} with $g\in\mathcal S$ gives
\[
 \int_{\R^{d}}T_{G_j(2^{-j}\cdot)}(\vec f)(x)g(x)\,\mathrm dx =\int_{\R^{d}}T_{(G_j\circ \mathsf S_i)(2^{-j}\cdot)}(f_1,\ldots,f_{i-1},g,f_{i+1},\ldots,f_m)(x)f_i(x)\,\mathrm dx.
\]
Replacing $p_i$ by $p'$ gives
\[
 1<p'<2,\qquad \frac1{p'}+\sum_{l\ne i}\frac1{p_l}=1-\frac1{p_i}=\frac1{p_i'},
 \quad\text{and}\quad 1\leq p_i'<2.
\]
The individual condition at $i$ follows from $z_i>0$. Subsets omitting $i$ are unchanged. For $i\in I$, summing the original individual bounds in \eqref{eq:arraybudget} gives
\[
 \sum_{l\in I}(z_l+1/\rho)>\frac{|I|}2-\sum_{l\in I}\frac1{p_l}\geq\frac{|I|}2-\frac1p=\frac{|I|-1}2+\left(\frac1{p'}-\frac12\right).
\]
Thus \eqref{eq:arraybudget} holds with the same $\vec z$. The partition in \Lemref{prop:adjoints} decomposes \eqref{eq:preserveexpansion} into admissible masks. For each mask and mode $\vec U$, discarding inactive indices can only decrease $X_\rho(\widetilde c^{\vec U})$. Case~2 then bounds the corresponding sum over $j\in\mathcal J$ in $L^{p_i'}$. Choose ${D_P}$ bounding the polynomial degrees for all masks and choices of $i$, then $2N>{D_P}+{d}$ in \eqref{eq:preservecoeff}. The factor to be summed in $\vec U$ is
\[
 (1+\textstyle\sum_{l=1}^m a_l)^{D_P}(1+\textstyle\sum_{l=1}^m|u_l|)^{2mN}
 \prod_{l=1}^m(1+|U_l|)^{{D_P}-2N}.
\]
This is summable in $\vec U$ and $p_i'\geq1$. The $L^{p_i'}$ limit is the partial adjoint by uniform absolute convergence of \eqref{eq:preserveexpansion} for each $j$. When $p_i=\infty$ we pair this $L^1$ limit with the given $f_i\in\mathcal S$ using $\norm{f_i}_\infty$. In all cases, H\"older's inequality and the supremum over $g\in\mathcal S$ with $\norm g_{p'}\leq1$ give
\[
 \norm{B(c,\vec f)}_p\lesssim X_\rho(c)P(\va,\vu)2^{{d}\sum_{l=1}^m z_l a_l}\prod_{l=1}^m\norm{f_l}_{p_l}.
\]
This completes the proof of \Lemref{prop:interpolation}.
\end{proof}

\subsection[Proof of Lemma~\ref*{lem:annularsynthesis}, Lemma~\ref*{lem:L2endpoint}, and Lemma~\ref*{lem:finitearrayinterp}]{\texorpdfstring{Proof of \Lemref{lem:annularsynthesis}, \Lemref{lem:L2endpoint}, and \Lemref{lem:finitearrayinterp}}{Proof of Lemma~\ref*{lem:annularsynthesis}, Lemma~\ref*{lem:L2endpoint}, and Lemma~\ref*{lem:finitearrayinterp}}}
The annular synthesis estimate controls the Hardy-space approximations. The $\ell^2$ estimate and the analytic interpolation lemma are the two tools used in Case~2 of \Lemref{prop:interpolation}.

\begin{proof}[Proof of \Lemref{lem:annularsynthesis}]
Let $D_l$ be the annular Littlewood--Paley projections with a partition of unity off zero. Set $P_j(x)=\sup_{y\in\R^{d}}|z_j(x-y)|(1+2^j|y|)^{-L}$ with $L>{d}/\min(t,2)$. By annular overlap, $D_lz_j=0$ for $|l-j|>C_{c,C}$ and $|D_lz_j|\lesssim P_j$ otherwise. The Hardy-space characterization and the Peetre maximal inequality in~\Fullcite[(2.2) and Lemma~2.1(1)]{GP} give
\begin{align*}
 \norm{\sum_{j\in\mathcal J}z_j}_{H^t}
 &\lesssim\left\|\left(\sum_{l\in\Z}\left|\sum_{\substack{j\in\mathcal J\\|l-j|\leq C_{c,C}}}D_lz_j\right|^2\right)^{1/2}\right\|_t\\
 &\lesssim\left\|\left(\sum_{j\in\mathcal J}P_j^2\right)^{1/2}\right\|_t
 \lesssim\left\|\left(\sum_{j\in\mathcal J}|z_j|^2\right)^{1/2}\right\|_t.
\end{align*}
The single-annulus equivalence follows by taking one term and using $\norm z_t\lesssim\norm z_{H^t}$.
\end{proof}

\begin{proof}[Proof of \Lemref{lem:L2endpoint}]
We claim that for $V\in\mathcal S((\R^{d})^m)$, $1<b<\infty$, $t_i\geq0$, $R_i\geq1$, and an integer $M$ with $2M>\max_{1\leq i\leq m}t_i$,
\begin{equation}\label{eq:scaled}
 \norm{\prod_{i=1}^m (I-\Delta_{\xi_i})^{t_i/2} V}_b\lesssim
 \prod_{i=1}^m R_i^{t_i}\sum_{\substack{\vec\beta\in(\N^{d})^m\\|\beta_i|\leq2M,\ 1\leq i\leq m}}\prod_{i=1}^m R_i^{-|\beta_i|}\norm{\prod_{i=1}^m\partial_i^{\beta_i}V}_b.
\end{equation}
\par
For \eqref{eq:scaled}, the one-variable factorization is, for $R\geq1$ and $2M>t$,
\begin{gather*}
 (I-\Delta)^{t/2}=R^t m_{t,R}(D)(I-R^{-2}\Delta)^M,\quad\text{where}\quad m_{t,R}(u)\coloneqq\frac{(R^{-2}+4\pi^2|u/R|^2)^{t/2}}{(1+4\pi^2|u/R|^2)^M}.\\
 \sup_{R\geq1}\sup_{u\ne0}|u|^{|\nu|}|\partial^\nu m_{t,R}(u)|\lesssim_\nu1\qquad(|\nu|\leq {d}+2).
\end{gather*}
Differentiation gives the uniform Mikhlin bounds for $m_{t,R}$. By Mikhlin's theorem in each variable and Fubini's theorem,
\[
 \left\|\prod_{i=1}^m (I-\Delta_{\xi_i})^{t_i/2}V\right\|_b
 \lesssim\prod_{i=1}^m R_i^{t_i}\left\|\prod_{i=1}^m(I-R_i^{-2}\Delta_{\xi_i})^M V\right\|_b.
\]
Expanding the integer powers yields \eqref{eq:scaled}.

For the finite array in \eqref{eq:arraynorm}, the multiplier is $\sum_{j\in\mathcal J}G_j(2^{-j}\cdot)$ with $G_j$ as defined before \eqref{eq:adjointmap}. At least one $M_i$ vanishes near zero, and all have compact support. Hence $G_j(2^{l-j}\cdot)\psi=0$ unless $|j-l|\leq C$. In this range, $2^{j-l}Q_{\va,\vk}$, where $Q_{\va,\vk}=\prod_{i=1}^m2^{-a_i}(k_i+[-2,2]^{d})$, have bounded overlap and volume $\eqsim 2^{-{d}\sum_{i=1}^m a_i}$. For $|j-l|\leq C$, the bounded overlap and the derivative bounds on each rectangle give
\[
 \left\|\prod_{i=1}^m\partial_i^{\nu_i}[G_j(2^{l-j}\cdot)\psi]\right\|_2^2
 \lesssim\sum_{\vk\in(\Z^{d})^m}|c_{j,\vk}|^2\prod_{i=1}^m 2^{(2|\nu_i|-{d})a_i}(1+|u_i|)^{2|\nu_i|}.
\]
Using \eqref{eq:scaled} with $b=2$, $t_i=\lambda_i$, $M=M_0$, and $R_i=2^{a_i}$, we estimate the dyadic $L^2_{\vec\lambda}$ norm needed for \eqref{eq:localend2}:
\begin{align*}
 \left\|\psi\sum_{j\in\mathcal J}G_j(2^{l-j}\cdot)\right\|_{L^2_{\vec\lambda}}
 &\lesssim\sum_{\substack{j\in\mathcal J\\|j-l|\leq C}}
 \sum_{\substack{\vec\nu\in(\N^{d})^m\\|\nu_i|\leq2M_0,\ 1\leq i\leq m}}
 2^{\sum_{i=1}^m a_i(\lambda_i-|\nu_i|)}
 \left\|\prod_{i=1}^m\partial_i^{\nu_i}[G_j(2^{l-j}\cdot)\psi]\right\|_2\\
 &\lesssim\sum_{\substack{j\in\mathcal J\\|j-l|\leq C}}
 \norm{c_{j,\cdot}}_{\ell^2}\prod_{i=1}^m 2^{a_i(\lambda_i-{d}/2)}(1+|u_i|)^{2M_0}\\
 &\lesssim X_2(c)\prod_{i=1}^m 2^{a_i(\lambda_i-{d}/2)}(1+|u_i|)^{2M_0}.
\end{align*}
The factors $2^{-a_i|\nu_i|}$ cancel the derivative losses $2^{a_i|\nu_i|}$, uniformly in $l$.
The supremum over $l\in\Z$ gives the uniform dyadic $L^2_{\vec\lambda}$ bound for the multiplier of $B(c,\vec f)$. For $r=2$, condition~(1.7) of Grafakos and Park~\Fullcite[Theorem~1.1]{GP} is exactly $\lambda_i>{d}/2$ and $\sum_{i\in I}(\lambda_i/{d}-1/q_i)>-1/2$ for each nonempty $I$. Their estimate~(1.8) gives \eqref{eq:localend2} on Schwartz tests, including $q_i=\infty$.
\end{proof}

\begin{proof}[Proof of \Lemref{lem:finitearrayinterp}]
If $p_i=\infty$ then $q_i^0=q_i^1=\infty$. Keep $F_i(z)=f_i\in\mathcal S$ fixed at every such position.
\proofdirection{Lebesgue exponents}
Suppose all $q_i^b\geq2$. When $p_i<\infty$, one endpoint may be infinite. For each boundary value of $z$, the finite sum $B(c(z),\cdot)$ has a Schwartz convolution kernel. For bounded compactly supported simple functions, mollification with a nonnegative $C_c^\infty$ approximate identity preserves the endpoint norm bounds, including $L^\infty$. Dominated convergence against this kernel and Fatou's lemma give the endpoint estimates on these simple functions.
For $p_i<\infty$, take such a function with $\norm{f_i}_{p_i}=1$ and set
\[
 F_i(z,x)\coloneqq\frac{f_i(x)}{|f_i(x)|}|f_i(x)|^{p_i((1-z)/q_i^0+z/q_i^1)}\quad(f_i(x)\ne0)
 \quad\text{and}\quad F_i(z,x)\coloneqq0\quad(f_i(x)=0).
\]
Then $F_i(\theta)=f_i$ and $\norm{F_i(b+iy)}_{q_i^b}=1$, including $q_i^b=\infty$. Homogeneity restores the general norm.
\proofdirection{Hardy exponents}
If some $q_i^b<2$, the hypotheses give $I_\infty=\{i:q_i^0=\infty\}=\{i:q_i^1=\infty\}$. We interpolate the remaining factors in Hardy spaces (cf.~\cite{JJ}). Let $\mathcal D$ be the family of half-open dyadic cubes in $\R^{d}$.
Fix $i\notin I_\infty$ and take $f_i\in\mathcal S_0$. Choose a Frazier--Jawerth analysis and synthesis pair $\eta,\vartheta$. For a cube $Q$ of lower corner $x_Q$ and side $\ell(Q)$, set $\eta_Q\coloneqq |Q|^{-1/2}\eta((\cdot-x_Q)/\ell(Q))$ and define $\vartheta_Q$ likewise. By~\Fullcite[Lemma~2.1 and Theorem~2.2]{FJ} (with $\dot F^{0,2}_t=H^t$ modulo polynomials, $0<t<\infty$), for $\mathbf d=(d_Q)_{Q\in\mathcal D}$ with $d_Q=\int_{\R^{d}}f_i(x)\overline{\eta_Q(x)}\,\mathrm dx$ and $G_e=(\sum_{Q\in\mathcal D}|e_Q|^2|Q|^{-1}\boldsymbol1_Q)^{1/2}$,
\[
 f_i=\sum_{Q\in\mathcal D}d_Q\vartheta_Q,\qquad\norm{G_{\mathbf d}}_{p_i}\lesssim\norm{f_i}_{H^{p_i}},\qquad\text{and}\qquad\norm{\sum_{Q\in\mathcal D}e_Q\vartheta_Q}_{H^{q_i^b}}\lesssim\norm{G_e}_{q_i^b}.
\]
Only finitely many levels meet $\supp\widehat f_i$. At each such level the coefficients decay faster than any power of $|x_Q|$. Hence the series converges in $\mathcal S$. The identity modulo polynomials is exact since the difference is Schwartz.

Truncate $\mathbf d$ to a finite set $\mathcal F$ (and extend by zero). Define
\[
 L=\norm{G_{\mathbf d}}_{p_i},\qquad A_Q=\Big(\sum_{\substack{R\in\mathcal F\\R\supseteq Q}}|d_R|^2/|R|\Big)^{1/2},\qquad\text{and}\qquad\alpha(z)=p_i((1-z)/q_i^0+z/q_i^1).
\]
Set $d_Q(z)=d_Q(A_Q/L)^{\alpha(z)-1}$ for $d_Q\ne0$, and zero otherwise. If $L=0$ take the zero family. Since $\alpha(\theta)=1$, $d_Q(\theta)=d_Q$. At $x$ the nonzero cubes form a chain $Q_1\supsetneq\cdots\supsetneq Q_N$. With $t_j=A_{Q_j}^2$ and $t_0=0$, $t_j-t_{j-1}=|d_{Q_j}|^2/|Q_j|$ and $t_N=G_{\mathbf d}(x)^2$. Integration for $0<\alpha<1$ and monotonicity for $\alpha\geq1$ give
\begin{equation}\label{eq:chainpower}
 \sum_{j=1}^N(t_j-t_{j-1})t_j^{\alpha-1}\leq\max\{1,1/\alpha\}t_N^\alpha.
\end{equation}
Here $\alpha_b=p_i/q_i^b>0$ on both lines since $i\notin I_\infty$. By \eqref{eq:chainpower}, $G_{\mathbf d(b+iy)}^2\lesssim L^{2(1-\alpha_b)}G_{\mathbf d}^{2\alpha_b}$. By synthesis, $F_i(z)=\sum_{Q\in\mathcal F}d_Q(z)\vartheta_Q$ satisfies
\begin{equation}\label{eq:finitehardyfamily}
 \sup_{y\in\R}\norm{F_i(b+iy)}_{H^{q_i^b}}\lesssim L^{1-\alpha_b}\norm{G_{\mathbf d}}_{p_i}^{\alpha_b}=L\lesssim\norm{f_i}_{H^{p_i}}.
\end{equation}

\proofdirection{Interpolation and limits}
In both constructions $h(z,x)\coloneqq B(c(z),\vec F(z))(x)$ is a finite linear combination of fixed functions with bounded analytic coefficients. On $\Re z=b$ write harmonic measure at $\theta$ as $\lambda_b\,\mathrm d\nu_b$, where $\lambda_0=1-\theta$, $\lambda_1=\theta$, and $\nu_b$ is a probability measure. Hirschman's strip inequality~\Fullcite[Lemma~1.2]{GM} and Jensen's inequality control $|h(\theta,x)|$. After raising to the power $p$, H\"older's inequality in $x$ uses exponents $q^b/(p\lambda_b)$. Both exceed one since $\sum_b p\lambda_b/q^b=1$, even when $p<1$. Thus
\begin{align*}
 |h(\theta,x)|&\leq\prod_{b=0}^1\left(\int_{\R}|h(b+iy,x)|^{q^b}\,\mathrm d\nu_b(y)\right)^{\lambda_b/q^b},\\
 \text{and}\quad \norm{h(\theta,\cdot)}_p&\leq\prod_{b=0}^1\left(\int_{\R}\norm{h(b+iy,\cdot)}_{q^b}^{q^b}\,\mathrm d\nu_b(y)\right)^{\lambda_b/q^b}\lesssim K_0^{1-\theta}K_1^\theta\prod_{i=1}^m\norm{f_i}_{H^{p_i}}.
\end{align*}
In the Lebesgue case, approximate each finite-exponent Schwartz function pointwise by compactly supported simple functions dominated by $2|f_i|$. Dominated convergence against the kernel and Fatou's lemma give \eqref{eq:finitearrayinterp}. In the Hardy case, let $\mathcal F$ exhaust the expansion in $\mathcal S$ and use Fatou's lemma. For a general Schwartz test with $p_i<\infty$, use $f_{i,N}=\sum_{l=-N}^ND_l f_i$ with the partition from \Lemref{lem:annularsynthesis}. By \eqref{eq:synthesis},
\[
 \sup_{N\geq1}\norm{f_{i,N}}_{H^{p_i}}\lesssim\norm{(\sum_{l\in\Z}|D_lf_i|^2)^{1/2}}_{p_i}\lesssim\norm{f_i}_{H^{p_i}},\quad
 |\widehat f_{i,N}|\lesssim|\widehat f_i|,\quad\text{and}\quad\widehat f_{i,N}\to\widehat f_i\text{ off zero}.
\]
Dominated convergence in the bounded multiplier integral and Fatou prove \eqref{eq:finitearrayinterp}.
\end{proof}

\subsection[Proofs of Lemmas~\ref*{lem:degreestrata}--\ref*{lem:localizationtools}]{\texorpdfstring{Proofs of \hyperref[lem:degreestrata]{Lemmas~\ref*{lem:degreestrata}}--\hyperref[lem:localizationtools]{\ref*{lem:localizationtools}}}{Proofs of Lemmas~\ref*{lem:degreestrata}--\ref*{lem:localizationtools}}}
The degree strata control the range $p_i\geq2$, $p\leq2$. The budget allocation and the partial adjoint give the remaining two cases of \Lemref{prop:interpolation}.

\begin{proof}[Proof of \Lemref{lem:degreestrata}]
Let $D=X_\rho(c)>0$. For each $j$, \eqref{eq:P} allows at most $C_0 2^{{d}a_i}$ values of $k_i$.
\proofdirection{Coefficient sizes and coordinate counts}
For $v\in\N$ set
\[
 E_j(v)=\{\vk:2^{-v-1}D<|c_{j,\vk}|\leq2^{-v}D\}\quad\text{and}\quad N=2^{\rho(v+1)}\geq|E_j(v)|.
\]
For $\ell_i\in\N$ group the values of the $i$th coordinate by multiplicity,
\[
 \Lambda_{i,j}(\ell_i)=\{u\in\Z^{d}:2^{\ell_i}\leq\#\{\vk\in E_j(v):k_i=u\}<2^{\ell_i+1}\}.
\]
Fix $v,\vec\ell$ and restrict each $E_j(v)$ to $\prod_{i=1}^m\Lambda_{i,j}(\ell_i)$. A nonempty class requires $2^{\ell_i}\leq |E_j(v)|\leq C_0^m 2^{{d}\sum_{l=1}^m a_l}$. The following counts use the original set $E_j(v)$, even after the class restriction. For a class that is nonempty for at least one $j\in\mathcal J$, set
\begin{align*}
 L_i=\min\{C_0 2^{{d}a_i},N2^{-\ell_i}\},\quad
 Y=\min\{N,\textstyle\prod_{i=1}^m L_i\},\quad\text{and}\quad x_i=\log_2 L_i.
\end{align*}
Let $E_j^{\vec\ell}=E_j(v)\cap\prod_{i=1}^m\Lambda_{i,j}(\ell_i)$. Then
\begin{align*}
 2^{\ell_i}|\Lambda_{i,j}(\ell_i)|&\leq |E_j(v)|\leq N,\\
 |\Lambda_{i,j}(\ell_i)|&\leq L_i,\qquad
 |E_j^{\vec\ell}|\leq Y,\quad\text{and}\quad L_i\leq N2^{-\ell_i}.
\end{align*}
Fixing $k_i$ gives two bounds,
\[
 \#\{\vk\in E_j^{\vec\ell}:k_i=u\}\leq\min\left\{2^{\ell_i+1},\prod_{\substack{1\leq l\leq m\\l\ne i}}L_l\right\}\qquad(u\in\Z^{d}).
\]
Consequently,
\begin{equation}\label{eq:actualdegree}
 \min\{2^{\ell_i+1},\textstyle\prod_{\substack{1\leq l\leq m\\l\ne i}}L_l\}\leq \min\{2N/L_i,\textstyle\prod_{\substack{1\leq l\leq m\\l\ne i}}L_l\}\leq 2Y/L_i
\end{equation}
by the definitions of $L_i$ and $Y$. In a nonempty class both quantities in the minimum defining $L_i$ are at least one. Consequently, $0\leq x_i\leq {d}a_i+\log_2 C_0$.

\proofdirection{Choice of the interpolation weights}
By \eqref{eq:actualdegree}, the $i$th vertex in \eqref{eq:vertexendpoint} has coefficient bound $2^{-v}D(2Y/L_i)^{1/2}$. Let $w_i=1/p_i$. The admissible weights satisfy
\[
 \sum_{i=1}^m\theta_i=1\quad\text{and}\quad0\leq\theta_i\leq2w_i\qquad(1\leq i\leq m).
\]
The geometric mean of the vertex bounds contains
\[
 \prod_{i=1}^m(2Y/L_i)^{\theta_i/2}=(2Y)^{1/2}2^{-\frac12\sum_{i=1}^m\theta_i x_i}.
\]
Choose $b>\rho$ close enough to $\rho$ that \eqref{eq:highbudgets} still holds with $c_b=1/2-1/b$. Order $x_{i_1}\geq\cdots\geq x_{i_m}$, write $I_k=\{i_1,\ldots,i_k\}$, and take
\[
 \theta_{i_k}\coloneqq\min\Big\{2w_{i_k},\big(1-2\sum_{h<k}w_{i_h}\big)_+\Big\}
 \quad\text{and}\quad
 \sum_{i\in I_k}\theta_i=\min\Big\{1,2\sum_{i\in I_k}w_i\Big\}.
\]
Since $\sum_i w_i\geq1/2$, the weights sum to one. By \eqref{eq:highbudgets} with $b$ in place of $\rho$,
\begin{equation}\label{eq:strictprefix}
 k c_b-\frac12\sum_{i\in I_k}\theta_i
 = k c_b-\min\Big\{1/2,\sum_{i\in I_k} w_i\Big\}<\sum_{i\in I_k}z_i.
\end{equation}
For each $i$ with $\theta_i>0$, choose the exponents in \Lemref{lem:vertexendpoint} by
\[
 1/q_l^{(i)}=\begin{cases}1/2,&l=i,\\ (w_l-\theta_l/2)/(1-\theta_l),&l\ne i.\end{cases}
\]
For $l\ne i$ we have $\theta_l<1$ and $0\leq w_l-\theta_l/2\leq(1-\theta_l)/2$. Thus every $q_l^{(i)}\geq2$ and
\[
 \sum_{i:\theta_i>0}\frac{\theta_i}{q_l^{(i)}}=\frac{\theta_l}{2}+\left(w_l-\frac{\theta_l}{2}\right)=w_l.
\]
This also holds if $\theta_l=1$, since then $w_l=1/2$. In particular $\sum_i w_i=1/2$ gives $\theta_i=2w_i$ and $q_l^{(i)}=\infty$ whenever $l\ne i$ and $\theta_i>0$.
List the positive weights in order as $\theta_{j_1},\ldots,\theta_{j_s}$. Starting with \eqref{eq:vertexendpoint} for $j_1$, apply \Lemref{lem:finitearrayinterp} successively with the array fixed and parameter $\theta_{j_k}/\sum_{h=1}^k\theta_{j_h}$ at step $k\geq2$. All intermediate exponents for the factors are at least two. Thus the lemma applies even when the infinite exponents occur in different positions at successive vertices.
There are finitely many orderings, hence the exponents and interpolation constants range over a fixed finite set. Up to $P(\va,\vu)$ the geometric mean is bounded by
\begin{equation}\label{eq:deginterpolate}
 2^{-v}D\prod_{i=1}^m(2Y/L_i)^{\theta_i/2} \lesssim 2^{-v}D N^{1/b}Y^{1/2-1/b}\prod_{i=1}^m L_i^{-\theta_i/2} \lesssim D2^{-v(1-\rho/b)}2^{\sum_{i=1}^m(c_b-\theta_i/2)x_i}.
\end{equation}
Here $Y\leq N$, $Y\leq\prod_{i=1}^m L_i$, and $c_b>0$. The decay in $v$ comes from $2^{-v}N^{1/b}=2^{\rho/b}2^{-v(1-\rho/b)}$. Set $x_{i_{m+1}}=0$. The differences $x_{i_k}-x_{i_{k+1}}$ are nonnegative. Summation by parts and \eqref{eq:strictprefix} give
\begin{align*}
 \sum_{i=1}^m(c_b-\theta_i/2)x_i
 &=\sum_{k=1}^m(x_{i_k}-x_{i_{k+1}})\left(kc_b-\tfrac12\sum_{i\in I_k}\theta_i\right)\\*
 &\leq\sum_{k=1}^m(x_{i_k}-x_{i_{k+1}})\sum_{i\in I_k}z_i\\*
 &=\sum_{i=1}^m z_i x_i\leq {d}\sum_{i=1}^m z_i a_i+C.
\end{align*}
Set $\kappa=\min(1,p)$. Write $c^{v,\vec\ell}$ for the array in the class indexed by $v,\vec\ell$. The class estimates, the summation by parts following \eqref{eq:strictprefix}, and the $\kappa$-triangle inequality give
\[
 \norm{B(c,\vec f)}_p^\kappa
 \leq\sum_{v\in\N}\sum_{\vec\ell\in\N^m}\norm{B(c^{v,\vec\ell},\vec f)}_p^\kappa \lesssim D^\kappa P(\va,\vu)^\kappa 2^{\kappa {d}\sum_{i=1}^m z_i a_i}\prod_{i=1}^m\norm{f_i}_{p_i}^\kappa
 \sum_{v=0}^\infty 2^{-v\kappa(1-\rho/b)} .
\]
For each $v$, there are at most $O_{m,{d}}((1+\sum_{i=1}^m a_i)^m)$ nonempty classes $\vec\ell$, whose count is absorbed into $P(\va,\vu)$. Since $b>\rho$, the last series converges. Taking the $\kappa$th root and recalling $D=X_\rho(c)$ proves \eqref{eq:sharp-array}.
\end{proof}

\begin{proof}[Proof of \Lemref{lem:budgetallocation}]
Choose $\epsilon>0$ such that $\zeta_i\coloneqq z_i-2\epsilon>0$ still satisfies \eqref{eq:arraybudget}. Set
\[
 d_i=(1/p_i-1/2)_+,\qquad h_i=(1/2-1/p_i)_+,\quad\text{and}\quad c_\rho=1/2-1/\rho.
\]
Split $\zeta_i$ into the losses for the two interpolation estimates as follows.
\begin{align*}
 \beta_i&\coloneqq\min\{d_i,\zeta_i\},\qquad\alpha_i\coloneqq(\zeta_i-d_i)_+,\quad\text{and}\quad\alpha_i+\beta_i=\zeta_i,\\
 L_*&\coloneqq\sum_{i=1}^m(d_i-\beta_i)\quad\text{and}\quad H_*\coloneqq\sum_{i=1}^m(c_\rho-\alpha_i)_+.
\end{align*}
The admissible interpolation parameter is determined by these two deficits.
Since $\alpha_i=(\zeta_i-d_i)_+$ and $d_i-\beta_i=(d_i-\zeta_i)_+$, we have $(c_\rho-\alpha_i)_++d_i-\beta_i=(c_\rho+d_i-\zeta_i)_+$. For $J=\{i:d_i>\zeta_i\}$, \eqref{eq:arraybudget} yields
\begin{align}
 H_*+L_*&=\sum_{i=1}^m(c_\rho+d_i-\zeta_i)_+=\max_{I\subseteq\{1,\ldots,m\}}\sum_{i\in I}(c_\rho+d_i-\zeta_i)<1/2,\label{eq:splitdeficit}\\
 \text{and}\quad L_*&=\sum_{i\in J}(d_i-\zeta_i)<1/2-|J|c_\rho\leq1/\rho\quad\text{if }J\ne\varnothing.\label{eq:lowdeficit}
\end{align}
If $J=\varnothing$, then $L_*=0$. Thus $L_*<\min\{1/\rho,1/2-H_*\}$. Choose
\begin{equation}\label{eq:newparameter}
 L_*<t<\min\{1/\rho,1/2-H_*\},\quad
 \theta\coloneqq2t,\quad\text{and}\quad \frac1\rho=\frac{1-\theta}{\rho_1}+\frac\theta2.
\end{equation}
Then $0<1/\rho_1=(1/\rho-t)/(1-2t)<1/2$ and $(1-\theta)c_{\rho_1}=c_\rho$. To keep both endpoint exponents finite whenever $p_i<\infty$, let $J_t\coloneqq\{i:2<p_i<\infty,\ h_i\geq t\}$. By the strict individual inequalities in \eqref{eq:arraybudget}, choose $0<\delta<1/2$ such that
\[
 0<\theta\delta<\min\{1/p_i,\zeta_i+\epsilon-h_i+1/\rho\}\qquad(i\in J_t).
\]
Define
\[
 v_i^1\coloneqq\begin{cases}
  1/2+d_i/\theta,&p_i\leq2,\\
  1/2-h_i/\theta,&2<p_i<\infty,\ h_i<t,\\
  \delta,&i\in J_t,\\
  0,&p_i=\infty
 \end{cases}
 \quad\text{and}\quad v_i^0\coloneqq\frac{1/p_i-\theta v_i^1}{1-\theta}.
\]
In the first two cases $v_i^0=1/2$. For $i\in J_t$,
\[
 0<1/p_i-\theta\delta<1/p_i\leq(1-\theta)/2
 \quad\Longrightarrow\quad 0<v_i^0<1/2.
\]
Since some $p_i<2$, we have
\[
 v_i^0,v_i^1>0\ \Longleftrightarrow\ p_i<\infty,\quad 0\leq v_i^0\leq1/2,\quad\text{and}\quad \sum_{i=1}^m v_i^0\geq1/2.
\]
We set
\[
 z_i^0\coloneqq\frac{\alpha_i+\epsilon}{1-\theta}\quad\text{and}\quad \frac{\lambda_i}{{d}}\coloneqq\frac12+\frac{\beta_i+\epsilon}{\theta}.
\]
We verify the subset conditions on the $\rho_1$ line first. Since $H_*<(1-\theta)/2$ and $(1-\theta)c_{\rho_1}=c_\rho$, every nonempty $I$ satisfies
\[
 (1-\theta)\sum_{i\in I}z_i^0
 =|I|\epsilon+\sum_{i\in I}\alpha_i \geq |I|\epsilon+|I|c_\rho-H_* >(1-\theta)(|I|c_{\rho_1}-1/2).
\]
It remains to check $(1-\theta)(c_{\rho_1}-v_i^0)<\alpha_i+\epsilon$ for each $i$. Indeed,
\[
 (1-\theta)(c_{\rho_1}-v_i^0)=\begin{cases}
 t-1/\rho,&p_i\leq2\text{ or }h_i<t,\\
 h_i-1/\rho+\theta\delta,&2<p_i<\infty,\ h_i\geq t,\\
 c_\rho,&p_i=\infty.
 \end{cases}
\]
The first value is negative by \eqref{eq:newparameter}. In the other two cases $\alpha_i=\zeta_i$, and the bounds follow from the choice of $\delta$ and $\zeta_i>h_i-1/\rho=c_\rho$ in \eqref{eq:arraybudget}, respectively. Summing the individual inequalities over $I$ and combining with $\sum_{i\in I}z_i^0>|I|c_{\rho_1}-1/2$ gives
\[
 \sum_{i\in I}z_i^0>|I|c_{\rho_1}-\min\{1/2,\textstyle\sum_{i\in I}v_i^0\}.
\]
Since $d_i^0=0$ and $h_i^0=1/2-v_i^0$, these are precisely \eqref{eq:arraybudget} at $(\rho_1,(1/v_i^0)_i)$. For \eqref{eq:localend2}, use $\lambda_i>{d}/2$, $v_i^1\leq1/2+d_i/\theta$, and $L_*<t=\theta/2$ to obtain
\begin{align*}
 \sum_{i\in I}(\lambda_i/{d}-v_i^1)
 &\geq\frac1\theta\sum_{i\in I}(\beta_i+\epsilon-d_i)
 \geq\frac{|I|\epsilon-L_*}{\theta}>-\frac12,\\
 \text{and}\quad (1-\theta)z_i^0+\theta(\lambda_i/{d}-1/2)&=\alpha_i+\beta_i+2\epsilon=z_i.\qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of \Lemref{prop:adjoints}]
Take $a_i=\min_l a_l$. The map $\mathsf S_i$ in \eqref{eq:adjointmap} interchanges $\eta_i$ and $-\sum_l\eta_l$. Since $\mathsf S_i^2=\mathrm{Id}$ and $|\mathsf S_i\vec\eta|^2=\sum_{\substack{1\leq l\leq m\\l\ne i}}|\eta_l|^2+|\sum_{l=1}^m\eta_l|^2\leq(m+1)|\vec\eta|^2$, the bounds $\delta/2\leq|\vec\xi|\leq3\sqrt m$ on $\supp G_j$ give, on $\supp(G_j\circ\mathsf S_i)$,
\[
 c_*\leq|\vec\eta|\leq C_*,\quad\text{where}\quad
 c_*\coloneqq\frac{\delta}{2\sqrt{m+1}}\quad\text{and}\quad C_*\coloneqq3\sqrt{m(m+1)}.
\]
For $Q_{\va,\vec v}=\prod_{l=1}^m2^{-a_l}(v_l+[-2,2]^{d})$ with $\vec v\in(\Z^{d})^m$, define the coefficients as in \eqref{eq:coeff} by
\[
 \widetilde c_{j,\vec v}^{\vec U}=4^{-m{d}}\int_{[-2,2]^{m{d}}}G_j\big(\mathsf S_i((2^{-a_l}(v_l+t_l))_{l=1}^m)\big)\prod_{l=1}^m\big(\theta(t_l)e^{-2\pi i U_l\cdot t_l/4}\big)\,\mathrm d\vec t.
\]
In the integrand the arguments of $e_{u_l}$ are $v_l+t_l-k_l$ for $l\ne i$ and $-v_i-t_i-k_i-\sum_{\substack{1\leq l\leq m\\l\ne i}}2^{a_i-a_l}(v_l+t_l)$ for $l=i$. Since $|t_l|_\infty\leq1$ on $\supp\theta$, every contributing tuple satisfies
\begin{equation}\label{eq:shearneighbors}
 |k_l-v_l|_\infty\leq3\text{ for }l\ne i,\quad\text{and}\quad
 \left|k_i+v_i+\sum_{\substack{1\leq l\leq m\\l\ne i}}2^{a_i-a_l}v_l\right|_\infty\leq m+2.
\end{equation}
Write $\vk\sim\vec v$ for \eqref{eq:shearneighbors}. Choosing the coordinates $l\ne i$ first gives
\[
 \sup_{\vec v\in(\Z^{d})^m}\#\{\vk:\vk\sim\vec v\}+\sup_{\vk\in(\Z^{d})^m}\#\{\vec v:\vk\sim\vec v\}\leq C_{m,{d}}.
\]
Since $a_i=\min_{1\leq l\leq m}a_l$, differentiating in $t_l$ incurs $2^{a_i-a_l}\leq1$. Integration by parts with $(I-\Delta_{t_l})^N$ in each variable gives, for $1\leq\rho<\infty$,
\begin{align*}
 \prod_{l=1}^m(1+|U_l|)^{2N}\norm{\widetilde c_{j,\cdot}^{\vec U}}_{\ell^\rho}
 &\lesssim_N\big(1+{\textstyle\sum_{l=1}^m|u_l|}\big)^{2mN}
 \left(\sum_{\vec v\in(\Z^{d})^m}
       \left(\sum_{\vk\sim\vec v}|c_{j,\vk}|\right)^\rho\right)^{1/\rho}\\
 &\lesssim \big(1+{\textstyle\sum_{l=1}^m|u_l|}\big)^{2mN}
 \left(\sum_{\vec v\in(\Z^{d})^m}\sum_{\vk\sim\vec v}|c_{j,\vk}|^\rho\right)^{1/\rho} \lesssim \big(1+{\textstyle\sum_{l=1}^m|u_l|}\big)^{2mN}\norm{c_{j,\cdot}}_{\ell^\rho}.
\end{align*}
H\"older and the two neighbor counts give the last two inequalities. Take the supremum in $j$ for \eqref{eq:preservecoeff}. Period-four Fourier expansion in each coordinate gives \eqref{eq:preserveexpansion} with the original $e_{U_l}$.

To obtain the adjoint decomposition from \eqref{eq:mask} on $c_*\leq|\vec\eta|\leq C_*$, take the low cutoff $L^{\sharp}$ equal to one on $|\eta_l|\leq\delta_*/2$ and supported in $|\eta_l|\leq\delta_*=c_*/(100m)$, the high cutoff equal to $1-L^{\sharp}$ for $|\eta_l|\leq C_*$ and supported in $|\eta_l|\leq2C_*$, and the single-high cutoff equal to one on $3c_*/4\leq|\eta_l|\leq C_*$ and supported in $c_*/2\leq|\eta_l|\leq2C_*$. The all-low term vanishes since $\sqrt m\delta_*<c_*$. On the annulus, if $|\eta_l|\leq\delta_*$ for $l\ne i$, then $|\eta_i|^2\geq c_*^2-(m-1)\delta_*^2>(3c_*/4)^2$. Thus the two high cutoffs agree there. A single-high term has sum frequency in
\[
 c_*/2-(m-1)\delta_*\leq\left|\sum_{l=1}^m\eta_l\right|\leq2C_*+(m-1)\delta_*.
\]
Thus \eqref{eq:synthesis} applies after dilation. The noncentral projections are supported where $c2^{j-a_l}\leq|\xi|\leq2C_*2^j$, with at most $O_{m,{d}}(2^{{d}a_l})$ cubes in each coordinate. The same overlap and kernel estimates of \eqref{eq:frequencyoverlap} and \eqref{eq:central}, and the bounds in \Lemref{lem:L2endpoint}, \Lemref{lem:highprojection}, and \Lemref{lem:infiniteprojection}, apply, with constants depending only on the new fixed cutoffs. Inserting the partition into \eqref{eq:preserveexpansion} leaves the coefficients unchanged and preserves \eqref{eq:preservecoeff}. This completes the masked decomposition in \Lemref{prop:adjoints}.
\end{proof}

The cutoff and dilation estimates and the product square function are used in \Secref{sec:counterexamples} and \Secref{sec:critical}.

\begin{proof}[Proof of \Lemref{lem:localizationtools}]
\proofdirection{Cutoffs, dilations, and isotropic embedding}
The inequality $\norm{\chi_0 V}_{L^q_{\vec t}}\lesssim\norm V_{L^q_{\vec t}}$ is the product Sobolev cutoff estimate of Grafakos and Park~\Fullcite[Lemma~2.5]{GP}. The constants can be chosen uniformly for $\vec t$ in compact subsets of $[0,\infty)^m$ by interpolating the estimates at the vertices of an even-integer order rectangle using the Bessel potential scales (the imaginary powers satisfy polynomial Mikhlin bounds). Write $\langle u\rangle=(1+4\pi^2|u|^2)^{1/2}$. Uniform Mikhlin bounds for $\langle\lambda u\rangle^{t_i}/\langle u\rangle^{t_i}$ give the dilation estimate $\norm{V(\lambda\cdot)}_{L^q_{\vec t}}\lesssim\norm V_{L^q_{\vec t}}$ for $\lambda$ in a compact subinterval of $(0,\infty)$.

For $S=\sum_{i=1}^m s_i$, set $b(\vec\zeta)=\langle\vec\zeta\rangle^{-S}\prod_{i=1}^m\langle\zeta_i\rangle^{s_i}$. Since $b\leq1$,
\[
 |\partial^{\vec\alpha}b(\vec\zeta)|\lesssim_{\vec\alpha} b(\vec\zeta)\prod_{i=1}^m\langle\zeta_i\rangle^{- |\alpha_i|}\leq\prod_{i=1}^m\langle\zeta_i\rangle^{-|\alpha_i|}.
\]
The Marcinkiewicz multiplier theorem~\Fullcite{CFA} gives \eqref{eq:isoembed}. For another smooth compactly supported dyadic cutoff $\widetilde\psi$ vanishing near zero and satisfying \eqref{eq:partition}, we have
\[
 \sigma(2^j\cdot)\widetilde\psi=\widetilde\psi\sum_{k=-K}^K\sigma_{j+k}(2^{-k}\cdot).
\]
Here $K$ depends only on the supports of the two cutoffs. The cutoff and dilation estimates in \Lemref{lem:localizationtools} give equivalence of the uniform dyadic $L^q_{\vec t}$ quantities by interchanging $\psi$ and $\widetilde\psi$.
\proofdirection{Product square function}
For \eqref{eq:productsynthesis}, choose $\widetilde\varphi\in C_c^\infty(\R^{d}\setminus\{0\})$ and $\widetilde\varphi_0\in C_c^\infty(\R^{d})$ equal to one on $\supp\varphi$ and $\supp\varphi_0$, respectively. For $a\geq1$ set $\widetilde\varphi_a=\widetilde\varphi(2^{-a}\cdot)$, with corresponding projections $\widetilde\Delta_{a_i}^{(i)}$. Set
\[
 Q_{\vec a}=\prod_{i=1}^m2^{-s_i a_i}(I-\Delta_{\xi_i})^{s_i/2}\widetilde\Delta_{a_i}^{(i)}\quad\text{and}\quad A_{\vec a}=\prod_{i=1}^m2^{s_i a_i}(I-\Delta_{\xi_i})^{-s_i/2}\Delta_{a_i}^{(i)}.
\]
By rescaling and bounded overlap, signed sums of the one-variable factors of $Q_{\vec a}^*$ and $A_{\vec a}$ satisfy uniform Mikhlin bounds. The multiplier theorem~\Fullcite{CFA} in each variable and the iterated Khintchine inequality with independent signs give, for $1<b<\infty$ and every finite $\mathcal A_L=\{0,\ldots,L\}^m$,
\[
 \left\|\left(\sum_{\vec a\in\mathcal A_L}|Q_{\vec a}^*g|^2\right)^{1/2}\right\|_b+\left\|\left(\sum_{\vec a\in\mathcal A_L}|A_{\vec a}g|^2\right)^{1/2}\right\|_b\lesssim\norm g_b.
\]
Set $g=\prod_{i=1}^m(I-\Delta_{\xi_i})^{s_i/2}v$ and $h_{\vec a}=2^{\sum_{i=1}^m s_i a_i}\Delta_{\vec a}v$. The $L^r$ square function bound for $A_{\vec a}$ proves the upper bound for the square function in \eqref{eq:productsynthesis}. Duality at $b=r'$ gives, for finite $\mathcal F$,
\[
 \norm{\sum_{\vec a\in\mathcal F}Q_{\vec a}h_{\vec a}}_r\lesssim\left\|\left(\sum_{\vec a\in\mathcal F}|h_{\vec a}|^2\right)^{1/2}\right\|_r.
\]
Dominated convergence controls the tails, and the partition of unity identifies the $\mathcal S'$ limit as $g$. The constants are uniform on compact sets of orders.
\end{proof}

\subsection[Proofs of Lemmas~\ref*{lem:assembly}--\ref*{lem:vertexendpoint}]{\texorpdfstring{Proofs of \hyperref[lem:assembly]{Lemmas~\ref*{lem:assembly}}--\hyperref[lem:vertexendpoint]{\ref*{lem:vertexendpoint}}}{Proofs of Lemmas~\ref*{lem:assembly}--\ref*{lem:vertexendpoint}}}
\Lemref{lem:degree} and \Lemref{lem:counting} give the coefficient bound in \Lemref{lem:assembly}. Its proof also supplies \eqref{eq:frequencyoverlap} and \eqref{eq:central} for \Lemref{lem:vertexendpoint}.

\begin{proof}[Proof of \Lemref{lem:assembly}]
Let $p=2/m$. We first prove \eqref{eq:assembly} on Schwartz functions and then extend by density. If $I_0=\{i\}$, then in \eqref{eq:W} the sum frequency $\zeta=\sum_l\xi_l$ satisfies
\[
 2^j/4\leq|\xi_i|\leq3\cdot2^j,\qquad |\xi_l|\leq\delta2^j\ (l\ne i),\qquad\text{and}\qquad
 \big||\zeta|-|\xi_i|\big|\leq(m-1)\delta2^j.
\]
Consequently,
\[
 \supp\widehat{W_j(\vec f)}\subseteq
 \{\zeta:(1/4-(m-1)\delta)2^j\leq|\zeta|\leq(3+(m-1)\delta)2^j\}.
\]
These bounds also apply to every subsum. To isolate low frequencies near zero, group the indices by $Z$ and $(k_l)_{l\in Z}$, where
\[
 Z=\{i\notin I_0:|k_i|\leq2\sqrt {d}+2\}
 \quad\text{and}\quad I=\{1,\ldots,m\}\setminus Z.
\]
There are at most $2^m(\#\{k\in\Z^{d}:|k|\leq2\sqrt {d}+2\})^m$ groups, uniformly in $j$ and $\va$. Write $W_j$ for one restricted sum. The set $I$ is nonempty since $I_0\subseteq I$. For $i\in Z$ the kernels have a uniform maximal-function majorant, whereas the other factors admit square function estimates.

For $i\in I_0$ we have $M_i\in\{H,C\}$, while for $i\in I\setminus I_0$ the support in \eqref{eq:P} satisfies $|2^{a_i-j}\xi-k_i|\leq2\sqrt {d}<|k_i|-2$. Thus for all $i\in I$,
\[
 c_m2^{j-a_i}\leq|\xi|\leq3\cdot2^j
 \quad\Longrightarrow\quad \log_2(|\xi|/3)\leq j\leq a_i+\log_2(|\xi|/c_m).
\]
 For $i\in I$ let $\Lambda_i$ be the set of $k\in\Z^{d}$ for which $M_i(\cdot)e_{u_i}(2^{a_i}\cdot-k)$ is nonzero, subject also to $|k|>2\sqrt {d}+2$ when $i\notin I_0$. This set is independent of $j$ because the projection in \eqref{eq:P} is obtained by dilation. The sum below ranges over $j\in\mathcal J$ and $k\in\Lambda_i$. Each $\xi\ne0$ meets $O(1+a_i)$ levels and $O(1)$ cubes per level.
 Plancherel gives
\begin{equation}\label{eq:frequencyoverlap}
 \sum_{\substack{j\in\mathcal J\\k\in\Lambda_i}}\norm{P_{i,j,k}f_i}_2^2
 =\int_{\R^{d}}|\widehat f_i(\xi)|^2\sum_{\substack{j\in\mathcal J\\k\in\Lambda_i}}|M_i(2^{-j}\xi)e_{u_i}(2^{a_i-j}\xi-k)|^2\,\mathrm d\xi \lesssim (1+a_i)\norm{f_i}_2^2.
\end{equation}
For $i\in Z$, set $t=2^{a_i-j}\xi$. The multiplier $L(2^{-a_i}t)\chi_{\rm loc}(t-k_i)e^{2\pi i u_i\cdot(t-k_i)/4}$ is supported in a fixed ball. Its kernel in $x$ satisfies, by integration by parts,
\[
 |K(x)|\lesssim_Q(1+|u_i|)^Q2^{{d}(j-a_i)}(1+2^{j-a_i}|x|)^{-Q}.
\]
Summing over shells of radii $2^{a_i-j+l}$ $(l\geq0)$ for $Q>{d}$ gives
\begin{equation}\label{eq:central}
 \sup_{j\in\mathcal J}|P_{i,j,k_i}f_i|\lesssim (1+|u_i|)^Q\M f_i \sum_{l=0}^\infty2^{-l(Q-{d})}\lesssim (1+|u_i|)^Q\M f_i.
\end{equation}

\proofcase{1}{$|I|\geq2$}
For $l\in I$, \eqref{eq:P} gives $\#\{k_l:P_{l,j,k_l}\ne0\}\leq C_0 2^{{d}a_l}$. On these indices $\norm{c_j}_{\ell^{r,\infty}}\leq D$. By \Lemref{lem:degree} and \Lemref{lem:counting}, $c_j=\sum_{i\in I}c^{(i)}_j$ and for each $i\in I$,
\begin{equation}\label{eq:level}
 \max_{k_i\in\Lambda_i}\sum_{\vk_{I\setminus\{i\}}\in\Lambda_{I\setminus\{i\}}}|c^{(i)}_{j,\vk}|^2\lesssim D^2\mathcal R_{r,I}(\va)^2,
\end{equation}
where $\mathcal R_{r,I}(\va)\leq\RF(\va)$ by \eqref{eq:restrictedRF} and the monotonicity of $\gamma_q$.
Fix $i\in I$. For $l\in I\setminus\{i\}$ write
\begin{equation}\label{eq:Ai}
 A_{l,j}=\left(\sum_{k_l\in\Lambda_l}|P_{l,j,k_l}f_l|^2\right)^{1/2}\quad\text{and}\quad A_{i,j}=\left(\sum_{\vk_{I\setminus\{i\}}\in\Lambda_{I\setminus\{i\}}}
 \left|\sum_{k_i\in\Lambda_i}c^{(i)}_{j,\vk}P_{i,j,k_i}f_i\right|^2\right)^{1/2}.
\end{equation}
Cauchy--Schwarz and Plancherel give
\begin{align}
 \left|\sum_{\vk_I\in\Lambda_I}c^{(i)}_{j,\vk}\prod_{l\in I}P_{l,j,k_l}f_l\right|&\leq\prod_{l\in I} A_{l,j},\label{eq:pointwise}\\
 \norm{A_{i,j}}_2^2&\lesssim\sum_{\vk_I\in\Lambda_I}|c^{(i)}_{j,\vk}|^2\norm{P_{i,j,k_i}f_i}_2^2 \lesssim\mathcal C(c_j)^2\sum_{k_i\in\Lambda_i}\norm{P_{i,j,k_i}f_i}_2^2,\label{eq:degreeL2}\\
 \text{and}\quad \norm{A_{l,j}}_2^2&=\sum_{k_l\in\Lambda_l}\norm{P_{l,j,k_l}f_l}_2^2.\label{eq:unchosen}
\end{align}
For \eqref{eq:pointwise}, first sum in $k_i$, then apply Cauchy--Schwarz in $\vk_{I\setminus\{i\}}$. For each fixed tuple of these remaining indices, Plancherel and the overlap bound following \eqref{eq:P} give
\[
 \left\|\sum_{k_i\in\Lambda_i}c^{(i)}_{j,\vk}P_{i,j,k_i}f_i\right\|_2^2
 \leq 5^{d}\sum_{k_i\in\Lambda_i}|c^{(i)}_{j,\vk}|^2\norm{P_{i,j,k_i}f_i}_2^2.
\]
Summing in the remaining indices and using \eqref{eq:load} gives \eqref{eq:degreeL2}. Tonelli's theorem gives \eqref{eq:unchosen}.
 Let $W_j^{(i)}$ be the corresponding term of \eqref{eq:W}. In \eqref{eq:pointwise} we use H\"older in $j$ with exponent $|I|$ on each factor from \eqref{eq:Ai}. Since $\ell^2\hookrightarrow\ell^{|I|}$, at each $x\in\R^{d}$,
\[
 \sum_{j\in\mathcal J}\prod_{l\in I}A_{l,j}(x)
 \leq\prod_{l\in I}\left(\sum_{j\in\mathcal J}|A_{l,j}(x)|^{|I|}\right)^{1/|I|}
 \leq\prod_{l\in I}\left(\sum_{j\in\mathcal J}A_{l,j}(x)^2\right)^{1/2}.
\]
The central factors are bounded by their suprema before this summation. Therefore
\begin{align*}
 \norm{\sum_{j\in\mathcal J}W_j^{(i)}}_p
 &\leq\left\|\prod_{l\in I}\left(\sum_{j\in\mathcal J}A_{l,j}^2\right)^{1/2}
       \prod_{l\in Z}\sup_{j\in\mathcal J}|P_{l,j,k_l}f_l|\right\|_p\\
 &\lesssim\prod_{l\in I}\left(\sum_{j\in\mathcal J}\norm{A_{l,j}}_2^2\right)^{1/2}
 \prod_{l\in Z}(1+|u_l|)^Q\norm{\M f_l}_2\\
 &\lesssim D\mathcal R_{r,I}(\va)\prod_{l\in I}(1+a_l)^{1/2}
 \prod_{l\in Z}(1+|u_l|)^Q\prod_{l=1}^m\norm{f_l}_2.
\end{align*}
 In the last inequality, \eqref{eq:degreeL2} and \eqref{eq:level} control the distinguished coordinate $i$, while \eqref{eq:unchosen} and \eqref{eq:frequencyoverlap} control the other coordinates of $I$. The factors indexed by $Z$ are controlled by \eqref{eq:central} and the $L^2$ maximal theorem. H\"older's inequality in $x$ uses $1/p=m/2$.

\proofcase{2}{\raisebox{1.25\baselineskip}[0pt][0pt]{\hypertarget{case.assemblytwo}{}}$I=\{i_0\}$}
For $I=\{i_0\}$, we have $M_{i_0}=C$. Write
\[
 X_j=\sum_{k_{i_0}\in\Lambda_{i_0}}c_{j,\vk}P_{i_0,j,k_{i_0}}f_{i_0}\quad\text{and}\quad W_j(\vec f)=X_j\prod_{\substack{1\leq i\leq m\\i\ne i_0}}P_{i,j,k_i}f_i.
\]
By bounded overlap and $|c_{j,\vk}|\leq D$, the multiplier of $X_j$ is $O(D)$ with support in $\{2^j/4\leq|\xi|\leq3\cdot2^j\}$. Plancherel gives $\sum_{j\in\mathcal J}\norm{X_j}_2^2\lesssim D^2\norm{f_{i_0}}_2^2$. By the annular support bound at the start of this proof, \eqref{eq:synthesis}, and \eqref{eq:central},
\begin{align*}
 \norm{\sum_{j\in\mathcal J} W_j(\vec f)}_p
 &\lesssim\left\|\Big(\sum_{j\in\mathcal J}|X_j|^2\Big)^{1/2}\prod_{\substack{1\leq i\leq m\\i\ne i_0}}\sup_{l\in\mathcal J}|P_{i,l,k_i}f_i|\right\|_p\\*
 &\lesssim\Big(\sum_{j\in\mathcal J}\norm{X_j}_2^2\Big)^{1/2}\prod_{\substack{1\leq i\leq m\\i\ne i_0}}(1+|u_i|)^Q\norm{\M f_i}_2\\*
 &\lesssim D\prod_{\substack{1\leq i\leq m\\i\ne i_0}}(1+|u_i|)^Q\prod_{i=1}^m\norm{f_i}_2.
\end{align*}
Since $\RF\geq1$, summing the finitely many terms by the $p$-triangle inequality proves \eqref{eq:assembly}.
\end{proof}

\begin{proof}[Proof of \Lemref{lem:degree}]
Write $w_{\vk}=|c_{\vk}|^2$. Minimize $\sum_{i\in I}\sum_{k_i\in\Lambda_i}L_{i,k_i}^2$ over $x_{\vk,i}\geq0$, $\sum_{i\in I}x_{\vk,i}=w_{\vk}$, where $L_{i,k_i}=\sum_{\vk_{I\setminus\{i\}}\in\Lambda_{I\setminus\{i\}}}x_{\vk,i}$. Transferring $0<h\leq x_{\vk,i}$ to a coordinate $l\ne i$ gives
\[
 0\leq(L_{i,k_i}-h)^2+(L_{l,k_l}+h)^2-L_{i,k_i}^2-L_{l,k_l}^2=2h(L_{l,k_l}-L_{i,k_i})+2h^2.
\]
Letting $h\downarrow0$ gives
\begin{equation}\label{eq:allocation}
 x_{\vk,i}>0\quad\Longrightarrow\quad L_{i,k_i}=\min_{l\in I}L_{l,k_l}.
\end{equation}
For $M=\max_{i\in I,\,k_i\in\Lambda_i}L_{i,k_i}>0$, set $E_i=\{k_i:L_{i,k_i}=M\}$. By \eqref{eq:allocation}, mass assigned to these sets comes precisely from the nonempty product $\prod_{i\in I}E_i$. The capacity in \eqref{eq:capacity} therefore satisfies
\[
 M\sum_{i\in I}|E_i|=\sum_{\vk\in\prod_{i\in I}E_i}w_{\vk}\leq\mathcal C(c)^2\sum_{i\in I}|E_i|.
\]
Define $c_{\vk}^{(i)}=c_{\vk}x_{\vk,i}/w_{\vk}$ for $w_{\vk}>0$, and zero otherwise. Then $\sum_{i\in I}c^{(i)}=c$ and, since $x_{\vk,i}^2/w_{\vk}\leq x_{\vk,i}$,
\[
 \sum_{\vk_{I\setminus\{i\}}\in\Lambda_{I\setminus\{i\}}}|c_{\vk}^{(i)}|^2\leq L_{i,k_i}\leq\mathcal C(c)^2.
\]
For $c=0$ use the zero decomposition. This gives \eqref{eq:load}.
\end{proof}

\begin{proof}[Proof of \Lemref{lem:counting}]
Write $D_0=\norm c_{\ell^{r,\infty}}$ and $K_i=|\Lambda_i|$. For a choice of the sets in \eqref{eq:capacity}, set $u=\max_{i\in I}|E_i|$ and $N_E=\prod_{i\in I}|E_i|$. Rearranging the coefficients in decreasing order of modulus gives
\begin{align*}
 \left(\frac{\sum_{\vk\in\prod_{i\in I}E_i}|c_{\vk}|^2}{\sum_{i\in I}|E_i|}\right)^{1/2}
 &\leq D_0 u^{-1/2}\left(\sum_{l=1}^{N_E}l^{-2/r}\right)^{1/2}\\
 &\lesssim_r D_0 u^{-1/2}N_E^{1/2-1/r}\\
 &\leq D_0 u^{-1/2}\prod_{i\in I}\min(K_i,u)^{1/2-1/r}.
\end{align*}
It suffices to bound the last expression uniformly in $u\geq1$.
With $b_i=\log_2 K_i$ and $w=\log_2 u$, we have
\begin{align}
 \label{eq:costintegral}
 \left(\frac12-\frac1r\right)\sum_{i\in I}\min(b_i,w)-\frac w2
 &=\int_0^w\left[\left(\frac12-\frac1r\right)\#\{i\in I:b_i>t\}-\frac12\right]\,\mathrm dt\notag\\
 &\leq\int_0^\infty\gamma_{\#\{i\in I:b_i>t\}}\,\mathrm dt \leq \gamma_m\log_2 C_0+{d}\int_0^\infty\gamma_{\#\{i\in I:a_i>t\}}\,\mathrm dt.
\end{align}
For the last inequality take $C_0\geq1$ and split the integral at $\log_2 C_0$. On the second interval use $b_i\leq {d}a_i+\log_2 C_0$, the monotonicity of $\gamma_q$, and the substitution $t={d}u+\log_2 C_0$. Exponentiating gives \eqref{eq:degreebound}.
\end{proof}

\Lemref{lem:highprojection} controls finite exponents, while \Lemref{lem:infiniteprojection} handles $q_i=\infty$. The Carleson embedding in \Lemref{lem:carlesonemb} allows these two types of estimates to be combined in \Lemref{lem:factorassembly}.

\begin{proof}[Proof of \Lemref{lem:highprojection}]
Write $a=a_i$, $u=u_i$, $f=f_i$, $P_{j,k}=P_{i,j,k}$, and $\delta_j=2^{j-a}$. We use a common cutoff for all $k\in\Lambda_i$. By the support bounds preceding \eqref{eq:frequencyoverlap}, the multipliers of the contributing operators $P_{j,k}$ are supported in $2^{j-a-C_1}\leq|\xi|\leq2^{j+C_1}$ for a fixed integer $C_1\geq1$. Take $\Phi\in C_c^\infty(B(0,2))$ with $\Phi=1$ on $B(0,1)$ and set $\widehat g_j=m_j\widehat f$ with
\begin{equation}\label{eq:projectioncutoff}
 m_j(\xi)\coloneqq M_i(2^{-j}\xi)\big[\Phi(2^{-j-C_1}\xi)-\Phi(2^{-j+a+C_1+1}\xi)\big].
\end{equation}
The bracket in \eqref{eq:projectioncutoff} equals one on the support of each contributing multiplier. For $k\in\Z^{d}$, define the Fourier multiplier $E_{j,k}$ by
\[
 \widehat{E_{j,k}h}(\xi)=e_u(\delta_j^{-1}\xi-k)\widehat h(\xi).
\]
Then $P_{j,k}f=E_{j,k}g_j$ for $k\in\Lambda_i$.
In particular, for constants $0<c<C$ independent of $j,a$,
\[
 \supp m_j\subseteq\{c2^{j-a}\leq|\xi|\leq C2^j\}\quad\text{and}\quad
 \sup_{j,a,\xi\ne0}|\xi|^{|\nu|}|\partial^\nu m_j(\xi)|\lesssim_\nu1.
\]
Take $H=a+H_0$ with $2^{H_0}>2C/c$ and $H_0\in\mathbb N$. Since $c2^{j+H-a}>C2^j$, signed sums of $m_j$ in each residue class modulo $H$ satisfy the same Mikhlin bounds. The triangle inequality in $L^{q/2}$, Khintchine's inequality, and Mikhlin's theorem give
\begin{equation}\label{eq:highg}
 \norm{(\sum_{j\in\mathcal J}|g_j|^2)^{1/2}}_q^2
 \leq\sum_{h=0}^{H-1}\norm{(\sum_{\substack{j\in\mathcal J\\j\equiv h\ (\mathrm{mod}\ H)}}|g_j|^2)^{1/2}}_q^2 \lesssim_q(1+a)\norm f_q^2.
\end{equation}
Fourier inversion of the symbol of $E_{j,k}$ gives
\[
 (E_{j,k}g_j)(x)
 =e^{-2\pi i u\cdot k/4}\int_{\R^{d}}\check\chi_{\rm loc}(y)e^{2\pi i k\cdot y}g_j(x+\delta_j^{-1}(u/4-y))\,\mathrm dy.
\]
Set $F(y)=\check\chi_{\rm loc}(y)g_j(x+\delta_j^{-1}(u/4-y))$ and $K_\delta(x)=\delta^{d}(1+\delta|x|)^{-N}$. The integral is a Fourier coefficient of the periodization of $F$. The periodization converges absolutely and uniformly on $[0,1]^{d}$ whenever $g_j$ is bounded. We use this pointwise estimate also for the local $L^\infty$ argument below. By Parseval and Cauchy--Schwarz,
\begin{align}
 S_{i,j}(x)^2
 &\leq\sum_{k\in\Z^{d}}|E_{j,k}g_j(x)|^2 =\int_{[0,1]^{d}}\left|\sum_{l\in\Z^{d}}F(y+l)\right|^2\,\mathrm dy\notag\\*
 &\lesssim_N\int_{\R^{d}}(1+|y|)^{-N}|g_j(x+\delta_j^{-1}(u/4-y))|^2\,\mathrm dy \leq (1+|u|)^N (K_{\delta_j}*|g_j|^2)(x).\label{eq:highkernel}
\end{align}
To pass from the periodization to the integral over $\R^{d}$, we used the rapid decay of $\check\chi_{\rm loc}$ and $\sup_{y\in[0,1]^{d}}\sum_{l\in\Z^{d}}(1+|y+l|)^{-N}<\infty$. For the last step substitute $z=\delta_j^{-1}(y-u/4)$ and use $1+|y-u/4|\leq(1+|y|)(1+|u|)$.

To sum in $j$, take $w\geq0$ with $\norm w_{(q/2)'}=1$. Since $K_{\delta_j}*w\lesssim\M w$, Tonelli's theorem and \eqref{eq:highg} give
\begin{align*}
 \int_{\R^{d}}\sum_{j\in\mathcal J}(K_{\delta_j}*|g_j|^2)\,w\,\mathrm dx
 &=\int_{\R^{d}}\sum_{j\in\mathcal J}|g_j|^2(K_{\delta_j}*w)\,\mathrm dx\\
 &\lesssim\left\|\sum_{j\in\mathcal J}|g_j|^2\right\|_{q/2}\norm{\M w}_{(q/2)'} \lesssim_q (1+a)\norm f_q^2.
\end{align*}
The maximal bound includes $(q/2)'=\infty$ when $q=2$. Duality in \eqref{eq:highkernel} now gives \eqref{eq:highprojectionsquare}.
\end{proof}

\begin{proof}[Proof of \Lemref{lem:carlesonemb}]
For finite sums set $A=(\sum_{Q\in\mathcal D}a_Q^2\boldsymbol1_Q)^{1/2}$ and $\Omega_k=\{A>2^k\}$. Let $\mathcal P_k$ be the disjoint maximal dyadic cubes $P$ with $|P\cap\Omega_k|>|P|/2$. Assign each $a_Q>0$ to the unique group $\mathcal G_{k,P}$ with $Q\subseteq P\in\mathcal P_k$ and $k=\max\{h\in\Z:|Q\cap\Omega_h|>|Q|/2\}$. By Cauchy--Schwarz and \eqref{eq:carlesonbudget},
\begin{align*}
 \sum_{Q\in\mathcal G_{k,P}}a_Q^2|Q|&\leq2\int_{P\setminus\Omega_{k+1}}A^2\lesssim2^{2k}|P|,\\
 F_{k,P}&\coloneqq\sum_{Q\in\mathcal G_{k,P}}a_Qb_Q\boldsymbol1_Q\quad\text{and}\quad \int_P F_{k,P}\lesssim B2^k|P|.
\end{align*}
For $0<t\leq1$, Jensen's inequality and $\sum_{P\in\mathcal P_k}|P|\leq2|\Omega_k|$ give
\[
 \norm{\sum_{Q\in\mathcal D}a_Qb_Q\boldsymbol1_Q}_t^t\leq\sum_{k\in\Z}\sum_{P\in\mathcal P_k}|P|^{1-t}\left(\int_P F_{k,P}\right)^t\lesssim B^t\sum_{k\in\Z}2^{kt}|\Omega_k|\lesssim_t B^t\norm A_t^t.
\]
For $t>1$ take $w\geq0$ with $\norm w_{t'}=1$ and denote its average over $Q$ by $w_Q$. Since $w_Q\leq M_{\mathcal D}w\coloneqq\sup_{R\in\mathcal D}w_R\boldsymbol1_R$ on $Q$, the case $t=1$ for $a_Qw_Q$ gives
\[
 \sum_{Q\in\mathcal D}a_Q w_Q b_Q|Q|\lesssim B\norm{A M_{\mathcal D}w}_1\lesssim_t B\norm A_t.
\]
For \eqref{eq:carlesonmax}, take $a_Q=g_Q b_Q$ in \eqref{eq:carlesonpair} and set $H=\sum_{Q\in\mathcal D}g_Qb_Q^2\boldsymbol1_Q$ and $G=\sup_{Q\in\mathcal D}g_Q\boldsymbol1_Q$. Then
\[
 \norm H_t\lesssim_t B\norm{(GH)^{1/2}}_t\leq B\norm G_t^{1/2}\norm H_t^{1/2}.
\]
For $H\ne0$, division by $\norm H_t^{1/2}$ proves \eqref{eq:carlesonmax}. Applying \eqref{eq:carlesonmax} to $g_Q^2$ at exponent $t/2$ gives \eqref{eq:carlesonsquare}. Monotone convergence removes all finite-sum restrictions.
\end{proof}

\begin{proof}[Proof of \Lemref{lem:infiniteprojection}]
Fix $Q_0\in\mathcal D_J$ and omit the index $i$ on $a_i$, $u_i$, and $f_i$. Write $\delta_j=2^{j-a}$ and $\widehat g_j=m_j\widehat f$ with $m_j$ as in \eqref{eq:projectioncutoff}, and $K_{\delta_j}(x)=\delta_j^{d}(1+\delta_j|x|)^{-N}$ for $N>{d}+2$. For $Q\in\mathcal D_j$, set $b_Q=\sup_Q S_{i,j}$, where $S_{i,j}=(\sum_{k\in\Lambda_i}|P_{j,k}f|^2)^{1/2}$. By \eqref{eq:highkernel},
\begin{equation}\label{eq:localconvolution}
 \sum_{Q\in\mathcal D_j}b_Q^2\boldsymbol{1}_Q(x)
 \lesssim_N(1+|u|)^N K_{\delta_j}*|g_j|^2(x).
\end{equation}
Indeed, $\delta_j\operatorname{diam}Q\leq\sqrt {d}$ gives $K_{\delta_j}(y-z)\lesssim K_{\delta_j}(x-z)$ for $x,y\in Q$. Rescale the two terms of \eqref{eq:projectioncutoff} by $2^j$ and $2^{j-a}$, respectively. Integration by parts on the fixed supports gives, for $D>{d}+2$,
\begin{equation}\label{eq:bandpasskernels}
 |\check m_j(x)|\lesssim_D 2^{j{d}}(1+2^j|x|)^{-D}+2^{(j-a){d}}(1+2^{j-a}|x|)^{-D}.
\end{equation}
In particular $\norm{g_j}_\infty\lesssim\norm f_\infty$.

To integrate over $Q_0$, split $f=f^{\rm near}+f^{\rm far}$ with $f^{\rm near}=f\boldsymbol{1}_{3Q_0}$, and decompose $g_j$ accordingly. By the uniform $L^1$ bound for $K_{\delta_j}$, Plancherel, and the overlap of $\supp m_j$,
\[
 \sum_{j=J}^\infty\int_{Q_0}(K_{\delta_j}*|g_j^{\rm near}|^2)(x)\,\mathrm dx
 \lesssim\sum_{j\in\Z}\norm{g_j^{\rm near}}_2^2 =\int_{\R^{d}}|\widehat{f^{\rm near}}(\xi)|^2\sum_{j\in\Z}|m_j(\xi)|^2\,\mathrm d\xi \lesssim (1+a)|Q_0|\norm f_\infty^2.
\]
The larger spatial scale in \eqref{eq:bandpasskernels} is $2^{a-j}$. For $j\geq J+a$ it is at most the side length of $Q_0$. Integrating the two kernels in \eqref{eq:bandpasskernels} and $K_{\delta_j}$ beyond distance $2^{-J-1}$ gives
\[
 \sup_{2Q_0}|g_j^{\rm far}|\lesssim 2^{-(j-J-a)}\norm f_\infty\quad\text{and}\quad \sup_{x\in Q_0}\int_{(2Q_0)^c}K_{\delta_j}(x-y)\,\mathrm dy\lesssim 2^{-(j-J-a)}.
\]
The bound $\norm{g_j^{\rm far}}_\infty\lesssim\norm f_\infty$ on $(2Q_0)^c$ and the displayed bounds on $2Q_0$ and the kernel tail yield
\[
 \sum_{j=J+a}^\infty\int_{Q_0}(K_{\delta_j}*|g_j^{\rm far}|^2)(x)\,\mathrm dx
 \lesssim |Q_0|\norm f_\infty^2\sum_{j=J+a}^\infty
      \left(2^{-2(j-J-a)}+2^{-(j-J-a)}\right) \lesssim |Q_0|\norm f_\infty^2.
\]
For $J\leq j<J+a$, the uniform $L^1$ kernel bounds give a total $\lesssim a|Q_0|\norm f_\infty^2$. Summing \eqref{eq:localconvolution} over $j\geq J$ and integrating on $Q_0$ proves \eqref{eq:infiniteprojection}.
The same kernel comparison on $Q\in\mathcal D_j$ applies to \eqref{eq:central} since $2^{j-a}\operatorname{diam}Q\leq\sqrt {d}$. This gives \eqref{eq:localcentral}. For \eqref{eq:localsquare} choose $\omega\in\mathcal S$ with $\widehat\omega=1$ on $B(0,C)$ and let $\omega_j=2^{j{d}}\omega(2^j\cdot)$. For $x,y\in Q\in\mathcal D_j$, Minkowski's inequality in $\ell^2$ yields
\[
  V_j(y)\leq\int_{\R^{d}}|\omega_j(y-z)|V_j(z)\,\mathrm dz\lesssim\M V_j(x).
\]
The bound by $\M V_j(x)$ follows by summing over dyadic balls about $x$, since $|x-y|\leq\sqrt {d}\,2^{-j}$. The vector-valued maximal theorem in $L^t(\ell^2)$ now gives \eqref{eq:localsquare}.
\end{proof}

The square-function and Carleson bounds are combined in \Lemref{lem:factorassembly}. Using this lemma with Cauchy--Schwarz in the free lattice indices gives \eqref{eq:vertexendpoint}.

\begin{proof}[Proof of \Lemref{lem:factorassembly}]
Write $I_f=\{l\in I:q_l<\infty\}$, $I_\infty=I\setminus I_f$, and $Z_f=\{l\in Z:q_l<\infty\}$. For $Q\in\mathcal D_j$ with $j\in\mathcal J$, set
\begin{align*}
 g_Q&\coloneqq\prod_{l\in Z_f}\sup_Q|P_{l,j,k_l}f_l|\quad\text{and}\quad G\coloneqq\sup_{Q\in\mathcal D_{\mathcal J}}g_Q\boldsymbol1_Q,\\
 b_{v,Q}&\coloneqq\frac{\sup_Q S_{v,j}}{\norm{f_v}_\infty}\quad(v\in I_\infty)\quad\text{and}\quad F_\infty\coloneqq\prod_{q_h=\infty}\norm{f_h}_\infty .
\end{align*}
Here $\mathcal D_{\mathcal J}=\bigcup_{j\in\mathcal J}\mathcal D_j$ and the zero-norm cases are trivial. Extend $b_{v,Q}$ by zero outside $\mathcal D_{\mathcal J}$. By \eqref{eq:infiniteprojection}, \eqref{eq:localcentral}, and \eqref{eq:localsquare},
\begin{align*}
 \sum_{Q\subseteq Q_0}b_{v,Q}^2|Q|&\lesssim P|Q_0|\quad\text{and}\quad G\lesssim P\prod_{l\in Z_f}\M f_l,\\
 L_l&\coloneqq\left(\sum_{j\in\mathcal J}\sum_{Q\in\mathcal D_j}(\sup_Q V_{l,j})^2\boldsymbol1_Q\right)^{1/2}\quad\text{and}\quad \norm{L_l}_{q_l}\lesssim P\norm{f_l}_{q_l}\quad(l\in I_f).
\end{align*}
All polynomial losses below are absorbed into $P=P(\va,\vu)$. Each $b_{v,Q}\lesssim P$ by taking $Q_0=Q$. If $I_f=\varnothing$, then $Z_f\ne\varnothing$ since $1/q>0$.

\proofcase{1}{$|I_f|\geq2$} H\"older in $j$ and $\ell^2\hookrightarrow\ell^{|I_f|}$ yield
\[
 \left|\sum_{j\in\mathcal J}W_j\right|\lesssim DPF_\infty G\prod_{l\in I_f}L_l.
\]
\proofcase{2}{$I_f=\{l\}$, $I_\infty\ne\varnothing$} Fix $v\in I_\infty$ and set $a_Q=g_Q\sup_Q V_{l,j}$. By \eqref{eq:carlesonpair},
\begin{align*}
 \left\|\sum_{j\in\mathcal J}W_j\right\|_q&\lesssim DPF_\infty\left\|\sum_{Q\in\mathcal D_{\mathcal J}}a_Qb_{v,Q}\boldsymbol1_Q\right\|_q\\
 &\lesssim DPF_\infty\left\|\left(\sum_{Q\in\mathcal D_{\mathcal J}}a_Q^2\boldsymbol1_Q\right)^{1/2}\right\|_q\leq DPF_\infty\norm{GL_l}_q .
\end{align*}
\proofcase{3}{$I_f=\varnothing$, $|I_\infty|\geq2$} Choose distinct $v,v'\in I_\infty$ and let $b_Q^2=b_{v,Q}b_{v',Q}$. Cauchy--Schwarz gives $\sum_{Q\subseteq Q_0}b_Q^2|Q|\lesssim P|Q_0|$. By \eqref{eq:carlesonmax},
\[
 \left\|\sum_{j\in\mathcal J}W_j\right\|_q\lesssim DPF_\infty\left\|\sum_{Q\in\mathcal D_{\mathcal J}}g_Qb_Q^2\boldsymbol1_Q\right\|_q\lesssim DPF_\infty\norm G_q.
\]
\proofcase{4}{$I=\{v\}$} By \eqref{eq:synthesis}, followed by \eqref{eq:carlesonsquare} when $q_v=\infty$,
\begin{align*}
 \left\|\sum_{j\in\mathcal J}W_j\right\|_q&\lesssim\left\|\left(\sum_{j\in\mathcal J}|W_j|^2\right)^{1/2}\right\|_q\\
 &\lesssim DPF_\infty\begin{cases}\norm{GL_v}_q,&q_v<\infty,\\
 \norm{(\sum_{Q\in\mathcal D_{\mathcal J}}g_Q^2 b_{v,Q}^2\boldsymbol1_Q)^{1/2}}_q\lesssim P\norm G_q,&q_v=\infty.
 \end{cases}
\end{align*}
In each case, H\"older with $1/q=\sum_{l=1}^m1/q_l$, the displayed estimates for $G,L_l$, and the scalar maximal theorem give \eqref{eq:factorassembly}.
\end{proof}

\begin{proof}[Proof of \Lemref{lem:vertexendpoint}]
Fix $i$ with $q_i=2$ and write
\[
 B_i=\sup_{\substack{j\in\mathcal J\\k_i\in\Z^{d}}}\Big(\sum_{(k_l)_{l\ne i}\in(\Z^{d})^{m-1}}|c_{j,\vk}|^2\Big)^{1/2}.
\]
Assume $B_i>0$. Fix the central indices $(k_l)_{l\in Z}$, with $Z=\{l\notin I_0:|k_l|\leq2\sqrt {d}+2\}$, and write $I=\{1,\ldots,m\}\setminus Z$.
 For $i\in I$, set
\[
 A_{i,j}=\left(\sum_{\vk_{I\setminus\{i\}}\in\Lambda_{I\setminus\{i\}}}\left|\sum_{k_i\in\Lambda_i}c_{j,\vk}P_{i,j,k_i}f_i\right|^2\right)^{1/2}.
\]
Cauchy--Schwarz, Plancherel with bounded overlap of the $k_i$ supports, and \eqref{eq:frequencyoverlap} give
\begin{align*}
 |W_j|&\leq A_{i,j}\prod_{l\in I\setminus\{i\}}S_{l,j}\prod_{l\in Z}|P_{l,j,k_l}f_l|,\\
 \text{and}\quad \sum_{j\in\mathcal J}\norm{A_{i,j}}_2^2&\lesssim\sum_{\substack{j\in\mathcal J\\k_i\in\Lambda_i}}\sum_{\vk_{I\setminus\{i\}}\in\Lambda_{I\setminus\{i\}}}|c_{j,\vk}|^2\norm{P_{i,j,k_i}f_i}_2^2 \lesssim B_i^2(1+a_i)\norm{f_i}_2^2.
\end{align*}
Each component defining $A_{i,j}$ has Fourier support in $|\xi|\leq C2^j$.

If $i\in Z$, then $k_i$ is fixed. Cauchy--Schwarz in the free indices gives
\[
 |W_j|\leq\Big(\sum_{\vk_I\in\Lambda_I}|c_{j,\vk}|^2\Big)^{1/2}
 \prod_{l\in I}S_{l,j}\prod_{l\in Z}|P_{l,j,k_l}f_l|
 \leq B_i\prod_{l\in I}S_{l,j}\prod_{l\in Z}|P_{l,j,k_l}f_l|.
\]
In both cases we apply \Lemref{lem:factorassembly} with $D=B_i$. For $l\in I\setminus\{i\}$ take $V_{l,j}=S_{l,j}$, using \eqref{eq:highprojectionsquare} when $q_l<\infty$. If $i\in I$, take $V_{i,j}=A_{i,j}/B_i$. When $|I|=1$, the cutoff $C$ gives the support bound at the start of the proof of \Lemref{lem:assembly}. The $\min(1,q)$-triangle inequality over the finitely many groups proves \eqref{eq:vertexendpoint}.
\end{proof}

\section[Proof of Proposition \ref*{prop:lower}]{\texorpdfstring{Proof of \Propref{prop:lower}}{Proof of Proposition \ref*{prop:lower}}}\label{sec:counterexamples}
The parameters $m,{d},r,\vec s,\vec p,p$ are those in \Propref{prop:lower}. For $1\leq i\leq m$ and $\varnothing\ne I\subseteq\{1,\ldots,m\}$, recall
\begin{align*}
 d_i&=(1/p_i-1/2)_+,\qquad h_i=(1/2-1/p_i)_+,\qquad\text{and}\qquad D_I=\sum_{i\in I}d_i,\\
 S_I&=\sum_{i\in I}s_i/{d}\quad\text{and}\quad J_I=(|I|-1)/2+D_I=\sum_{i\in I}\max\{1/p_i,1/2\}-1/2.
\end{align*}

\Lemref{thm:fixedcritical} and \Lemref{prop:highnecessary} give the individual obstructions. After removing infinite exponents from $I$, we use \Lemref{thm:necessary} for $S_I<J_I$ and for $S_I=J_I$ with $D_I>0$, and \Lemref{prop:chirp} for equality with $D_I=0$. We first give the two lemmas used to assemble the examples.
\begin{lemma}\leavevmode\label{lem:fixedsymbol}
Let $m,d\in\mathbb N$, $0<p_i\leq\infty$, and $0<1/p=\sum_i1/p_i<\infty$. Let $Y=L^p$ or $L^{p,\infty}$ and let $\norm{\cdot}_X$ be a nonnegative absolutely homogeneous functional on $C_c^\infty((\R^{d})^m)$, possibly infinite, with $\norm0_X=0$. Suppose smooth $\tau_k$ and $f_{i,k}\in\mathcal S\cap H^{p_i}$ satisfy
\[
 \sup_{k\geq1}\left(\norm{\tau_k}_\infty+\sup_{j\in\Z}\norm{\tau_k(2^j\cdot)\psi}_{X}\right)<\infty,\quad \prod_{i=1}^m\norm{f_{i,k}}_{H^{p_i}}\leq1,\quad\text{and}\quad \norm{T_{\tau_k}(\vec f_k)}_Y\longrightarrow\infty.
\]
Assume that the supports of $\tau_k$ and $\prod_{i=1}^m\widehat f_{i,k}(\xi_i)$ are contained in $\{c\leq|\vec\xi|\leq C\}$ for all $k$, where $0<c<C<\infty$. Then there exist $\sigma\in C^\infty\cap C_0$ and tuples $\vec g_k$ with $g_{i,k}\in\mathcal S\cap H^{p_i}$ and $\norm{g_{i,k}}_{H^{p_i}}=1$ for every $i,k$, such that
\[
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{X}<\infty\quad\text{and}\quad \norm{T_\sigma(\vec g_k)}_Y\longrightarrow\infty.
\]
The joint Fourier supports of the tests lie in pairwise disjoint dilates of this annulus.
\end{lemma}
The equality cases in \Lemref{thm:necessary} and \Lemref{prop:chirp} use the following square-sum bound for multipliers at distinct oscillation scales.
\begin{lemma}\label{lem:separatedscales}
Let $m,d\in\mathbb N$, $\varnothing\ne I\subseteq\{1,\ldots,m\}$, $s_i>0$ for $i\in I$, $s_i\geq0$ otherwise, and $2\leq r<\infty$. Set $S\coloneqq\sum_{i\in I}s_i$.
Let $R_l\geq1$ with distinct $k_l=\lfloor\log_2 R_l\rfloor$, and choose $M\in\mathbb N$ with $2M>\max_{1\leq i\leq m} s_i$. Suppose a finite family $(F_l)_{l=1}^N$ in $\mathcal S((\R^{d})^m)$ satisfies, for all multiindices with $|\nu_i|\leq2M$ for $1\leq i\leq m$,
\[
 \left\|\prod_{i=1}^m\partial_i^{\nu_i}F_l\right\|_r
 \leq A R_l^{-S+\sum_{i\in I}|\nu_i|}.
\]
Then for arbitrary complex numbers $b_l$,
\begin{equation}\label{eq:detgrid}
 \left\|\sum_{l=1}^N b_l F_l\right\|_{L^r_{\vec s}}
 \lesssim A\left(\sum_{l=1}^N |b_l|^2\right)^{1/2}.
\end{equation}
\end{lemma}

In the next four lemmas we obtain the smooth examples by applying \Lemref{lem:fixedsymbol} with $X=L^r_{\vec s}$.
\begin{lemma}\label{thm:fixedcritical}
Let $m,{d}\in\mathbb N$, $m\geq2$, $1<r<\infty$, $s_v\geq0$, $0<p_v\leq\infty$, and $0<p<\infty$ with $1/p=\sum_{v=1}^m 1/p_v$. Suppose that $s_i\leq {d}/r$ for some $i$. If $Q=\prod_{v=1}^m Q_v$ is a nonempty bounded open product box with $0\notin\overline{Q_v}$ for every $v$, then for every $\delta>0$ and $M>0$ there exist $\sigma\in C_c^\infty(Q)$ with $0\leq\sigma\leq1$ and $f_v\in\mathcal S\cap H^{p_v}$ with $\norm{f_v}_{H^{p_v}}=1$ for $1\leq v\leq m$ such that
\begin{equation}\label{eq:arbitrarybudget}
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\delta
 \quad\text{and}\quad \norm{T_\sigma(\vec f)}_{p,\infty}>M.
\end{equation}
There are also two fixed $[0,1]$-valued multipliers, $\sigma_{\rm c}\in C_c(Q)$ smooth off one point and $\sigma_{\rm s}\in C^\infty\cap C_0$ on $(\R^{d})^m$. For each $\sigma\in\{\sigma_{\rm c},\sigma_{\rm s}\}$ there exist tuples $\vec g_k$ with $g_{v,k}\in\mathcal S\cap H^{p_v}$ and $\norm{g_{v,k}}_{H^{p_v}}=1$ for every $v,k$, such that
\begin{equation}\label{eq:criticalfailure}
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\infty\quad\text{and}\quad
 \norm{T_\sigma(\vec g_k)}_{p,\infty}\longrightarrow\infty.
\end{equation}
\end{lemma}
\begin{lemma}\label{prop:highnecessary}
Let $2<r<\infty$, $s_v\geq0$, $0<p_v\leq\infty$, and $0<p<\infty$ with $1/p=\sum_{v=1}^m 1/p_v$. If $2<p_i\leq\infty$ and $s_i\leq {d}\left(\frac12-\frac1{p_i}\right)$,
then there exist a fixed $\sigma\in C^\infty((\R^{d})^m)\cap C_0((\R^{d})^m)$ and tuples $\vec g_k$ with $g_{v,k}\in\mathcal S\cap H^{p_v}$ and $\norm{g_{v,k}}_{H^{p_v}}=1$ for every $v,k$, such that
\[
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\infty\quad\text{and}\quad
 \norm{T_\sigma(\vec g_k)}_{p,\infty}\longrightarrow\infty.
\]
\end{lemma}
\begin{lemma}\label{thm:necessary}
Assume $s_i>{d}/r$ for every $i$. For $\varnothing\ne I\subseteq\{i:p_i<\infty\}$ let $H_I=\{i\in I:p_i>2\}$, $L_I=I\setminus H_I$, and $u_L=\sum_{i\in L_I}1/p_i$. There is a fixed $\sigma\in C^\infty\cap C_0$ satisfying \eqref{eq:failprop} in each of the following cases.
\[
 S_I<J_I\ \text{ with }\ Y=L^{p,\infty}
 \qquad\text{or}\qquad S_I=J_I,\quad u_L>1/2\ \text{ with }\ Y=L^p.
\]
\end{lemma}
\begin{lemma}\label{prop:chirp}
Let $2<r<\infty$, $0<p_i\leq\infty$, $0<p<\infty$, $1/p=\sum_{i=1}^m 1/p_i$, and $\vec s\in[0,\infty)^m$. Let $I\subseteq\{1,\ldots,m\}$ have cardinality $q\geq2$. Suppose $s_i>0$ for every $i\in I$ and
\begin{equation}\label{eq:chirpface}
 \sum_{i\in I}s_i=\frac{(q-1){d}}{2}.
\end{equation}
Then there exist a fixed $\sigma\in C^\infty((\R^{d})^m)\cap C_0((\R^{d})^m)$ and tuples $\vec g_k$ with $g_{i,k}\in\mathcal S\cap H^{p_i}$ and $\norm{g_{i,k}}_{H^{p_i}}=1$ for every $i,k$, such that
\[
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^r_{\vec s}}<\infty
 \quad\text{and}\quad \norm{T_\sigma(\vec g_k)}_{p,\infty}\longrightarrow\infty.
\]
\end{lemma}
\subsection[Proof of Proposition~\ref*{prop:lower}]{\texorpdfstring{Proof of \Propref{prop:lower}}{Proof of Proposition~\ref*{prop:lower}}}
\begin{proof}[Proof of \Propref{prop:lower}]
\textit{Individual orders.} If $s_i\leq {d}/r$, the smooth example in \Lemref{thm:fixedcritical} gives \eqref{eq:failprop} with $Y=L^{p,\infty}$. If ${d}/r<s_i\leq {d}h_i$, then $p_i>2$ and \Lemref{prop:highnecessary} gives \eqref{eq:failprop} with $Y=L^{p,\infty}$. This proves \textup{(i)}.

\textit{Subsets.} For \textup{(ii)} and \textup{(iii)}, assume $s_i/{d}>\max\{1/r,h_i\}$ for all $i$, since otherwise \textup{(i)} applies. Fix $I$ with $S_I\leq J_I$ and set $I'=\{i\in I:p_i<\infty\}$. If $I'=\varnothing$, then $S_I>|I|/2>J_I$. Thus $I'\ne\varnothing$. Each omitted index has $s_i/{d}>1/2$, whence
\[
 J_{I'}-S_{I'}=J_I-S_I+\sum_{i\in I\setminus I'}(s_i/{d}-1/2).
\]
If $S_I<J_I$ or $I'\subsetneq I$, the right side is positive. \Lemref{thm:necessary} for $I'$ gives \eqref{eq:failprop} with $Y=L^{p,\infty}$. This proves \textup{(ii)} and covers equality when $I$ contains an infinite exponent.

Suppose $I'=I$ and $S_I=J_I$. If $D_I>0$, some $p_i<2$ on $I$, hence $\sum_{i\in L_I}1/p_i>1/2$. By \Lemref{thm:necessary}, \eqref{eq:failprop} holds with $Y=L^p$. If $D_I=0$, then $\sum_{i\in I}s_i=(|I|-1){d}/2>0$. Thus $|I|\geq2$ and \Lemref{prop:chirp} gives \eqref{eq:failprop} with $Y=L^{p,\infty}$. Since $\|h\|_{p,\infty}\leq\|h\|_p$, this also excludes strong type. In each case the construction of \Lemref{lem:fixedsymbol} separates the supports of the dilated tests.
\label{endproof:lower}
\end{proof}

\subsection[Proof of Lemma~\ref*{lem:fixedsymbol} and Lemma~\ref*{lem:separatedscales}]{\texorpdfstring{Proof of \Lemref{lem:fixedsymbol} and \Lemref{lem:separatedscales}}{Proof of Lemma~\ref*{lem:fixedsymbol} and Lemma~\ref*{lem:separatedscales}}}
\begin{proof}[Proof of \Lemref{lem:fixedsymbol}]
Omit tuples with a zero factor. Dividing each $f_{i,k}$ by its $H^{p_i}$ norm preserves the supports and multiplies the lower bound by $(\prod_i\norm{f_{i,k}}_{H^{p_i}})^{-1}\geq1$. Pass to a subsequence with $\norm{H_k}_Y\geq2^{2k}$, where $H_k=T_{\tau_k}(\vec f_k)$. Choose $D\in\mathbb N$ with $2^D>4C/c$. Set $J_k=kD$ and
\begin{equation}\label{eq:fixedassembly}
 \sigma(\vec\xi)\coloneqq\sum_{k=1}^\infty2^{-k}\tau_k(2^{-J_k}\vec\xi).
\end{equation}
The annuli $c2^{J_k}\leq|\vec\xi|\leq C2^{J_k}$ are disjoint and locally finite. Thus $\sigma$ is smooth, and the bound $2^{-k}\sup_l\norm{\tau_l}_\infty$ on the $k$th annulus gives $\sigma\in C_0$. Set $\mathcal J_k=\{j\in\Z:c/2\leq2^{j-J_k}\leq2C\}$, $N_0=1+\lceil\log_2(4C/c)\rceil$, and $C_X=\sup_{k,j}\norm{\tau_k(2^j\cdot)\psi}_X$. Since $\supp\psi\subseteq\{1/2\leq|\vec\xi|\leq2\}$, the $k$th summand can contribute only for $j\in\mathcal J_k$. The sets $\mathcal J_k$ are disjoint since $2^Dc/2>2C$, and $\#\mathcal J_k\leq N_0$. Thus by homogeneity,
\[
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_X=\sum_{k=1}^\infty2^{-k}\sum_{j\in\mathcal J_k}\norm{\tau_k(2^{j-J_k}\cdot)\psi}_X\leq N_0 C_X.
\]
Define the dilated tests by
\[
 g_{i,k}(x)=2^{J_k{d}/p_i}f_{i,k}(2^{J_k}x)\quad\text{and hence}\quad
 \widehat g_{i,k}(\xi)=2^{J_k{d}(1/p_i-1)}\widehat f_{i,k}(2^{-J_k}\xi).
\]
These dilations preserve the norms, using the radial maximal function for $p_i\leq1$ and the supremum norm for $p_i=\infty$. Only the $k$th block meets the joint Fourier support. With $d_h(\lambda)=|\{x:|h(x)|>\lambda\}|$, a change of variables in \eqref{eq:operator} gives
\begin{align*}
 T_\sigma(\vec g_k)(x)&=2^{-k}2^{J_k{d}/p}H_k(2^{J_k}x),\\
 \text{and}\quad d_{T_\sigma(\vec g_k)}(\lambda)&=2^{-J_k{d}}d_{H_k}(2^{k-J_k{d}/p}\lambda)\qquad(\lambda>0).
\end{align*}
Taking $\sup_{\lambda>0}\lambda d_{T_\sigma(\vec g_k)}(\lambda)^{1/p}$ for weak type or integrating the $p$th power for strong type yields
\begin{equation}\label{eq:fixedtestend}
 \norm{T_\sigma(\vec g_k)}_Y=2^{-k}\norm{H_k}_Y\geq2^k
 \quad\text{and}\quad \norm{g_{i,k}}_{H^{p_i}}=1\quad(1\leq i\leq m).
\end{equation}
The joint supports lie in the disjoint annuli $2^{J_k}\{c\leq|\vec\xi|\leq C\}$.
\end{proof}
\needspace{6\baselineskip}
\begin{proof}[Proof of \Lemref{lem:separatedscales}]
Recall $k_l=\lfloor\log_2R_l\rfloor$ and $S=\sum_{i\in I}s_i$. For $i\in I$ estimate the projection in $\xi_i$ directly when $a_i\leq k_l$.
 If $a_i>k_l$, we factor $2^{-2Ma_i}(-\Delta_{\xi_i})^M$ from the projection. For $i\notin I$ we make the same distinction at $a_i=0$. All remaining kernels have uniformly bounded $L^1$ norms. Since $R_l\eqsim2^{k_l}$, we obtain, with $c=\min\{\min_{i\in I}s_i,\min_i(2M-s_i)\}>0$,
\begin{align*}
 2^{\sum_{i=1}^m s_i a_i}\norm{\Delta_{\vec a}F_l}_r
 &\lesssim A R_l^{-S}\prod_{i\in I}2^{s_i a_i}\min\{1,(2^{-a_i}R_l)^{2M}\}
                      \prod_{\substack{1\leq i\leq m\\i\notin I}}2^{-(2M-s_i)a_i}\\
 &\lesssim A\,2^{-c\sum_{i\in I}|a_i-k_l|-c\sum_{\substack{1\leq i\leq m\\i\notin I}}a_i}
 \eqqcolon A K_l(\vec a).
\end{align*}
Fix $i_0\in I$. For the first sum below, we sum the factor for $i_0$ over distinct $k_l$ and bound the other factors by one. Thus
\[
 \sup_{\va\in\N^m}\sum_{l=1}^N K_l(\va)\leq\sum_{k\in\Z}2^{-c|k|}\lesssim1,
 \quad\text{and}\quad
 \sup_{1\leq l\leq N}\sum_{\va\in\N^m}K_l(\va)\lesssim1.
\]
The second bound follows by summing geometric series in each coordinate. By \eqref{eq:productsynthesis}, Minkowski in $L^{r/2}$ and Cauchy--Schwarz with weights $K_l(\va)$,
\begin{align*}
 \left\|\sum_{l=1}^N b_l F_l\right\|_{L^r_{\vec s}}^2
 &\lesssim\sum_{\va\in\N^m}\left(\sum_{l=1}^N |b_l|\,2^{\sum_{i=1}^m s_i a_i}\norm{\Delta_{\va}F_l}_r\right)^2\\
 &\lesssim A^2\sum_{\va\in\N^m}\left(\sum_{l=1}^N |b_l|K_l(\va)\right)^2
 \lesssim A^2\sum_{\va\in\N^m}\sum_{l=1}^N |b_l|^2 K_l(\va)
 \lesssim A^2\sum_{l=1}^N |b_l|^2.\qedhere
\end{align*}
\end{proof}
\subsection[Proof of Lemma~\ref*{thm:fixedcritical} and Lemma~\ref*{prop:highnecessary}]{\texorpdfstring{Proof of \Lemref{thm:fixedcritical} and \Lemref{prop:highnecessary}}{Proof of Lemma~\ref*{thm:fixedcritical} and Lemma~\ref*{prop:highnecessary}}}\label{sec:individualconcentration}
\begin{proof}[Proof of \Lemref{thm:fixedcritical}]
Choose $0\leq\phi\leq1$ in $C_c^\infty(B(0,2))$ equal to one on $B(0,1)$. For $0<\rho\leq1$, $c\in\R^{d}$, and an integer $L\geq1$, set
\begin{equation}\label{eq:localcap}
 b_{c,L}(\xi)\coloneqq\frac1L\sum_{l=1}^L\phi(2^l(\xi-c)/\rho).
\end{equation}
Then $0\leq b_{c,L}\leq1$, $\supp b_{c,L}\subsetneq B(c,\rho)$, and $b_{c,L}=1$ on $B(c,\rho 2^{-L})$. We claim that
\begin{equation}\label{eq:criticalcutoff}
 \|(I-\Delta)^{{d}/(2r)}b_{c,L}\|_{L^r(\R^{d})}\lesssim_r L^{-1+1/\min(r,2)}.
\end{equation}
The constant is independent of $c$, $\rho$, and $L$.
\par
To prove \eqref{eq:criticalcutoff}, write $\Delta_k$ for the one-variable projection with multiplier $\varphi_k$ $(k\in\N)$, and set $s={d}/r$, $R_l=2^l/\rho$, and $g_l=\phi(R_l(\cdot-c))$.
 For an integer $D>s/2$ and $\eta=\min(s,2D-s)$,
\begin{align*}
 \|g_l\|_r&\lesssim R_l^{-s}\quad\text{and}\quad
 \|(-\Delta)^Dg_l\|_r\lesssim_D R_l^{2D-s},\\
 2^{ks}\|\Delta_k g_l\|_r&\lesssim (2^k/R_l)^s\min\{1,(R_l/2^k)^{2D}\}
 \leq 2^{-\eta|k-\log_2 R_l|}.
\end{align*}
For $2^k>R_l$ we factored $2^{-2Dk}(-\Delta)^D$ from $\Delta_k$. The remaining convolution kernel has uniformly bounded $L^1$ norm. With ${v_0}\coloneqq\min(r,2)>1$, the Bessel potential square function gives
\begin{align}
 L\|(I-\Delta)^{s/2}b_{c,L}\|_r
 &\lesssim \left\|\left(\sum_{k=0}^\infty2^{2ks}\left|\sum_{l=1}^L\Delta_kg_l\right|^2\right)^{1/2}\right\|_r\notag\\
 &\leq \left(\sum_{k=0}^\infty\left(\sum_{l=1}^L2^{ks}\|\Delta_kg_l\|_r\right)^{v_0}\right)^{1/{v_0}}\notag\\
 &\lesssim \left(\sum_{k=0}^\infty\left(\sum_{l=1}^L2^{-\eta|k-l-\log_2(1/\rho)|}\right)^{v_0}\right)^{1/{v_0}}\notag\\
 &\lesssim L^{1/{v_0}}.\label{eq:capconv}
\end{align}
For the second line we used Minkowski's inequality in $L^{r/2}$ if $r\geq2$ and the pointwise $\ell^r$--$\ell^2$ norm inequality if $r<2$. The last line follows by applying Young's inequality on $\Z$ to the indicator of $\{1,\ldots,L\}$, since $\sup_{t\in\R}\sum_{k\in\Z}2^{-\eta|k-t|}<\infty$. Dividing by $L$ proves \eqref{eq:criticalcutoff}.

\par\smallskip\noindent\textit{A symbol with small Sobolev norm.}
Take $i=1$ and $s_1={d}/r$. For $s_1<{d}/r$ apply the integrable Bessel kernel of order ${d}/r-s_1$ in $\xi_1$ to each differentiated localization.
Let $N=2^a$ with $a\geq4$ and $\mathbf e_1=(1,0,\ldots,0)$. In $Q_1,Q_2$ choose progressions $c_k=c_*+kd_0\mathbf e_1$ and $d_k=d_*+kd_0\mathbf e_1$ $(1\leq k\leq N)$ with $d_0>0$. Choose $0<\rho\leq1$ so the closed $2\rho$-balls in each progression are disjoint and lie in the respective box. Take $\chi_k\in C_c^\infty(B(d_k,\rho))$ equal to one on $B(d_k,\rho/2)$ and, for $v\geq3$, $\chi_v^0\in C_c^\infty(Q_v)$ equal to one near $\zeta_v\in Q_v$. All cutoffs take values in $[0,1]$.

With $P_0=B_0=1$ use the Rudin--Shapiro recursion
\[
 P_{a+1}(w)=P_a(w)+w^{2^a}B_a(w)\quad\text{and}\quad B_{a+1}(w)=P_a(w)-w^{2^a}B_a(w).
\]
Disjoint powers give signs $e_k,e'_k$ as the coefficients of $w^k$ in $wP_a,wB_a$, respectively. For $|w|=1$,
\[
 |P_{a+1}(w)|^2+|B_{a+1}(w)|^2=2(|P_a(w)|^2+|B_a(w)|^2)
 \quad\Longrightarrow\quad |P_a(w)|^2+|B_a(w)|^2=2N.
\]
Take independent Rademacher signs $(\delta_z)_{z=2}^{2N}$. All pairs with $k+l=z$ give the same frequency $c_*+d_*+zd_0\mathbf e_1$ and use the same sign in
\begin{equation}\label{eq:localpositivesymbol}
 \sigma_{N,L}(\vec\xi)\coloneqq\sum_{k,l=1}^N\frac{1+\delta_{k+l}e_ke'_l}{2}\,
 b_{c_k,L}(\xi_1)\chi_l(\xi_2)\prod_{v=3}^m\chi_v^0(\xi_v).
\end{equation}
The supports in \eqref{eq:localpositivesymbol} are disjoint, hence $\sigma_{N,L}\in C_c^\infty(Q)$ and $0\leq\sigma_{N,L}\leq1$. Since $\overline Q$ avoids zero, only finitely many $j$ occur, independently of $N$ and $L$. Using the dilation and cutoff estimates in \Lemref{lem:localizationtools}, the product structure in \eqref{eq:sobdef}, and \eqref{eq:criticalcutoff}, we obtain
\begin{align}
 \sum_{j\in\Z}\|\sigma_{N,L}(2^j\cdot)\psi\|_{L^r_{\vec s}}
 &\lesssim_Q \|\sigma_{N,L}\|_{L^r_{\vec s}}\notag\\
 &\leq\sum_{k,l=1}^N\|b_{c_k,L}\|_{L^r_{s_1}}\|\chi_l\|_{L^r_{s_2}}
       \prod_{v=3}^m\|\chi_v^0\|_{L^r_{s_v}} \leq C_{Q,N,\rho,\vec s,r} L^{-1+1/\min(r,2)}.\label{eq:localbudget}
\end{align}
For fixed $N$ and $\rho$ this tends to zero uniformly in the signs.

\passage{The tests}
Choose $g\in\mathcal S$ with $g(0)\ne0$ and compactly supported $\widehat g$. For small $\lambda>0$, $h(x)=|g(\lambda x)|^2$ satisfies $\supp\widehat h\subsetneq B(0,1)$ and $\inf_{B(0,1)}h>0$. Choose $0<\epsilon\leq\min\{\rho2^{-L}/4,d_0/(2\sqrt {d})\}$ with $\chi_v^0=1$ on $B(\zeta_v,\epsilon)$ for $v\geq3$. Define
\begin{gather*}
 f_1(x)\coloneqq N^{-1/2}\epsilon^{{d}/p_1}h(\epsilon x)\sum_{k=1}^N e_k e^{2\pi i c_k\cdot x},\quad f_2(x)\coloneqq N^{-1/2}\epsilon^{{d}/p_2}h(\epsilon x)\sum_{l=1}^N e'_l e^{2\pi i d_l\cdot x},\\
 \text{and}\quad f_v(x)\coloneqq \epsilon^{{d}/p_v}h(\epsilon x)e^{2\pi i \zeta_v\cdot x}\qquad(3\leq v\leq m).
\end{gather*}
Since $\supp\widehat f_v\subsetneq Q_v$, \eqref{eq:synthesis} for $p_v<\infty$, the supremum norm for $p_v=\infty$, and $|P_a|,|B_a|\leq\sqrt{2N}$ give the test function bounds
\begin{equation}\label{eq:localhardy}
 \prod_{v=1}^m\|f_v\|_{H^{p_v}}\lesssim_Q\prod_{v=1}^m\|f_v\|_{p_v}
 \lesssim\prod_{v=1}^m\|\epsilon^{{d}/p_v}h(\epsilon\cdot)\|_{p_v}=\prod_{v=1}^m\|h\|_{p_v},
\end{equation}
uniformly in $N,L,d_0,\rho$, and $\epsilon$.

\passage{A level set of positive proportion}
On packet $(k,l)$ only $b_{c_k,L}\chi_l$ survives and equals one. Multiplying the signs in the tests by the coefficient in \eqref{eq:localpositivesymbol} gives $(e_ke'_l+\delta_{k+l})/2$. Set $t=d_0x_1$ and $w=e^{2\pi it}$. Since $n_z=\min\{z-1,2N+1-z\}$ pairs have sum $z$, removing the common phase gives
\begin{equation}\label{eq:localexact}
 |T_{\sigma_{N,L}}(\vec f)(x)|=\frac{\epsilon^{{d}/p}|h(\epsilon x)|^m}{2N}
 \left|w^2P_a(w)B_a(w)+Y(t)\right|,
 \qquad Y(t)\coloneqq\sum_{z=2}^{2N}\delta_z n_z w^z.
\end{equation}
Independence leaves only even multiplicities. The three pairings count each constant quadruple three times. Thus
\begin{align}
 A\coloneqq\E_\delta|Y(t)|^2&=\sum_{z=2}^{2N}n_z^2=2\sum_{k=1}^{N-1}k^2+N^2=\frac{2N^3+N}{3}\geq N^3/2,\notag\\*
 \text{and}\quad \E_\delta|Y(t)|^4&=2A^2+\left|\sum_{z=2}^{2N}n_z^2w^{2z}\right|^2-2\sum_{z=2}^{2N}n_z^4\leq3A^2.\label{eq:localcollision}
\end{align}
By Paley--Zygmund and \eqref{eq:localcollision}, for every $t$,
\[
 \mathbb P_\delta(|Y(t)|>N^{3/2}/2)\geq
 \mathbb P_\delta(|Y(t)|^2>A/2)\geq\frac{A^2}{4\E_\delta|Y(t)|^4}\geq\frac1{12}.
\]
By Fubini on $[0,1)$ we can fix signs for which $E=\{t\in[0,1):|Y(t)|>N^{3/2}/2\}$ has measure at least $1/12$. On $E$, since $|P_a B_a|\leq N$,
\[
 |w^2P_a(w)B_a(w)+Y(t)|>N^{3/2}/2-N\geq N^{3/2}/4\qquad(N\geq16).
\]
Let $K=\lfloor d_0/(2\sqrt {d}\,\epsilon)\rfloor\geq1$ and $a_0=K/d_0$. Then $(4\sqrt {d}\,\epsilon)^{-1}\leq a_0\leq(2\sqrt {d}\,\epsilon)^{-1}$. The cube $[0,a_0]^{d}$ lies in $B(0,\epsilon^{-1})$ and contains $K$ full periods in $x_1$. Thus
\[
 \big|\{x\in[0,a_0]^{d}:d_0x_1\bmod 1\in E\}\big|
 =a_0^{{d}-1}(K/d_0)|E|\geq a_0^{d}/12\gtrsim\epsilon^{-{d}}.
\]
On this set \eqref{eq:localexact} exceeds $c_h\sqrt N\,\epsilon^{{d}/p}$, where $c_h=(\inf_{B(0,1)}h)^m/8$. Normalize each factor by $F_v=f_v/\norm{f_v}_{H^{p_v}}$. By \eqref{eq:localhardy},
\begin{equation}\label{eq:localweak}
 \norm{T_{\sigma_{N,L}}(\vec F)}_{p,\infty}
 \gtrsim_Q \sqrt N\,\epsilon^{{d}/p}(\epsilon^{-{d}})^{1/p}=\sqrt N .
\end{equation}
Choose $N$ so the lower bound in \eqref{eq:localweak} exceeds $M$, then the progressions and $\rho$. Take $L$ making \eqref{eq:localbudget} less than $\delta$, and finally $\epsilon$ as above. This proves \eqref{eq:arbitrarybudget} with $\supp\widehat F_v\subsetneq Q_v$.

\passage{Two fixed symbols}
Choose product boxes $Q^{(k)}$ shrinking to a point $\xi^*\in Q$, with closures in a compact subbox of $Q$ and pairwise disjoint closed first projections. In $Q^{(k)}$ use \eqref{eq:arbitrarybudget} and \eqref{eq:localweak} with $\delta=2^{-k}$ and $M=2^{2k}$ to obtain $\sigma_k$ and normalized $\vec F^{(k)}$. The series $\sigma_{\rm c}=\sum_{k\geq1}2^{-k}\sigma_k$ converges uniformly and is locally finite off $\xi^*$. For each $j$ the series converges absolutely in $L^r_{\vec s}$ after localization, and uniform convergence identifies its limit with $\sigma_{\rm c}(2^j\cdot)\psi$. Since $\supp\widehat F_1^{(k)}\subsetneq Q_1^{(k)}$ isolates $\sigma_k$,
\[
 \sum_{j\in\Z}\norm{\sigma_{\rm c}(2^j\cdot)\psi}_{L^r_{\vec s}}\leq\sum_{k\geq1}2^{-2k}
 \quad\text{and}\quad
 \norm{T_{\sigma_{\rm c}}(\vec F^{(k)})}_{p,\infty}=2^{-k}\norm{T_{\sigma_k}(\vec F^{(k)})}_{p,\infty}>2^k .
\]
A common annulus contains $\overline Q$. \Lemref{lem:fixedsymbol} yields $\sigma_{\rm s}$ in \eqref{eq:fixedassembly} from the same blocks and tests. Both sums take values in $[0,1]$, and \eqref{eq:fixedtestend} proves \eqref{eq:criticalfailure} for $\sigma_{\rm s}$.
\end{proof}
\begin{proof}[Proof of \Lemref{prop:highnecessary}]
For powers of two $R\geq4$ let $\Lambda_R=\{R,\ldots,2R-1\}^{d}$. There are signs $e_k\in\{-1,1\}$ on $\Lambda_R$ such that
\begin{equation}\label{eq:RS}
 \sup_{y\in\R^{d}}\left|\sum_{k\in\Lambda_R}e_ke^{2\pi i k\cdot y}\right|\leq C_{d} R^{{d}/2}.
\end{equation}
Indeed, shift the powers of the Rudin--Shapiro polynomial $P_{\log_2R}$ to $R,\ldots,2R-1$ and take its ${d}$-fold tensor product.

For $0\leq\eta\in C_c^\infty((-1,1)^{d})$ positive on $[-1/2,1/2]^{d}$, define
\[
 \widehat{\phi_{\mathrm{card}}}(\xi)\coloneqq \eta(\xi)\Big(\sum_{k\in\Z^{d}}\eta(\xi+k)\Big)^{-1}.
\]
Then \phantomsection\label{claim:cardinal}$\phi_{\mathrm{card}}\in\mathcal S$. The periodization of $\widehat{\phi_{\mathrm{card}}}$ equals one. Hence for $k\in\Z^{d}$,
\[
 \phi_{\mathrm{card}}(k)=\int_{[0,1]^{d}}e^{2\pi i k\cdot\xi}
 \sum_{l\in\Z^{d}}\widehat{\phi_{\mathrm{card}}}(\xi+l)\,\mathrm d\xi
 =\boldsymbol 1_{\{0\}}(k).
\]
Choose $b_0\in\Z^{d}$ far from zero and $\theta\in C_c^\infty(\R^{d}\setminus\{0\})$ equal to one on $b_0+[-1,1]^{d}$. Write $e(t)=e^{2\pi it}$. We first take $s_i=s_i^*\coloneqq {d}(1/2-1/p_i)>0$. For $R_l=4^l$ $(l\geq1)$ choose signs $e_{l,y}$ on $\Lambda_{R_l}$ as in \eqref{eq:RS}. Define
\[
 \mathcal P_l(\xi)\coloneqq\sum_{y\in\Lambda_{R_l}}e_{l,y}e(-y\cdot\xi),\qquad
 \text{with}\quad\norm{\mathcal P_l}_\infty\lesssim R_l^{{d}/2}.
\]
Since ${d}(1-1/p_i)={d}/2+s_i$, define
\begin{equation}\label{eq:hightranslates}
 \tau_l(\vec\xi)\coloneqq R_l^{-{d}(1-1/p_i)}\mathcal P_l(\xi_i)\prod_{v=1}^m\theta(\xi_v)\quad\text{and}\quad
 V_N\coloneqq\sum_{l=1}^N\tau_l.
\end{equation}
Bernstein's inequality gives $\norm{\partial^\nu \mathcal P_l}_\infty\lesssim_\nu R_l^{|\nu|}\norm{\mathcal P_l}_\infty\lesssim_\nu R_l^{|\nu|+{d}/2}$. The support $(\supp\theta)^m$ lies in a fixed annulus, hence only a fixed finite set of $j$ occurs. Uniformly in $j$,
\[
 \norm{\tau_l}_\infty\lesssim R_l^{-s_i}\quad\text{and}\quad \norm{\prod_{v=1}^m\partial_v^{\beta_v}[\tau_l(2^j\cdot)\psi]}_r\lesssim_{\vec\beta}R_l^{|\beta_i|-s_i}.
\]
Since $s_i>0$, we have $\norm{V_N}_\infty\lesssim\sum_{l=1}^N4^{-ls_i}\lesssim1$. For $F_l=\tau_l(2^j\cdot)\psi$, $I=\{i\}$, $k_l=2l$, and $b_l=1$, \eqref{eq:detgrid} gives
\begin{equation}\label{eq:highrandomnorm}
 \sup_{j\in\Z}\norm{V_N(2^j\cdot)\psi}_{L^r_{\vec s}}\lesssim\sqrt N.
\end{equation}
\needspace{4\baselineskip}
The sets $-\Lambda_{R_l}$ are disjoint. To prescribe the values on all of them with a single Schwartz test, take
\begin{align}
 f_{i,N}(x)&\coloneqq e(b_0\cdot x)\sum_{l=1}^N R_l^{-{d}/p_i}\sum_{y\in\Lambda_{R_l}}e_{l,y}\phi_{\mathrm{card}}(x+y),\label{eq:highinterptest}\\*
 \text{and}\quad f_v(x)&\coloneqq e(b_0\cdot x)\phi_{\mathrm{card}}(x)\qquad(v\ne i).\notag
\end{align}
All Fourier supports lie where $\theta=1$. Set $u_{-y}=R_l^{-{d}/p_i}e_{l,y}$ for $y\in\Lambda_{R_l}$ and $u_k=0$ elsewhere. Since $C_\phi=\sup_x\sum_{k\in\Z^{d}}|\phi_{\mathrm{card}}(x-k)|<\infty$, H\"older's inequality for $p_i<\infty$ gives
\[
 \norm{f_{i,N}}_{p_i}^{p_i}
 \lesssim\int_{\R^{d}}\sum_{k\in\Z^{d}}|u_k|^{p_i}|\phi_{\mathrm{card}}(x-k)|\,\mathrm dx =\norm{\phi_{\mathrm{card}}}_1\sum_{l=1}^NR_l^{-{d}}|\Lambda_{R_l}|
 =N\norm{\phi_{\mathrm{card}}}_1 .
\]
For $p_i=\infty$ we have $|u_k|\leq1$ and $\norm{f_{i,N}}_\infty\leq C_\phi$. Using \eqref{eq:synthesis} only at finite exponents and the supremum norm elsewhere gives
\begin{equation}\label{eq:highinterpbound}
 \norm{f_{i,N}}_{H^{p_i}}\lesssim N^{1/p_i}\quad\text{and}\quad \prod_{\substack{1\leq v\leq m\\v\ne i}}\norm{f_v}_{H^{p_v}}\lesssim1.
\end{equation}
For $y\in\Lambda_{R_l}$ the cardinal property and $b_0\in\Z^{d}$ give $f_{i,N}(-y)=R_l^{-{d}/p_i}e_{l,y}$. To control $f_{i,N}$ near $-y$, write $b={d}/p_i\in[0,{d}/2)$. The $l$th sum in \eqref{eq:highinterptest} and its first derivatives are $O(R_l^{-b})$ by bounded periodization. For $l'\ne l$ and $y'\in\Lambda_{R_{l'}}$ we have $|y-y'|\gtrsim\max(R_l,R_{l'})$. By Schwartz decay with $D>{d}+1$, for $|x|\leq1/4$,
\begin{align}
 |f_{i,N}(x-y)|+|\nabla f_{i,N}(x-y)|
 &\lesssim_D R_l^{-b}+R_l^{-D}\sum_{l'=1}^{l-1}R_{l'}^{{d}-b}
                  +\sum_{l'=l+1}^{N}R_{l'}^{{d}-b-D}\notag\\
 &\lesssim R_l^{-b}+R_l^{{d}-b-D}\lesssim R_l^{-{d}/p_i}.\label{eq:highlocalderivative}
\end{align}

By \eqref{eq:operator} and \eqref{eq:hightranslates},
\begin{align}
 T_{V_N}(f_1,\ldots,f_{i,N},\ldots,f_m)(x)&=\prod_{\substack{1\leq v\leq m\\v\ne i}}f_v(x)\,Z_N(x),\notag\\
 \text{where}\quad Z_N(x)&\coloneqq\sum_{l=1}^N R_l^{-{d}(1-1/p_i)}\sum_{y\in\Lambda_{R_l}}e_{l,y} f_{i,N}(x-y).\label{eq:hightranslatedout}
\end{align}
At the origin the signs in \eqref{eq:hightranslatedout} cancel those in $f_{i,N}(-y)$. Using \eqref{eq:highlocalderivative} for the derivative, we obtain
\[
 Z_N(0)=\sum_{l=1}^N R_l^{-{d}}|\Lambda_{R_l}|=N\quad\text{and}\quad\sup_{|x|\leq1/4}|\nabla Z_N(x)|\lesssim N.
\]
As $f_v(0)=1$ for $v\ne i$, a ball $B$ independent of $N$ satisfies $|T_{V_N}(\vec f_N)|\geq cN$ on $B$, where $\vec f_N$ is the tuple in \eqref{eq:highinterptest}. Test at height $cN/2$. Write $W_N=V_N/\sqrt N$ and let $\vec F_N$ be $\vec f_N$ with each factor normalized in $H^{p_v}$. By \eqref{eq:highinterpbound},
\begin{equation}\label{eq:highweakgrowth}
 \norm{T_{W_N}(\vec F_N)}_{p,\infty}
 \gtrsim\frac{N|B|^{1/p}}{\sqrt N\,N^{1/p_i}}\eqsim N^{1/2-1/p_i}\longrightarrow\infty .
\end{equation}
For $p_i=\infty$ the lower bound is of order $\sqrt N$. Both $\supp W_N$ and the joint Fourier support lie in $(\supp\theta)^m$, and $\norm{W_N}_\infty\lesssim1$. By \eqref{eq:highrandomnorm} we may apply \Lemref{lem:fixedsymbol} to $(W_N,\vec F_N)$. A single subsequence in \eqref{eq:fixedassembly} gives the same $\sigma$ for all the dilated tests. For $s_i<s_i^*$, convolution in $\xi_i$ with the Bessel potential kernel of order $s_i^*-s_i$ bounds each localized norm by its value at $s_i^*$. This leaves $\sigma$ and the tests unchanged.
\end{proof}
\subsection[Proof of Lemma~\ref*{thm:necessary}]{\texorpdfstring{Proof of \Lemref{thm:necessary}}{Proof of Lemma~\ref*{thm:necessary}}}\label{sec:jointobstructions}
\begin{proof}[Proof of \Lemref{thm:necessary}]
Fix $I$ as in the lemma and set
\[
 q=|I|,\qquad S=\sum_{i\in I}s_i,\quad\text{and}\quad
 J_I=\sum_{i\in I}\max\{1/p_i,1/2\}-1/2.
\]
We adapt the lattice construction in~\Fullcite{GHH} (see also~\Fullcite{LB}). One grid suffices for $S<{d}J_I$. At equality we sum the $p$th moments over disjoint annuli. Recall the partition
\[
 H_I=\{i\in I:p_i>2\}\quad\text{and}\quad L_I=I\setminus H_I.
\]
For $h_i=(1/2-1/p_i)_+$, write
\[
 H\coloneqq\sum_{i\in I}h_i,\qquad v\coloneqq\sum_{\substack{1\leq i\leq m\\i\notin I}}1/p_i,\quad\text{and}\quad u_L\coloneqq\sum_{i\in L_I}1/p_i.
\]
The exponents in the single-scale lower bound and in the sum of moments are determined by
\begin{align*}
 H-v+1/p&=\sum_{i\in I}(h_i+1/p_i)=J_I+1/2,\\
 \text{and}\quad 1-p\left(v+\sum_{i\in H_I}1/p_i\right)&=pu_L.
\end{align*}

\proofdirection{Common grid estimates}
Take $R\geq4$ dyadic. Let $\Lambda_R=\{R,\ldots,2R-1\}^{d}$ and choose the signs $e_k\in\{-1,1\}$ $(k\in\Lambda_R)$ satisfying \eqref{eq:RS}.
 Choose $0\leq\vartheta\in C_c^\infty((-1/4,1/4)^{d})$ nonzero and $\chi\in C_c^\infty((-1/3,1/3)^{d})$ equal to one on $\supp\vartheta$. For $i\in H_I$ let
\begin{equation}\label{eq:randomhighfunctions}
 \widehat f_{i,R}(\xi)\coloneqq R^{{d}h_i}\sum_{k\in\Lambda_R}e_k\chi(R\xi-k).
\end{equation}
Fourier inversion followed by \eqref{eq:RS} gives, for every $M>0$,
\begin{align}
 |f_{i,R}(x)|
 &=R^{{d}h_i-{d}}|\check\chi(x/R)|\left|\sum_{k\in\Lambda_R}e_k e^{2\pi i k\cdot x/R}\right|\notag\\
 &\lesssim R^{{d}h_i-{d}/2}|\check\chi(x/R)|
 \lesssim_M R^{-{d}/p_i}(1+|x|/R)^{-M}.\label{eq:highenvelope}
\end{align}
Hence $\norm{f_{i,R}}_{p_i}\lesssim1$. For $i\in L_I$ choose $f_i\in\mathcal S$ such that $\widehat f_i$ equals one on $[3/4,9/4]^{d}$ and is supported in a slightly larger box away from zero.

Let $b_1\in C_c^\infty(\R^{d}\setminus\{0\})$ equal one near $\mathbf e_1$. As in \eqref{eq:localpositivesymbol}, use one random sign for each sum of frequencies. For independent Rademacher signs $\epsilon_l$ indexed by $l\in\mathcal L_R=\{\sum_{i\in I}k_i:k_i\in\Lambda_R\}$, set
\begin{equation}\label{eq:gridsymbol}
 \tau_R(\vec\xi)\coloneqq R^{-S}\sum_{(k_i)_{i\in I}\in\Lambda_R^q}  \epsilon_{\sum_{i\in I}k_i}\prod_{i\in H_I}e_{k_i} \cdot\prod_{i\in I}\vartheta(R\xi_i-k_i)\prod_{\substack{1\leq i\leq m\\i\notin I}}b_1(\xi_i).
\end{equation}
For fixed $R$ the cubes $B_{R,k}=R^{-1}(k+[-1/4,1/4]^{d})$ are disjoint. Thus $\norm{\tau_R}_\infty\lesssim R^{-S}$. Only finitely many $j$ occur, independently of $R$, and differentiation gives
\[
 \norm{\prod_{i=1}^m\partial_i^{\beta_i}[\tau_R(2^j\cdot)\psi]}_r\lesssim_{\vec\beta} R^{\sum_{i\in I}|\beta_i|-S}.
\]
Thus \eqref{eq:scaled} with $R_i=R$ on $I$ and $R_i=1$ elsewhere gives $\sup_{j\in\Z}\norm{\tau_R(2^j\cdot)\psi}_{L^r_{\vec s}}\lesssim1$ for all signs.

For $i\notin I$ choose $g_i\in\mathcal S(\R^{d})$ with $\supp\widehat g_i\subseteq\{b_1=1\}$. Write $(\vec f,\vec g)$ for the tuple with entries $f_{i,R}$ on $H_I$, $f_i$ on $L_I$, and $g_i$ elsewhere. The signs $e_{k_i}$ in \eqref{eq:randomhighfunctions} and \eqref{eq:gridsymbol} cancel. Changing variables $u_i=R\xi_i-k_i$ for $i\in I$ gives $T_{\tau_R}(\vec f,\vec g)=R^{{d}H}U_R\prod_{\substack{1\leq i\leq m\\i\notin I}}g_i$, where
\begin{equation}\label{eq:gridout}
 U_R(x)\coloneqq R^{-S-q{d}}\check\vartheta(x/R)^q\sum_{l\in\mathcal L_R}\epsilon_l d_l e^{2\pi i l\cdot x/R},\quad\text{where}\quad d_l\coloneqq \#\{(k_i)_{i\in I}\in\Lambda_R^q:\sum_{i\in I} k_i=l\}.
\end{equation}
Since $\check\vartheta(0)=\int_{\R^{d}}\vartheta(\xi)\,\mathrm d\xi>0$, we can choose $c>0$ with $|\check\vartheta|\gtrsim1$ on $E=\{y\in\R^{d}:c\leq|y|\leq2c\}$. Here and in \eqref{eq:gridout}, $l$ ranges over all sums of $q$ elements of $\Lambda_R$. There are $R^{q{d}}$ tuples but at most $(qR)^{d}$ distinct sums. By Cauchy--Schwarz,
\[
 \sum_{l\in\mathcal L_R} d_l^2\geq\frac{(\sum_{l\in\mathcal L_R} d_l)^2}{\#\{l\in\mathcal L_R:d_l>0\}}
 \geq\frac{R^{2q{d}}}{(qR)^{d}}=q^{-{d}}R^{(2q-1){d}}.
\]
For a fixed sum $l$, prescribing $q-1$ lattice indices determines the last. Hence
\[
 d_l\leq R^{(q-1){d}}\quad\text{and}\quad\sum_{l\in\mathcal L_R}d_l^2\leq R^{(2q-1){d}}.
\]
At equality we sum the moments of order $p$ over disjoint annuli. Khintchine's inequality in \eqref{eq:gridout} and the substitution $x=Ry$ give
\begin{align}
 \E_\epsilon\int_{RE}|U_R(x)|^p\,\mathrm dx
 &\eqsim_p R^{{d}-p(S+q{d})}
 \Big(\sum_{l\in\mathcal L_R}d_l^2\Big)^{p/2}
 \int_E|\check\vartheta(y)|^{qp}\,\mathrm dy\notag\\
 &\gtrsim R^{{d}-p(S+q{d})+p(2q-1){d}/2}
 =R^{{d}-p(S+{d}/2)}.\label{eq:lowermoment}
\end{align}
Below the threshold we need a level set at a single scale. On $RE$, the same count gives $\E_\epsilon|U_R(x)|^2\gtrsim R^{-2S-{d}}$ uniformly in $x$. Choose $c_2>0$ independent of $R$ and $x\in RE$ such that $c_2^2 R^{-2S-{d}}\leq\frac12\E_\epsilon|U_R(x)|^2$. Khintchine gives $\E_\epsilon|U_R(x)|^4\lesssim(\E_\epsilon|U_R(x)|^2)^2$. The Paley--Zygmund inequality applied to $|U_R(x)|^2$ yields
\begin{equation}\label{eq:jointprob}
 \mathbb P_\epsilon\big(|U_R(x)|>c_2R^{-S-{d}/2}\big)
 \geq\frac{(\E_\epsilon|U_R(x)|^2)^2}{4\E_\epsilon|U_R(x)|^4}\geq c_3>0.
\end{equation}
For the indices outside $I$, choose a nonnegative Schwartz function $h_0$ bounded below on $|x|\leq2c$ by a positive constant, as in the proof of \Lemref{thm:fixedcritical}, with $\mathbf e_1+R^{-1}\supp\widehat h_0\subseteq\{b_1=1\}$ for every $R\geq4$.

\proofcase{1}{$S<{d}J_I$}
\hypertarget{case.gridone}{}%
For $i\notin I$ take $g_i(x)=R^{-{d}/p_i}e^{2\pi i\mathbf e_1\cdot x}h_0(x/R)$. All Fourier supports lie in a fixed compact subset of $\R^{d}\setminus\{0\}$. By \eqref{eq:highenvelope} and \eqref{eq:synthesis}, the Hardy norms of the tests are uniformly bounded at finite exponents, using $\norm{g_i}_{p_i}=\norm{h_0}_{p_i}$. At infinite exponents $\norm{g_i}_\infty=\norm{h_0}_\infty$. On $RE$ we have $\prod_{\substack{1\leq i\leq m\\i\notin I}}|g_i|\gtrsim R^{-{d}v}$. Integrating \eqref{eq:jointprob} over this set gives signs for which
\begin{align*}
 \big|\{x\in RE:|T_{\tau_R}(\vec f,\vec g)(x)|>c_4 R^{{d}H-{d}v-S-{d}/2}\}\big|&\gtrsim R^{d},\\
 \text{and}\quad \norm{T_{\tau_R}(\vec f,\vec g)}_{L^{p,\infty}}&\gtrsim R^{{d}H-{d}v-S-{d}/2+{d}/p} =R^{{d}J_I-S}\to\infty.
\end{align*}
The derivative estimate following \eqref{eq:gridsymbol} gives $\norm{\tau_R}_\infty+\sup_{j\in\Z}\norm{\tau_R(2^j\cdot)\psi}_{L^r_{\vec s}}\lesssim1$. Dividing each test by its uniformly bounded Hardy norm preserves divergence. Hence \Lemref{lem:fixedsymbol} gives the weak-type counterexample with $Y=L^{p,\infty}$.
\proofcase{2}{$S={d}J_I$ and $u_L>1/2$}
\hypertarget{case.gridtwo}{}%
At $S={d}J_I$, the required ratio is $N^{u_L}/\sqrt N\to\infty$. Keep the functions in $L_I$ fixed and set $R_a=4^a$ for $1\leq a\leq N$. By \eqref{eq:lowermoment}, fix grid signs $(\epsilon_{a,l})_l$ for each $R_a$ such that
\[
 \int_{R_a E}|U_{R_a}(x)|^p\,\mathrm dx\gtrsim R_a^{{d}-p(S+{d}/2)}.
\]
Take independent signs $\gamma_{i,a}$ and set
\begin{equation}\label{eq:highstack}
 F_{i,N}\coloneqq N^{-1/p_i}\sum_{a=1}^N\gamma_{i,a} f_{i,R_a},\qquad i\in H_I.
\end{equation}
For $i\notin I$ set
\begin{equation}\label{eq:inactive}
 g_{i,N}(x)\coloneqq \begin{cases}
 N^{-1/p_i}e^{2\pi i \mathbf e_1\cdot x}\sum_{a=1}^N R_a^{-{d}/p_i}h_0(x/R_a),&p_i<\infty,\\
 e^{2\pi i \mathbf e_1\cdot x}h_0(x/R_N),&p_i=\infty.
 \end{cases}
\end{equation}
For finite $p_i$ let $b={d}/p_i$ and $M>b$. By \eqref{eq:highenvelope} and Schwartz decay, \eqref{eq:highstack} and \eqref{eq:inactive} are bounded in modulus by a constant times
\[
 N^{-1/p_i}\sum_{a=1}^N R_a^{-b}(1+|x|/R_a)^{-M}
 \lesssim N^{-1/p_i}
 \begin{cases}
 R_1^{-b},& |x|<R_1,\\
 R_l^{-b},& R_l\leq |x|<R_{l+1},\quad 1\leq l<N,\\
 R_N^{-b}(|x|/R_N)^{-M},& |x|\geq R_N.
 \end{cases}
\]
On $R_l\leq |x|<R_{l+1}$, use
\[
 R_l^{-M}\sum_{a=1}^lR_a^{M-b}+\sum_{a=l+1}^NR_a^{-b}\lesssim R_l^{-b}.
\]
For $G=F_{i,N}$ or $g_{i,N}$ in the corresponding finite-exponent case, integration over these regions gives, since $bp_i={d}$ and $Mp_i>{d}$,
\[
 \|G\|_{p_i}^{p_i}
 \lesssim \frac1N\left(1+\sum_{l=1}^{N-1} R_l^{-bp_i}R_{l+1}^{d}+
 \int_{\{|y|\geq1\}}|y|^{-Mp_i}\,\mathrm dy\right)\lesssim1.
\]
The bound is uniform in the signs. The common compact Fourier supports away from zero and \eqref{eq:synthesis} give the Hardy bounds. For $p_i=\infty$, $\norm{g_{i,N}}_\infty=\norm{h_0}_\infty$.

For $i\notin I$ and $p_i<\infty$ all terms in \eqref{eq:inactive} have the same phase. Keeping the $a$th term gives $|g_{i,N}|\gtrsim (NR_a^{d})^{-1/p_i}$ on $R_aE$. The lower bound $|g_{i,N}|\gtrsim(NR_a^{d})^{-1/p_i}$ holds also for $p_i=\infty$, since $|x|/R_N\leq2c$ there.

Let $V_\delta=\sum_{a=1}^N\delta_a\tau_{R_a}$ with Rademacher signs independent of one another and of the $\gamma_{i,a}$. Since $S>0$, $\norm{V_\delta}_\infty\lesssim\sum_{a=1}^N4^{-aS}\lesssim1$. By the derivative bound for \eqref{eq:gridsymbol} and \eqref{eq:detgrid} with $k_a=2a$,
\begin{equation}\label{eq:momentupper}
 \sup_{j\in\Z}\norm{V_\delta(2^j\cdot)\psi}_{L^r_{\vec s}}
 \lesssim\left(\sum_{a=1}^N|\delta_a|^2\right)^{1/2}=\sqrt N.
\end{equation}
For all $a$ use the same tuple $\vec f$ with entries $f_i$ on $L_I$, $F_{i,N}$ on $H_I$, and $g_{i,N}$ on $\{1,\ldots,m\}\setminus I$. The grid signs are fixed. To retain the term with common scale $R_a$ even for $p<1$, use, for $z,w\in\mathbb C$ and $p>0$,
\[
 \E_\pm |z\pm w|^p
 =\tfrac12\big(|z+w|^p+|z-w|^p\big)\geq\tfrac12|w|^p.
\]
First average in $\delta_a$, keeping the term containing $\tau_{R_a}$. In that term average successively in $\gamma_{i,a}$ for $i\in H_I$. At each step hold the other signs fixed. By multilinearity, averaging in $\gamma_{i,a}$ retains $N^{-1/p_i} f_{i,R_a}$ at a cost of at most a factor two. By \eqref{eq:gridout},
\[
 \E_{\delta,\gamma}|T_{V_\delta}(\vec f)(x)|^p
 \geq 2^{-1-|H_I|}N^{-p\sum_{i\in H_I}1/p_i}
 R_a^{p{d}H}|U_{R_a}(x)|^p\prod_{\substack{1\leq i\leq m\\i\notin I}}|g_{i,N}(x)|^p.
\]
On $R_aE$, $\prod_{i\notin I}|g_{i,N}(x)|^p\gtrsim N^{-pv}R_a^{-p{d}v}$. Summing over the disjoint annuli and using the fixed grid signs $\epsilon_{a,l}$, we obtain
\begin{align}
 \E_{\delta,\gamma}\norm{T_{V_\delta}(\vec f)}_p^p
 &\geq\sum_{a=1}^N\int_{R_aE}\E_{\delta,\gamma}|T_{V_\delta}(\vec f)(x)|^p\,\mathrm dx\notag\\
 &\gtrsim N^{-p(v+\sum_{i\in H_I}1/p_i)}
 \sum_{a=1}^N R_a^{p({d}H-{d}v)}\int_{R_aE}|U_{R_a}(x)|^p\,\mathrm dx\notag\\
 &\gtrsim N^{-p(v+\sum_{i\in H_I}1/p_i)}
 \sum_{a=1}^N R_a^{{d}-p(S+{d}/2-{d}H+{d}v)}\notag\\
 &=N^{1-p(v+\sum_{i\in H_I}1/p_i)}=N^{p u_L}.\label{eq:mixedmoment}
\end{align}
At $S={d}J_I$, we have $H-v+1/p=J_I+1/2$, hence ${d}-p(S+{d}/2-{d}H+{d}v)=0$. Moreover, $1-p(v+\sum_{i\in H_I}1/p_i)=pu_L$ and $u_L>1/2$.

After summing in $a$, \eqref{eq:mixedmoment} gives one realization of $(\delta,\gamma)$ for which $\norm{T_{V_\delta}(\vec f)}_p\gtrsim N^{u_L}$. Normalize the multiplier using \eqref{eq:momentupper} and write $g_{i,N}=f_i/\norm{f_i}_{H^{p_i}}$ for the normalized tests in this realization. Then
\[
 \sup_{j\in\Z}\left\|\frac{V_\delta(2^j\cdot)\psi}{C\sqrt N}\right\|_{L^r_{\vec s}}\leq1\quad\text{and}\quad
 \norm{T_{V_\delta/(C\sqrt N)}(\vec g_N)}_p
 \gtrsim N^{u_L-1/2}\longrightarrow\infty.
\]

The symbols and joint Fourier supports remain in one compact annulus. Hence \eqref{eq:failprop} with $Y=L^p$ follows from \Lemref{lem:fixedsymbol}.
\end{proof}
\subsection[Proof of Lemma~\ref*{prop:chirp}]{\texorpdfstring{Proof of \Lemref{prop:chirp}}{Proof of Lemma~\ref*{prop:chirp}}}
\begin{proof}[Proof of \Lemref{prop:chirp}]
Take $I=\{1,\ldots,q\}$ after a permutation and set ${D_q}=(q-1){d}$. Choose a subsequence $b_l/R_l$ of the continued fraction convergents of a fixed irrational $\alpha$ with $R_1\geq2$ and $R_{l+1}\geq4R_l$. Then $\gcd(b_l,R_l)=1$ and $|\alpha R_l-b_l|\leq R_l^{-1}$. For $y=(y_1,\ldots,y_{q-1})\in(\R^{d})^{q-1}=\R^{D_q}$ set
\begin{equation}\label{eq:chirpform}
 y_q\coloneqq-\sum_{i=1}^{q-1}y_i,\quad Q(y)\coloneqq\sum_{i=1}^q |y_i|^2=y^\mathsf{T} A y,
 \quad\text{and}\quad A\coloneqq(I_{q-1}+\boldsymbol{1}\boldsymbol{1}^\mathsf{T})\otimes I_{d}.
\end{equation}
Here $\boldsymbol1=(1,\ldots,1)^{\mathsf T}\in\R^{q-1}$. The matrix $I_{q-1}+\boldsymbol1\boldsymbol1^{\mathsf T}$ acts by $q$ on $\operatorname{span}\{\boldsymbol1\}$ and by $1$ on its orthogonal complement. Thus $\det A=q^{d}$.
For every $W\in C_c^\infty(\R^{D_q})$ and $R=R_l$,
\begin{equation}\label{eq:chirpgauss}
 \sup_{t\in\R^{D_q}}\left|\sum_{y\in\Z^{D_q}} W(y/R)e(-\alpha Q(y)+y\cdot t)\right|\lesssim R^{{D_q}/2}.
\end{equation}
The constant depends only on $q,{d}$, a fixed compact support and finitely many derivative bounds for $W$. Write $b=b_l$, $\delta=\alpha-b/R$, and $G=(\Z/R\Z)^{D_q}$. Fourier inversion on $G$ gives
\[
 e(-bQ(y)/R)=\sum_{v\in G}c_v e(v\cdot y/R)\quad\text{and}\quad
 c_v=R^{-{D_q}}\sum_{u\in G}e\big((-bQ(u)-v\cdot u)/R\big).
\]
Pairing $u+h$ with $u$ in the squared modulus and using $\gcd(b,R)=1$, we obtain by orthogonality
\begin{align*}
 |R^{D_q} c_v|^2
 &=\sum_{h\in G}e\big((-bQ(h)-v\cdot h)/R\big)\sum_{u\in G}e(-2b\,u^\mathsf{T}Ah/R)\\*
 &=R^{D_q}\sum_{h\in K_R}e\big((-bQ(h)-v\cdot h)/R\big)
 \leq R^{D_q}\#K_R,\quad K_R\coloneqq\{h\in G:2Ah\equiv0\pmod R\}.
\end{align*}
Multiplication by the adjugate of $2A$ gives $\det(2A)h\equiv0\pmod R$ for $h\in K_R$. Since $\det(2A)=2^{D_q} q^{d}$, the latter congruence has $\gcd(2^{D_q} q^{d},R)$ solutions per coordinate. Hence
\[
 \#K_R\leq\gcd(2^{D_q} q^{d},R)^{D_q}\leq(2^{D_q} q^{d})^{D_q}
 \quad\text{and}\quad |c_v|\lesssim_{q,{d}}R^{-{D_q}/2}.
\]
Since $|\delta|R^2\leq1$, the functions $W_R(z)\coloneqq W(z)e(-\delta R^2Q(z))$ have fixed compact support and uniformly bounded derivatives. Poisson summation gives
\[
 \sum_{y\in\Z^{D_q}}W(y/R)e(-\alpha Q(y)+y\cdot t)
 =R^{D_q}\sum_{v\in G}c_v\sum_{k\in\Z^{D_q}}\widehat W_R(Rk-Rt-v).
\]
For each $u\in\Z^{D_q}$, the equation $Rk-v=u$ determines $v\equiv-u\pmod R$ in $\{0,\ldots,R-1\}^{D_q}$ and $k=(u+v)/R$. Thus for $M>{D_q}$ the absolute value is bounded by
\[
 R^{D_q}\max_{v\in G}|c_v|\sum_{u\in\Z^{D_q}}|\widehat W_R(u-Rt)|
 \lesssim R^{{D_q}/2}\sum_{u\in\Z^{D_q}}(1+|u-Rt|)^{-M}\lesssim R^{{D_q}/2},
\]
uniformly in $Rt$ modulo $\Z^{D_q}$. This proves \eqref{eq:chirpgauss}.

To apply \eqref{eq:chirpgauss}, fix a nonzero $0\leq W\in C_c^\infty((1,2)^{D_q})$. By convergence of Riemann sums, after discarding finitely many convergents we have for all $R=R_l$,
\begin{equation}\label{eq:chirpmass}
 0<\tfrac12\int_{\R^{D_q}} W(y)\,\mathrm dy\leq R^{-{D_q}}\sum_{y\in\Z^{D_q}}W(y/R)\leq 2\int_{\R^{D_q}} W(y)\,\mathrm dy.
\end{equation}
With the cutoff $\theta$ from \Subsecref{sec:individualconcentration}, define
\begin{align}
 \tau_R(\vec\xi)&\coloneqq R^{-{D_q}}\prod_{i=1}^m\theta(\xi_i)
 \sum_{y\in\Z^{D_q}}W(y/R)e\left(-\alpha Q(y)-\sum_{i=1}^q y_i\cdot\xi_i\right),\label{eq:chirpsymbol}\\
 \text{and}\qquad V_N&\coloneqq \sum_{l=1}^N\tau_{R_l}.\notag
\end{align}
Since $y_q=-\sum_{i<q}y_i$, we have $-\sum_{i=1}^q y_i\cdot\xi_i=\sum_{i<q}y_i\cdot(\xi_q-\xi_i)$. Take $t_i=\xi_q-\xi_i$ in \eqref{eq:chirpgauss}. Each derivative falling on the exponential contributes $R$ times a linear form in $y/R$, also for $i=q$. Absorb these forms into $W$. The cutoffs restrict $j$ to a fixed finite set and the localized symbols to $\supp\psi$. For $2<v<\infty$ the product rule gives
\begin{align}
 \left\|\prod_{i=1}^m\partial_{\xi_i}^{\nu_i}\tau_R\right\|_\infty
 &\lesssim_{\vec\nu} R^{-{D_q}}R^{\sum_{i=1}^q|\nu_i|}R^{{D_q}/2}
 =R^{-{D_q}/2+\sum_{i=1}^q|\nu_i|},\label{eq:chirpderivative}\\
 \text{and}\quad\left\|\prod_{i=1}^m\partial_i^{\nu_i} [\tau_{R_l}(2^j\cdot)\psi]\right\|_v
 &\lesssim_{\vec\nu,v} R_l^{-{D_q}/2+\sum_{i=1}^q|\nu_i|}.\label{eq:chirpblock}
\end{align}
In particular, \eqref{eq:chirpderivative} gives $\norm{V_N}_\infty\lesssim\sum_{l=1}^N R_l^{-{D_q}/2}\lesssim1$. Since $\sum_{i\in I}s_i={D_q}/2$ by \eqref{eq:chirpface} and the integers $\lfloor\log_2 R_l\rfloor$ are distinct, we apply \eqref{eq:detgrid} with unit coefficients using \eqref{eq:chirpblock} at $v=r$. Hence
\begin{equation}\label{eq:chirpnorm}
 \sup_{j\in\Z}\norm{V_N(2^j\cdot)\psi}_{L^r_{\vec s}}\lesssim\sqrt N.
\end{equation}

\par
Take $\phi_{\mathrm{card}}$ and $b_0\in\Z^{d}$ from \Subsecref{sec:individualconcentration}. For $L\in\mathbb N$ with $L\geq8qR_N$, define $C_L\coloneqq[-L,L]^{d}\cap\Z^{d}$. We prescribe the same lattice values for every $R_l$ with $l\leq N$ by setting
\begin{equation}\label{eq:chirptests}
 f_{i,L}(x)\coloneqq e(b_0\cdot x)\sum_{k\in C_L}u_{i,L}(k)\phi_{\mathrm{card}}(x-k)
 \quad\text{and}\quad u_{i,L}(k)\coloneqq
 \begin{cases}
 e(\alpha|k|^2),&k\in C_L,\ i\leq q,\\
 1,&k\in C_L,\ i>q,\\
 0,&k\in\Z^{d}\setminus C_L.
 \end{cases}
\end{equation}
The Fourier supports lie in $b_0+[-1,1]^{d}$, where $\theta=1$. Since $b_0\in\Z^{d}$ and $\phi_{\mathrm{card}}(k)=\boldsymbol1_{\{0\}}(k)$ for $k\in\Z^{d}$, we have $f_{i,L}(k)=u_{i,L}(k)$ on the entire lattice. We claim that
\begin{equation}\label{eq:chirptestnorm}
 \norm{f_{i,L}}_\infty+\norm{\nabla f_{i,L}}_\infty\lesssim1
 \quad\text{and}\quad \norm{f_{i,L}}_{H^{p_i}}\lesssim L^{{d}/p_i}.
\end{equation}
\par
To prove \eqref{eq:chirptestnorm}, since $|u_{i,L}(k)|\leq1$, periodization gives
\[
 |f_{i,L}(x)|+|\nabla f_{i,L}(x)|\lesssim_{b_0}\sum_{k\in\Z^{d}}\big(|\phi_{\mathrm{card}}(x-k)|+|\nabla\phi_{\mathrm{card}}(x-k)|\big)\lesssim1.
\]

For $|x|_\infty>2L$ and $k\in C_L$, $|x-k|_\infty\geq |x|_\infty/2$. Schwartz decay and $\#C_L=(2L+1)^{d}$ give $|f_{i,L}(x)|\lesssim_M L^{d}(1+|x|)^{-M}$. For $p_i<\infty$ choose $M>{d}+{d}/p_i$. By \eqref{eq:synthesis} on the fixed annulus containing $b_0+[-1,1]^{d}$ and splitting at $|x|_\infty=2L$, we obtain
\begin{align*}
 \norm{f_{i,L}}_{H^{p_i}}^{p_i}&\lesssim\norm{f_{i,L}}_{p_i}^{p_i}
 \lesssim L^{d}+L^{{d}p_i}\int_{\{x\in\R^{d}:\,|x|_\infty>2L\}}(1+|x|)^{-Mp_i}\,\mathrm dx\\*
 &\lesssim L^{d}+L^{{d}-(M-{d})p_i}\lesssim L^{d}.
\end{align*}
For $p_i=\infty$, the uniform bound for $\norm{f_{i,L}}_\infty$ proves \eqref{eq:chirptestnorm} with $L^{{d}/p_i}=1$.

Since $\theta=1$ on each Fourier support, Fourier inversion in \eqref{eq:chirpsymbol} gives
\begin{equation}\label{eq:chirpoperator}
 T_{V_N}(\vec f_L)(x)  =\sum_{l=1}^N R_l^{-{D_q}}\sum_{y\in\Z^{D_q}}W(y/R_l)e(-\alpha Q(y)) \cdot\prod_{i=1}^q f_{i,L}(x-y_i)\prod_{i=q+1}^m f_{i,L}(x).
\end{equation}
Fix $k\in C_{\lfloor L/2\rfloor}$. For $W(y/R_l)\ne0$,
\[
 \max_{1\leq i\leq q}|y_i|_\infty\leq2(q-1)R_l\leq L/4
 \quad\Longrightarrow\quad k-y_i\in C_L.
\]
By \eqref{eq:chirpform},
\[
 \sum_{i=1}^q|k-y_i|^2=q|k|^2-2k\cdot\sum_{i=1}^q y_i+Q(y)=q|k|^2+Q(y).
\]
Using \eqref{eq:chirpmass} in \eqref{eq:chirpoperator}, we obtain
\begin{align*}
 T_{V_N}(\vec f_L)(k)
 &=\sum_{l=1}^N R_l^{-{D_q}}\sum_{y\in\Z^{D_q}} W(y/R_l)
   e\left(\alpha\sum_{i=1}^q|k-y_i|^2-\alpha Q(y)\right)\\
 &=e(q\alpha|k|^2)\sum_{l=1}^N R_l^{-{D_q}}\sum_{y\in\Z^{D_q}}W(y/R_l).
\end{align*}
In particular, $|T_{V_N}(\vec f_L)(k)|\geq cN$ at each such $k$.
By the product rule and \eqref{eq:chirptestnorm}, the gradient of each translated product in \eqref{eq:chirpoperator} is uniformly bounded. Since $W\geq0$, \eqref{eq:chirpmass} gives
\[
 \norm{\nabla T_{V_N}(\vec f_L)}_\infty\lesssim\sum_{l=1}^N R_l^{-{D_q}}\sum_{y\in\Z^{D_q}}W(y/R_l)\leq CN.
\]
Choose $0<\delta_0<\min\{1/4,c/(2C)\}$ independently of $L,N$. By the mean value inequality,
\begin{align*}
 |T_{V_N}(\vec f_L)(x)|&>cN/2\quad(x\in B(k,\delta_0),\ k\in C_{\lfloor L/2\rfloor}),\\
 \text{and}\quad\left|\bigcup_{k\in C_{\lfloor L/2\rfloor}}B(k,\delta_0)\right|
 &=|B(0,\delta_0)|(2\lfloor L/2\rfloor+1)^{d}\eqsim L^{d}.
\end{align*}
The balls are pairwise disjoint. Using the level $cN/2$ in the weak norm and \eqref{eq:chirptestnorm}, we obtain
\begin{equation}\label{eq:chirplower}
 \norm{T_{V_N}(\vec f_L)}_{L^{p,\infty}}\gtrsim N(\# C_{\lfloor L/2\rfloor})^{1/p}\gtrsim N L^{{d}/p}\quad\text{and}\quad \frac{\norm{T_{V_N}(\vec f_L)}_{L^{p,\infty}}}
 {\prod_{i=1}^m\norm{f_{i,L}}_{H^{p_i}}}\gtrsim N L^{{d}/p-\sum_{i=1}^m {d}/p_i}=N.
\end{equation}
Here $1/\infty=0$. Since $f_{i,L}(0)=1$, we may set
\[
 L_N\coloneqq8qR_N,\qquad h_{i,N}\coloneqq\frac{f_{i,L_N}}{\norm{f_{i,L_N}}_{H^{p_i}}},\qquad
 \text{and}\qquad \widetilde V_N\coloneqq N^{-1/2}V_N.
\]
By \eqref{eq:chirpderivative}, \eqref{eq:chirpnorm}, and \eqref{eq:chirplower},
\[
 \norm{\widetilde V_N}_\infty+\sup_{j\in\Z}\norm{\widetilde V_N(2^j\cdot)\psi}_{L^r_{\vec s}}\lesssim1
 \quad\text{and}\quad \norm{T_{\widetilde V_N}(\vec h_N)}_{L^{p,\infty}}\gtrsim_{\vec p}\sqrt N.
\]
Both $\supp\widetilde V_N$ and the joint Fourier support of $\vec h_N$ lie in $(\supp\theta)^m$, a fixed compact set away from zero. For the given orders and exponents, \Lemref{lem:fixedsymbol} with $X=L^r_{\vec s}$ and $Y=L^{p,\infty}$ yields a single $\sigma\in C^\infty\cap C_0$ with the stated properties.
\end{proof}

\section[Proof of Proposition \ref*{prop:isotropic}]{\texorpdfstring{Proof of \Propref{prop:isotropic}}{Proof of Proposition \ref*{prop:isotropic}}}\label{sec:isotropic}
For part~\textup{(i)} we use the common phase in \Lemref{prop:chirp} and the dilations in \Lemref{lem:fixedsymbol}. The grids in \Lemref{thm:necessary} give parts~\textup{(ii)} and~\textup{(iii)}, with a partial adjoint for $p'<2$ in part~\textup{(ii)}.

\begin{proof}[Proof of \Propref{prop:isotropic}]\label{proof:lorentz}
Write $S_0=(m-1){d}/2$, $u=m{d}/S$, and $J^S=(I-\Delta_{\vec\xi})^{S/2}$ on $\R^{m{d}}$. Choose $1<v_-<u<v_+<\infty$ with $1/u=(1-\lambda)/v_-+\lambda/v_+$. For $h=J^S[V(2^j\cdot)\psi]$, we claim that
\[
 \norm{V(2^j\cdot)\psi}_{L^{u,1}_S}
 =\norm h_{L^{u,1}}\lesssim_{u,v_-,v_+}\norm h_{v_-}^{1-\lambda}\norm h_{v_+}^{\lambda}.
\]
\par
The Lorentz interpolation inequality follows by integrating $t^{1/u}\min\{t^{-1/v_-}\norm h_{v_-},t^{-1/v_+}\norm h_{v_+}\}$ against $\mathrm dt/t$ on $(0,\infty)$, splitting where the two bounds for $h^*(t)$ agree. The two integrals are finite since $v_-<u<v_+$, and their sum is bounded by $C\norm h_{v_-}^{1-\lambda}\norm h_{v_+}^{\lambda}$.

In Cases~1 and~2 we have $u>2$ and choose $2<v_-<u<v_+$.

\proofcase{1}{$0<S\leq S_0$}
In \eqref{eq:chirpsymbol} take $q=m$, so $D_q=(m-1)d=2S_0$. Fix $\alpha$, $(R_l)$, $W$, and $\theta$ independently of $S$ and $\vec p$. For $F_{l,j}=\tau_{R_l}(2^j\cdot)\psi$ and $v=v_\pm$, \eqref{eq:chirpblock} gives
\[
 \norm{\partial^\nu(R_l^{S_0-S}F_{l,j})}_v\lesssim_{\nu,v}R_l^{|\nu|-S}.
\]
The one-index version of \eqref{eq:detgrid} on $\R^{m{d}}$, with order $S$ and coefficients $R_l^{S-S_0}$, bounds $J^S[V_N(2^j\cdot)\psi]$ in $L^{v_\pm}$. Lorentz interpolation and $R_{l+1}\geq4R_l$ then give
\[
 \sup_{j\in\Z}\norm{V_N(2^j\cdot)\psi}_{L^{u,1}_S}
 \lesssim_S\left(\sum_{l=1}^N R_l^{2(S-S_0)}\right)^{1/2}
 \lesssim_S\begin{cases}1,&S<S_0,\\ \sqrt N,&S=S_0.\end{cases}
\]
By \eqref{eq:chirpderivative}, $\sup_N\norm{V_N}_\infty\lesssim\sum_l R_l^{-S_0}<\infty$. A fixed annulus $c\leq|\vec\xi|\leq C$ contains both $\supp V_N$ and the joint Fourier support of the tests \eqref{eq:chirptests} with $L\geq8mR_N$. Fix $2^D>4C/c$ with $D\in\mathbb N$ and take
\[
 N_k\coloneqq2^{4k},\qquad J_k\coloneqq kD,\qquad\text{and}\qquad
 \sigma(\vec\xi)\coloneqq\sum_{k=1}^\infty 2^{-k}N_k^{-1/2}V_{N_k}(2^{-J_k}\vec\xi).
\]
As in \eqref{eq:fixedassembly}, the sum is locally finite. Each dyadic cutoff meets at most one summand and each summand meets $O(1)$ cutoffs. The uniform bound on $V_N$ gives $\sigma\in C^\infty\cap C_0$. For each tuple in part~\textup{(i)}, take $g_{i,k}(x)=2^{J_k{d}/p_i}h_{i,N_k}(2^{J_k}x)$ with $\vec h_{N_k}$ from \Lemref{prop:chirp}. Then $\norm{g_{i,k}}_{p_i}=1$ and only the $k$th summand contributes. By \eqref{eq:chirplower} and the scaling in \eqref{eq:fixedtestend},
\begin{align*}
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^{u,1}_S}
 &\lesssim_S\sum_{k=1}^\infty 2^{-k}N_k^{-1/2}\sqrt{N_k}<\infty,\\
 \text{and}\quad\norm{T_\sigma(\vec g_k)}_{L^{p,\infty}}
 &\gtrsim_{\vec p} 2^{-k}N_k^{-1/2}N_k=2^k\qquad(k\geq1).
\end{align*}
The same $\sigma$ therefore works for all $0<S\leq S_0$ and all Banach tuples in part~\textup{(i)}.

\proofdirection{The grids for parts \textup{(ii)} and \textup{(iii)}}
In \eqref{eq:gridsymbol} take $I=\{1,\ldots,m\}$ and amplitude $R^{-S}$, where $0<S<m{d}$. Write $L_I=\{i:p_i\leq2\}$ and $J_I=J(\vec x)$. For each dyadic $R\geq4$ the product boxes are disjoint and lie in a fixed compact annulus. Thus only a bounded set of $j$ occurs. Each derivative on a cutoff costs at most $O(R)$, with at most one box contributing at each point. For all signs and $1<v<\infty$,
\begin{equation}\label{eq:outside_derivative}
 \sup_{j\in\Z}\norm{\partial^\nu[\tau_R(2^j\cdot)\psi]}_v
 \lesssim_{\nu,v}R^{|\nu|-S}\quad\text{and}\quad\norm{\tau_R}_\infty\lesssim R^{-S}.
\end{equation}

\proofcase{2}{$S_0<S\leq S_{\vec p}$}
For $p_0=p'$ we have $\sum_{i=0}^m1/p_i=1$. Since $S_{\vec p}>S_0$, exactly one $p_{i_0}<2$, and
\[
 S_{\vec p}=S_0+{d}(1/p_{i_0}-1/2)<m{d}/2.
\]
For $R_a=4^a$, the one-index version of \eqref{eq:detgrid} in dimension $m{d}$ at $v_\pm>2$ and Lorentz interpolation after differentiation give
\[
 \sup_{j\in\Z}\left\|\sum_{a=1}^N b_a\tau_{R_a}(2^j\cdot)\psi\right\|_{L^{u,1}_S}
 \lesssim_S\left(\sum_{a=1}^N|b_a|^2\right)^{1/2}.
\]
We use $\tau_R$ for $S<S_{\vec p}$ and $V_\delta/\sqrt N$ for $S=S_{\vec p}$, where $V_\delta=\sum_{a=1}^N\delta_a\tau_{R_a}$ and $\delta_a=\pm1$. Both families are uniformly bounded in $L^\infty$ by \eqref{eq:outside_derivative}.

If $i_0\geq1$, then $L_I=\{i_0\}$ and ${d}J_I=S_{\vec p}$. By \eqref{eq:jointprob} and \eqref{eq:mixedmoment}, signs and normalized tests can be chosen with
\begin{align*}
 \norm{T_{\tau_R}(\vec f)}_{p,\infty}&\gtrsim R^{S_{\vec p}-S} &&(S<S_{\vec p}),\\
 \text{and}\quad\norm{T_{V_\delta/\sqrt N}(\vec f)}_p&\gtrsim N^{1/p_{i_0}-1/2} &&(S=S_{\vec p}).
\end{align*}
The tests have joint Fourier support in a common compact annulus. Thus \Lemref{lem:fixedsymbol} gives \eqref{eq:lorcounter} with the target $Y$ specified for part~\textup{(ii)} of \Propref{prop:isotropic}.

If $i_0=0$, use the same construction at $(p',p_2,\ldots,p_m)$ with target exponent $p_1'$, since $1/p'+\sum_{i=2}^m1/p_i=1/p_1'$. Now $p'<2$ and $p_i>2$ for $i\geq1$. The first test $g$ is fixed in $\mathcal S$, and the lower bounds from \eqref{eq:jointprob} and \eqref{eq:mixedmoment} with $p_{i_0}=p'$ give
\[
 F\coloneqq T_\tau(g,f_2,\ldots,f_m)\quad\text{and}\quad
 \norm F_{p_1'}\gtrsim
 \begin{cases}R^{S_{\vec p}-S},&\tau=\tau_R,\ S<S_{\vec p},\\
 N^{1/p'-1/2},&\tau=V_\delta/\sqrt N,\ S=S_{\vec p}.\end{cases}
\]
For $\widetilde\tau=\tau\circ\mathsf S_1$ with $\mathsf S_1$ from \eqref{eq:adjointmap}, the chain rule and invertibility of $\mathsf S_1$ preserve \eqref{eq:outside_derivative} for each grid. The same Lorentz bound follows. By duality choose $h\in\mathcal S$ with $\norm h_{p_1}\leq1$ and $|\int_{\R^{d}}Fh\,\mathrm dx|\geq\norm F_{p_1'}/2$. Multiplying $\widehat h$ by a fixed smooth compactly supported cutoff equal to one on the common compact set containing $-\supp\widehat F$ preserves the pairing and gives $\norm h_{p_1}\lesssim1$. For $U=T_{\widetilde\tau}(h,f_2,\ldots,f_m)$, the bilinear pairing and \eqref{eq:weakequiv} give
\begin{align*}
 \tfrac12\norm F_{p_1'}
 &\leq\left|\int_{\R^{d}}gU\,\mathrm dx\right|
 \leq\int_0^\infty\int_{\{|g|>t\}}|U(x)|\,\mathrm dx\,\mathrm dt\\
 &\leq p'\norm U_{p,\infty}\int_0^\infty|\{|g|>t\}|^{1/p'}\,\mathrm dt
 =\norm U_{p,\infty}\norm g_{L^{p',1}}.
\end{align*}
The last factor is fixed. The Fourier supports of $f_2,\ldots,f_m$ stay away from zero. Thus the joint Fourier supports remain in a compact annulus. Applying \Lemref{lem:fixedsymbol} to $\widetilde\tau$ proves weak-type failure in both cases.

\proofcase{3}{$m{d}/2\leq S\leq {d}J(\vec x)$}
Since $1<u=m{d}/S\leq2$, we now take
\[
 v_-\coloneqq(1+u)/2,\qquad v_+\coloneqq 2u,\qquad\text{and}\qquad
 \lambda\coloneqq 2(u-1)/(3u-1).
\]
Then $1<v_-<u<v_+<\infty$ and $1/u=(1-\lambda)/v_-+\lambda/v_+$. For $G_{R,j}\coloneqq\tau_R(2^j\cdot)\psi$, an integer $M>S/2$, and $v\in\{v_-,v_+\}$, \eqref{eq:scaled} in dimension $m{d}$ and \eqref{eq:outside_derivative} give
\[
 \norm{J^S G_{R,j}}_v
 \lesssim R^S\sum_{\substack{\nu\in\N^{m{d}}\\|\nu|\leq2M}}
 R^{-|\nu|}\norm{\partial^\nu G_{R,j}}_v\lesssim1.
\]
Lorentz interpolation of the $L^{v_-}$ and $L^{v_+}$ bounds for $J^S G_{R,j}$ gives
\begin{equation}\label{eq:outside_lorentz}
 \sup_{j\in\Z}\norm{G_{R,j}}_{L^{u,1}_S}
 =\sup_{j\in\Z}\norm{J^S G_{R,j}}_{L^{u,1}}\lesssim_S1.
\end{equation}

Let $H_I=\{i:p_i>2\}$, $L_I=I\setminus H_I$, and $H=\sum_{i\in H_I}(1/2-1/p_i)$. Take $\vec f_R$ from \Lemref{thm:necessary}, with $f_{i,R}$ from \eqref{eq:randomhighfunctions} on $H_I$ and fixed $f_i$ on $L_I$. By \eqref{eq:highenvelope} and \eqref{eq:gridout}, the test norms are uniformly bounded and $T_{\tau_R}(\vec f_R)=R^{{d}H}U_R$. Let $E=\{y\in\R^{d}:c\leq|y|\leq2c\}$ be as in \eqref{eq:lowermoment}.

\proofdirection{Strict inequality}
Integrating \eqref{eq:jointprob} on $RE$ gives
\[
 \E_\epsilon\big|\{x\in RE:|T_{\tau_R}(\vec f_R)(x)|>c_2R^{{d}H-S-{d}/2}\}\big|
 \geq c_3 |E|R^{d}.
\]
Choose signs attaining at least this measure. Since $H+1/p=J(\vec x)+1/2$,
\[
 \norm{T_{\tau_R}(\vec f_R)}_{p,\infty}
 \gtrsim R^{{d}H-S-{d}/2+{d}/p}=R^{{d}J(\vec x)-S}\longrightarrow\infty
 \qquad(S<{d}J(\vec x)).
\]

\proofdirection{Equality}
Let $S={d}J(\vec x)$ and write $u_L=\sum_{i\in L_I}1/p_i$ and $b=\sum_{i\in H_I}1/p_i$. Since $1<p_i<\infty$,
\[
 D_I\coloneqq\sum_{i=1}^m(1/p_i-1/2)_+=S/{d}-(m-1)/2\geq1/2.
\]
Each summand is less than $1/2$. Thus $|L_I|\geq2$ and $u_L=|L_I|/2+D_I\geq3/2$.

Fix $N$ and set $R_a=4^a$ for $1\leq a\leq N$. By \eqref{eq:lowermoment} fix the grid signs $\epsilon_{a,l}$ at each scale so that
\[
 \int_{R_aE}|U_{R_a}(x)|^p\,\mathrm dx\gtrsim R_a^{{d}-p(S+{d}/2)}.
\]
On one probability space take mutually independent Rademacher signs $\delta_a$ and $\gamma_{i,a}$ $(i\in H_I)$. Use the same tuple $\vec F_N$ on all $R_aE$, with
\[
 V_\delta\coloneqq\sum_{a=1}^N\delta_a\tau_{R_a}
 \quad\text{and}\quad
 F_{i,N}\coloneqq
 \begin{cases}
 f_i,& i\in L_I,\\
 N^{-1/p_i}\sum_{a=1}^N\gamma_{i,a}f_{i,R_a},&i\in H_I .
 \end{cases}
\]
For $i\in H_I$, integration as in \eqref{eq:highstack} gives $\norm{F_{i,N}}_{p_i}^{p_i}\lesssim N^{-1}(2+4^{d}(N-1))$ for all signs. If $H_I=\varnothing$, then $b=0$ and all tests are fixed.

For $x\in R_aE$, average first in $\delta_a$ and then in $\gamma_{i,a}$ for each $i\in H_I$. As in \eqref{eq:mixedmoment}, each use of $\E_\pm|z\pm w|^p\geq|w|^p/2$ retains the term at scale $R_a$. Thus
\[
 \E_{\delta,\gamma}|T_{V_\delta}(\vec F_N)(x)|^p
 \geq 2^{-1-|H_I|} N^{-pb}R_a^{p{d}H}|U_{R_a}(x)|^p .
\]
The annuli $R_aE$ are disjoint. Since $S+{d}/2-{d}H={d}/p$ and $u_L+b=1/p$,
\begin{align*}
 \E_{\delta,\gamma}\norm{T_{V_\delta}(\vec F_N)}_p^p
 &\gtrsim N^{-pb}\sum_{a=1}^N R_a^{p{d}H}\int_{R_aE}|U_{R_a}(x)|^p\,\mathrm dx\\
 &\gtrsim N^{-pb}\sum_{a=1}^N R_a^{{d}-p(S+{d}/2-{d}H)}
 =N^{1-pb}=N^{p u_L}.
\end{align*}
Now fix one pair $(\delta,\gamma)$ attaining at least this expectation for the full sum. For $v\in\{v_-,v_+\}$,
\[
 \sup_{j\in\Z}\norm{J^S[V_\delta(2^j\cdot)\psi]}_v
 \leq\sum_{a=1}^N\sup_{j\in\Z}\norm{J^S G_{R_a,j}}_v\lesssim_S N.
\]
Interpolating as in \eqref{eq:outside_lorentz} and setting $W_N=V_\delta/N$, we obtain
\begin{align*}
 \norm{W_N}_\infty+\sup_{j\in\Z}\norm{W_N(2^j\cdot)\psi}_{L^{u,1}_S}
 &\lesssim_S N^{-1}\sum_{a=1}^N4^{-aS}+1\lesssim_S1,\\*
 \text{and}\quad \norm{T_{W_N}(\vec F_N)}_p
 &\gtrsim N^{-1}(N^{p u_L})^{1/p}=N^{u_L-1}\longrightarrow\infty .
\end{align*}

\proofdirection{A fixed symbol in each case}
To prove \eqref{eq:lorcounter} with $Y$ as in \eqref{eq:lorentzoutside}, we construct a fixed symbol from $(\tau_R,\vec f_R)$ for $S<{d}J(\vec x)$ and from $(W_N,\vec F_N)$ for $S={d}J(\vec x)$. The symbol supports and the joint Fourier supports of the tests lie in a common annulus $c\leq|\vec\xi|\leq C$. Normalize the tests and select a subsequence $(B_k,\vec f_k)$ with $\norm{T_{B_k}(\vec f_k)}_Y\geq2^{2k}$. Choose $D\in\mathbb N$ with $2^D>4C/c$. By \Lemref{lem:fixedsymbol},
\[
 \sigma(\vec\xi)=\sum_{k\geq1}2^{-k}B_k(2^{-kD}\vec\xi)\in C^\infty\cap C_0
 \quad\text{and}\quad
 \sum_{j\in\Z}\norm{\sigma(2^j\cdot)\psi}_{L^{u,1}_S}\lesssim_S\sum_{k\geq1}2^{-k}.
\]
Each localization meets at most one block, and each block meets at most $1+\lceil\log_2(4C/c)\rceil$ localizations. The dilated tests $g_{i,k}(x)=2^{kD{d}/p_i}f_{i,k}(2^{kD}x)$ select precisely $B_k$ and preserve the $L^{p_i}$ norms. Hence \eqref{eq:fixedtestend} gives $\norm{T_\sigma(\vec g_k)}_Y=2^{-k}\norm{T_{B_k}(\vec f_k)}_Y\geq2^k$. At equality the moment bound proves strong-type failure only.
\label{endproof:isotropic}
\end{proof}

\section[Proof of Proposition \ref*{prop:critical}]{\texorpdfstring{Proof of \Propref{prop:critical}}{Proof of Proposition \ref*{prop:critical}}}\label{sec:critical}

\Lemref{lem:criticalupper110} bounds the best constants by sequence norms on $a_1=\cdots=a_m$. \Lemref{lem:criticallower110} gives the reverse bounds on a fixed Schwartz test. Together they prove \Propref{prop:critical}, with sequence exponent $v_2$ for \Thmref{thm:sobolevgrowth}, $v_q$ for the Besov estimate, and $v_2$ for the square function in \Thmref{thm:jointbesov}.

Fix $p=2/m$, $2m/(m-1)<r<\infty$, and $\vec s^{\,0}\in\mathcal F_{m,{d},r}$. Thus
\[
 {d}/r<s_i^0<{d}/2\quad(1\leq i\leq m)\quad\text{and}\quad \sum_{i=1}^m s_i^0=(m-1){d}/2.
\]
Use $C(\mathcal N)$ from \eqref{eq:bestconstant} and $k(\va)=\max_i a_i$ in \eqref{eq:commonweightnorms}. For $0<q\leq\infty$ and $w_k>0$, define the sequence exponent $v_q$ and the two norms by
\[
 \frac1{v_q}\coloneqq\left(\frac1p-\frac1q\right)_+,\quad
 H_q(w)\coloneqq\norm{(w_k^{-1})_{k\in\N}}_{\ell^{v_q}},\quad\text{and}\quad
 E(\varepsilon)\coloneqq\norm{(2^{-\varepsilon k})_{k\in\N}}_{\ell^{v_2}}.
\]
\begin{lemma}\label{lem:criticalupper110}
For $X=L^r$ or $L^{r,\infty}$, $0<q\leq\infty$, and any positive sequence $w$,
\begin{equation}\label{eq:criticalupper110}
 C(\mathcal B_{X,q,w})\lesssim H_q(w)\quad\text{and}\quad C(\mathcal T_{X,q,w})\lesssim H_{\max\{q,2\}}(w).
\end{equation}
If $s_i=s_i^0+\varepsilon/m$ with $0<\varepsilon\leq1/2$, then
\begin{equation}\label{eq:criticalupperSob110}
 C(L^r_{\vec s})\leq C(L^{r,\infty}_{\vec s})\lesssim E(\varepsilon).
\end{equation}
The constants are uniform in $w$ and $\varepsilon$ and for $\vec s^{\,0}$ in compact subsets of $\mathcal F_{m,{d},r}$.
\end{lemma}

To prove \Lemref{lem:criticalupper110}, we treat the Sobolev, Besov, and square-function norms together in \Lemref{lem:criticalcentral} and \Lemref{lem:criticalnoncentral}. Use $X=L^{r,\infty}$ and the three choices below, assuming $H_q(w)<\infty$ in each weighted row. These restrictions are only for the upper estimates.
Let $\sigma_j=\sigma(2^j\cdot)\psi$ and $U_{j,\va}=\Delta_{\va}\sigma_j$ as in \eqref{eq:U}. With $s_i=s_i^0+\varepsilon/m$, take
\begin{equation}\label{eq:criticalnormchoices}
 \begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
 A_j & \varepsilon & q & w_{\va}\\ \hline
 \norm{\sigma_j}_{L^{r,\infty}_{\vec s}} & 0<\varepsilon\leq 1/2 & 2 & 1\\[2pt]
 \mathcal B_{X,q,w}(\sigma_j) & 0 & 0<q\leq\infty & w_{k(\va)}\\[2pt]
 \mathcal T_{X,q,w}(\sigma_j) & 0 & 2\leq q\leq\infty & w_{k(\va)}
 \end{array}
\end{equation}
Let $\rho\coloneqq\sup_{\va\in\N^m}w_{\va}^{-1}$. In the first row $\rho=1$. In the other rows $\rho=(\inf_k w_k)^{-1}\leq H_q(w)$.
Write $h(\va)=\max_i a_i-\min_i a_i$ and set
\[
 \eta=\min_{1\leq i\leq m}\left\{s_i^0/{d}-1/r,\ 1/2-s_i^0/{d}\right\},\qquad b={d}\eta/4>0,\quad\text{and}\quad 1/v=(1/p-1/q)_+.
\]
The factor $b$ stays positive on compact subsets of the face. For the sum over resolutions in \eqref{eq:noncentralfinal}, define
\begin{equation}\label{eq:criticalK}
 d_{\va}\coloneqq2^{-b h(\va)-\varepsilon\sum_{i=1}^m a_i/m}
 \quad\text{and}\quad K\coloneqq\norm{(d_{\va}/w_{\va})_{\va\in\N^m}}_{\ell^v}.
\end{equation}

To separate the terms in \Lemref{lem:criticalcentral} and \Lemref{lem:criticalnoncentral}, fix finite $\mathcal J\subseteq\Z$, $\mathcal A\subseteq\N^m$, and $\mathcal U\subseteq(\Z^{d})^m$ in \Lemref{lem:annularreconstruction}. For a nonempty high-frequency set $I_0$ in \eqref{eq:mask}, decompose each low-frequency factor as
\begin{equation}\label{eq:critmasks}
L(\xi_i)=L(\xi_i)\chi_0(2^{a_i}\xi_i)+
 \sum_{t_i=0}^{a_i}L(\xi_i)(1-\chi_0(2^{a_i}\xi_i))\lambda(2^{t_i}\xi_i),
\end{equation}
where $\chi_0\in C_c^\infty(B(0,8))$ equals one on $B(0,4)$ and $\lambda\in C_c^\infty(\{1/2<|\xi|<2\})$ satisfies $\sum_{t\in\Z}\lambda(2^t\xi)=1$ for $\xi\ne0$. We call the first term in \eqref{eq:critmasks} central. We regard the high-frequency factors as noncentral and assign them $t_i=0$.

Indeed, $\supp L\subseteq B(0,1/2)$ excludes $t_i<0$, and a nonzero annular term requires $4\cdot2^{-a_i}\leq|\xi_i|\leq2^{1-t_i}$, hence $t_i\leq a_i-1$. Let $Z\subseteq I_0^c$ be the set of central coordinates and $I=\{1,\ldots,m\}\setminus Z$.

For the central estimate \eqref{eq:centralfinal}, suppose $Z\ne\varnothing$ and sum the annular factors in each coordinate of $I\setminus I_0$ using \eqref{eq:critmasks}. Denote by $W_j^{\rm cen}$ the term in \eqref{eq:W} with $L$ in \eqref{eq:P} replaced by $L\chi_0(2^{a_i}\cdot)$ on $Z$ and $L(1-\chi_0(2^{a_i}\cdot))$ on $I\setminus I_0$. Since $I_0\subseteq I\subsetneq\{1,\ldots,m\}$, the strict gap \eqref{eq:propergap} applies to the loss $\mathcal R_{r,I}$ defined in \eqref{eq:restrictedRF}.

\begin{lemma}\label{lem:critdecay}
For $c_0={d}\eta/(m-1)$, every nonempty proper subset $I\subsetneq\{1,\ldots,m\}$, and every $\va\in\N^m$,
\begin{equation}\label{eq:critproper}
 \mathcal R_{r,I}(\va)\prod_{i=1}^m 2^{-(s_i^0-{d}/r)a_i}\leq 2^{-c_0\sum_{i=1}^m a_i}.
\end{equation}
The rate $c_0$ stays positive on compact subsets of $\mathcal F_{m,{d},r}$.
\end{lemma}

\begin{lemma}\label{lem:criticalcentral}
For $Z\ne\varnothing$ and every row of \eqref{eq:criticalnormchoices}, with $\rho=\sup_{\va}w_{\va}^{-1}$,
\begin{equation}\label{eq:centralfinal}
 \norm{\sum_{\substack{\vec a\in\mathcal A\\\vec u\in\mathcal U}}\sum_{j\in\mathcal J}W_j^{\rm cen}(\vec f)}_p\lesssim \rho(\sup_{j\in\Z} A_j)\prod_{i=1}^m\norm{f_i}_2.
\end{equation}
Estimate \eqref{eq:centralfinal} is uniform in $\varepsilon$, $\mathcal J$, $\mathcal A$, and $\mathcal U$.
\end{lemma}

For the noncentral estimate \eqref{eq:noncentralfinal}, suppose $Z=\varnothing$ and retain $\vec t\in\mathcal T_0\coloneqq\{\vec t\in\N^m:t_i=0\ (i\in I_0)\}$. For $t_i\leq a_i$, let
\[
 F_i(\xi)\coloneqq\begin{cases}
 M_i(\xi),& i\in I_0,\\
 L(\xi)(1-\chi_0(2^{a_i}\xi))\lambda(2^{t_i}\xi),&i\notin I_0,
 \end{cases}
 \quad\text{and}\quad
 \Lambda_i\coloneqq\{k\in\Z^{d}:I_{a_i,k}\cap\supp F_i\ne\varnothing\}.
\]
Here $I_{a,k}=2^{-a}(k+[-2,2]^{d})$. Let $\mathcal A(\vec t)$ consist of $\va\in\mathcal A$ with $t_i\leq a_i$ and $F_i\not\equiv0$ for every $i$. Since $\supp F_i\subseteq\{|\xi|\leq3\cdot 2^{-t_i}\}$, we have $|\Lambda_i|\lesssim2^{{d}(a_i-t_i)}$.

For a noncentral factor take $\eta_i\in C_c^\infty(\R^{d}\setminus\{0\})$ equal to one on $\supp M_i$ if $i\in I_0$ and on $\supp\lambda$ otherwise. Set
\begin{equation}\label{eq:frequencycutoff}
 \widehat f_{i,j,t_i}(\xi)\coloneqq\eta_i(2^{t_i-j}\xi)\widehat f_i(\xi).
\end{equation}
The cutoff equals one on $2^j\supp F_i$. Its independence of $\va$ permits a common choice of Fourier masses in the proof of \eqref{eq:noncentralfinal}.
Let $P^{\va,\vec t}_{i,j,k}$ denote \eqref{eq:P} with $F_i$ in place of $M_i$. The corresponding term of \eqref{eq:W} is
\begin{equation}\label{eq:localizedoperator}
 W_{j,\vec a,\vec t,\vec u}\coloneqq\sum_{\vec k\in\prod_{i=1}^m\Lambda_i}c_{j,\vec k}^{\vec a,\vec u}\prod_{i=1}^m P^{\vec a,\vec t}_{i,j,k_i}f_{i,j,t_i}.
\end{equation}
For the coefficient energies in \eqref{eq:noncentralfinal}, \Lemref{lem:critderivatives} controls the derivatives of $U_{j,\va}=\Delta_{\va}\sigma_j$ after normalization by the coordinate scales $2^{a_i}$. For an integer $M\geq1$, let
\begin{equation}\label{eq:critG}
 G_{j,\vec a}^2\coloneqq\sum_{\substack{\vec\nu\in(\N^{d})^m\\|\nu_i|\leq2M,\ 1\leq i\leq m}}\left|2^{\sum_{i=1}^m(s_i-|\nu_i|)a_i}\prod_{i=1}^m\partial_i^{\nu_i}U_{j,\vec a}\right|^2.
\end{equation}
For fixed $\vec t$ and $C>3+4\sqrt {d}$, all coefficient rectangles satisfy
\[
 Q_{\va,\vk}=\prod_{i=1}^m I_{a_i,k_i}\subseteq D_{\vec t}=\prod_{i=1}^m B(0,C2^{-t_i})
 \qquad\left(\vk\in\prod_{i=1}^m\Lambda_i\right).
\]
Indeed, $I_{a_i,k_i}$ meets $\supp F_i\subseteq\{|\xi_i|\leq3\cdot2^{-t_i}\}$ and has diameter $4\sqrt {d}\,2^{-a_i}\leq4\sqrt {d}\,2^{-t_i}$.

\begin{lemma}\label{lem:critderivatives}
Let $M$ be a positive integer, $2<r_0<r<\infty$, and $\vec s^{\,0}\in\mathcal F_{m,{d},r}$. Let $G_{j,\vec a}$ be given by \eqref{eq:critG} with $s_i\in[s_i^0,s_i^0+1/(2m)]$. On $D_{\vec 0}=\prod_{i=1}^m B(0,C)$,
\begin{equation}\label{eq:critsquareG}
 \left\|\left(\sum_{\vec a\in\mathcal A}G_{j,\vec a}^2\right)^{1/2}\right\|_{L^{r_0}(D_{\vec 0})}
 \lesssim \norm{\sigma(2^j\cdot)\psi}_{L^{r,\infty}_{\vec s}}.
\end{equation}
For arbitrary positive weights $w_{\va}$ and $2\leq q\leq\infty$,
\begin{equation}\label{eq:critweightedG}
 \big\|\norm{(w_{\va}G_{j,\va})_{\va\in\mathcal A}}_{\ell^q}\big\|_{L^{r_0}(D_{\vec0})}
 \lesssim\big\|\norm{(w_{\va}2^{\sum_{i=1}^m s_i a_i}U_{j,\va})_{\va\in\mathcal A}}_{\ell^q}\big\|_{L^{r,\infty}}.
\end{equation}
For an individual projection $U_{j,\va}$,
\begin{equation}\label{eq:critblockG}
 \norm{G_{j,\vec a}}_{L^{r_0}(D_{\vec0})}\lesssim 2^{\sum_{i=1}^m s_i a_i}\norm{U_{j,\vec a}}_{L^{r,\infty}}.
\end{equation}
The inequalities are uniform in $j$, the finite resolution sets $\mathcal A\subsetneq\N^m$, and the indicated orders.
\end{lemma}

\begin{lemma}\label{lem:criticalnoncentral}
Let $b={d}\eta/4$ as in \eqref{eq:criticalK}. For each row of \eqref{eq:criticalnormchoices} and every integer $M\geq1$,
\begin{equation}\label{eq:noncentralfinal}
 \left(\sum_{\vec a\in\mathcal A(\vec t)}\norm{W_{j,\vec a,\vec t,\vec u}}_p^p\right)^{1/p}
 \lesssim_M K A_j 2^{-b\sum_{i=1}^m t_i}\prod_{i=1}^m\big((1+|u_i|)^{-2M}\norm{f_{i,j,t_i}}_2\big).
\end{equation}
Estimate \eqref{eq:noncentralfinal} is uniform in $j$, $\vec t$, $\vec u$, $\varepsilon$, and $\mathcal A(\vec t)$. The rate $b$ is uniformly positive on compact subsets of \eqref{eq:face}.
\end{lemma}

\begin{lemma}\label{lem:criticallower110}
Let $0<q\leq\infty$. If $D^{-1}\leq w_{k+1}/w_k\leq D$ for every $k\geq0$ and some $D\geq1$, then
\begin{equation}\label{eq:criticallower110}
 C(\mathcal B_{L^r,q,w})\gtrsim H_q(w)\quad\text{and}\quad C(\mathcal T_{L^r,q,w})\gtrsim H_{\max\{q,2\}}(w).
\end{equation}
If the corresponding sequence norm is infinite, then there exists $\sigma\in C^\infty\cap C_0$ such that
\[
 \sum_{j\in\Z}\mathcal N(\sigma(2^j\cdot)\psi)<\infty
 \quad\text{and}\quad \norm{T_\sigma}_{(L^2)^m\to L^p}=\infty,
\]
where $\mathcal N$ denotes the corresponding strong norm in \eqref{eq:commonweightnorms}. For $s_i=s_i^0+\varepsilon/m$, $0<\varepsilon\leq1/2$,
\begin{equation}\label{eq:criticallowerSob110}
 C(L^r_{\vec s})\gtrsim E(\varepsilon).
\end{equation}
Each finite lower bound can be realized, up to constants, by smooth symbols supported in $\{1/2<|\vec\xi|<2\}$, using the same normalized Schwartz function in all $m$ positions. The constants are uniform for $\vec s^{\,0}$ in compact subsets of the face and $0<\varepsilon\leq1/2$. The weighted lower bounds may depend on $D$.
\end{lemma}

\subsection[Proof of Proposition~\ref*{prop:critical}]{\texorpdfstring{Proof of \Propref{prop:critical}}{Proof of Proposition~\ref*{prop:critical}}}
\Lemref{lem:criticalupper110} and \Lemref{lem:criticallower110} give the matching bounds for the best constants in \Propref{prop:critical}.
\begin{proof}[Proof of \Propref{prop:critical}]
Assume the ratio condition and take $X=L^r$ or $L^{r,\infty}$. By \Lemref{lem:criticalupper110}, \Lemref{lem:criticallower110}, and $L^r\hookrightarrow L^{r,\infty}$,
\begin{align*}
 H_q(w)&\lesssim C(\mathcal B_{L^r,q,w})\leq C(\mathcal B_{X,q,w})\lesssim H_q(w),\\
 \text{and}\quad H_{\max\{q,2\}}(w)&\lesssim C(\mathcal T_{L^r,q,w})\leq C(\mathcal T_{X,q,w})\lesssim H_{\max\{q,2\}}(w).
\end{align*}
Since $v_{\max\{q,2\}}=\min\{v_q,2/(m-1)\}$, this proves \eqref{eq:weightedconstants}. Only the lower bounds use the ratio hypothesis. In the divergent cases the symbol in \Lemref{lem:criticallower110} also has summable weak symbol norms.

For $s_i=s_i^0+\varepsilon/m$, \eqref{eq:criticalupperSob110} and \eqref{eq:criticallowerSob110} yield
\[
 E(\varepsilon)\lesssim C(L^r_{\vec s})\leq C(L^{r,\infty}_{\vec s})\lesssim E(\varepsilon).
\]
The fixed test and the uniformity on compact subsets follow from \Lemref{lem:criticalupper110} and \Lemref{lem:criticallower110}.
\label{endproof:critical}
\end{proof}

\subsection[Proofs of Lemmas~\ref*{lem:criticalupper110}--\ref*{lem:criticalnoncentral}]{\texorpdfstring{Proofs of \hyperref[lem:criticalupper110]{Lemmas~\ref*{lem:criticalupper110}}--\hyperref[lem:criticalnoncentral]{\ref*{lem:criticalnoncentral}}}{Proofs of Lemmas~\ref*{lem:criticalupper110}--\ref*{lem:criticalnoncentral}}}\label{sec:criticalassembly}
\Lemref{lem:critdecay} and \Lemref{lem:criticalcentral} control central terms. \Lemref{lem:critderivatives} and \Lemref{lem:criticalnoncentral} give the summable noncentral bounds.
\begin{proof}[Proof of \Lemref{lem:criticalupper110}]
For the upper and lower bounds we first establish the following sequence identity.
\begin{equation}\label{eq:seqexact}
 \sup_{0<\#\supp b<\infty}\frac{\norm{(b_l)_{l\geq0}}_{\ell^p}}{\norm{(w_lb_l)_{l\geq0}}_{\ell^q}}=\norm{(w_l^{-1})_{l\geq0}}_{\ell^{v_q}}.
\end{equation}
Here $b$ ranges over nonzero finitely supported sequences. For $q\leq p$, $\norm b_{\ell^p}\leq\norm{w^{-1}}_{\ell^\infty}\norm{wb}_{\ell^q}$, and singleton tests recover the supremum. For $p<q<\infty$, write $v=v_q$. To prove \eqref{eq:seqexact} on a nonempty finite set $F\supseteq\supp b$, H\"older's inequality with exponents $v/p$ and $q/p$, both greater than one even if $p<1$, gives
\[
 \sum_{l\in F}w_l^{-p}|w_lb_l|^p
 \leq\left(\sum_{l\in F}w_l^{-v}\right)^{p/v}
 \left(\sum_{l\in F}|w_lb_l|^q\right)^{p/q}.
\]
Equality holds for $b_l=w_l^{-v/p}\boldsymbol1_F(l)$ since $1-v/p=-v/q$. For $q=\infty$, $v_\infty=p$ and $|b_l|\leq w_l^{-1}\norm{wb}_{\ell^\infty}$. Taking $b=w^{-1}\boldsymbol1_F$ gives equality with denominator one. Exhaustion by finite sets proves \eqref{eq:seqexact}, including infinite values.

It suffices to take $X=L^{r,\infty}$. For $0<q<2$, pointwise inclusion $\ell^q\hookrightarrow\ell^2$ gives
\[
 \mathcal T_{X,2,w}(h)\leq\mathcal T_{X,q,w}(h)
 \quad\text{and hence}\quad
 C(\mathcal T_{X,q,w})\leq C(\mathcal T_{X,2,w}).
\]
We therefore use $q=2$ in this case for $\mathcal T$ alone. For each weighted row below assume its $H_q(w)$ is finite, since otherwise the upper bound is automatic.
By \eqref{eq:derivative} at $\vec\beta=0$ in the first row of \eqref{eq:criticalnormchoices} and by retaining a single term in the others,
\begin{equation}\label{eq:critblockcontrol}
2^{\sum_i s_i a_i}\norm{U_{j,\va}}_{L^{r,\infty}}\lesssim w_{\va}^{-1}A_j\leq\rho A_j .
\end{equation}
On $a_1=\cdots=a_m=k$, the quotient is $w_k^{-1}$ or $2^{-\varepsilon k}$. Thus $K\geq\rho$ and the diagonal gives the lower bounds in
\begin{align}
 K&\eqsim H_q(w)\quad\text{if }\varepsilon=0,\label{eq:critlogsum}\\
 \text{and}\quad K&\eqsim E(\varepsilon)\quad\text{if }0<\varepsilon\leq1/2.\label{eq:critgrowthsum}
\end{align}
At fixed maximum or minimum and fixed $h=h(\va)$, there are at most $m(1+h)^{m-1}$ choices of $\va$. For $\varepsilon=0$ and $v<\infty$, group by the maximum to obtain
\[
 H_q(w)^v\leq K^v=\sum_{k=0}^\infty w_k^{-v}\sum_{\substack{\va\in\N^m\\k(\va)=k}}2^{-bv h(\va)}\leq H_q(w)^v\sum_{h=0}^\infty m(1+h)^{m-1}2^{-bvh}\lesssim H_q(w)^v.
\]
For $v=\infty$, $K=H_q(w)$. If $\varepsilon>0$, then $w_{\va}=1$ and $v=v_2$. Grouping by the minimum gives
\[
 K^v=\sum_{k=0}^\infty2^{-v\varepsilon k}\sum_{\substack{\vec l\in\N^m\\\min_i l_i=0}}2^{-bv\max_i l_i-v\varepsilon\sum_i l_i/m}\eqsim\sum_{k=0}^\infty2^{-v\varepsilon k}.
\]
The inner sum lies between one and $\sum_{h\geq0}m(1+h)^{m-1}2^{-bvh}$. In the weighted rows, scaling $w$ by $\lambda>0$ multiplies $A_j$ by $\lambda$ and both $\rho$ and $K$ by $\lambda^{-1}$.
For fixed $t_i$, bounded overlap of the annuli $|\xi|\eqsim 2^{j-t_i}$ and Plancherel yield
\begin{equation}\label{eq:critfunctionsquare}
\sum_{j\in\Z}\norm{f_{i,j,t_i}}_2^2=\int_{\R^{d}}|\widehat f_i(\xi)|^2\sum_{j\in\Z}|\eta_i(2^{t_i-j}\xi)|^2\,\mathrm d\xi\lesssim\norm{f_i}_2^2.
\end{equation}
Let $A=\sup_{j\in\Z} A_j<\infty$ in \eqref{eq:criticalnormchoices}. Since $s_i\geq s_i^0>{d}/r$ and \eqref{eq:critblockcontrol} gives $A_*\lesssim\rho A\leq KA$, \Lemref{lem:annularreconstruction} applies. For $Z\ne\varnothing$, \Lemref{lem:criticalcentral} gives the required bound since $\rho\leq K$. For $Z=\varnothing$, the functions in \eqref{eq:frequencycutoff} are independent of $\va$. By $mp=2$ and \eqref{eq:critfunctionsquare},
\[
 \sum_{j\in\mathcal J}\prod_{i=1}^m\norm{f_{i,j,t_i}}_2^p\leq\prod_{i=1}^m\left(\sum_{j\in\mathcal J}\norm{f_{i,j,t_i}}_2^2\right)^{1/m}\lesssim\prod_{i=1}^m\norm{f_i}_2^p.
\]
Choose $M$ with $(2M-Q)p>{d}$, where $Q$ is as in \Lemref{lem:assembly}. Since $2Mp>{d}$, subadditivity and \eqref{eq:noncentralfinal} yield
\begin{align*}
 \left\|\sum_{\substack{j\in\mathcal J,\,\vu\in\mathcal U\\\vec t\in\mathcal T_0,\,\va\in\mathcal A(\vec t)}}W_{j,\va,\vec t,\vu}\right\|_p^p
 &\leq\sum_{\substack{j\in\mathcal J,\,\vu\in\mathcal U\\\vec t\in\mathcal T_0,\,\va\in\mathcal A(\vec t)}}\norm{W_{j,\va,\vec t,\vu}}_p^p\\
 &\lesssim(KA)^p\prod_{i=1}^m\norm{f_i}_2^p\sum_{\vec t\in\mathcal T_0,\,\vu\in\mathcal U}2^{-bp\sum_i t_i}\prod_{i=1}^m(1+|u_i|)^{-2Mp}\\
 &\lesssim(KA)^p\prod_{i=1}^m\norm{f_i}_2^p.
\end{align*}
Summation over the finitely many $I_0$ and $Z$ preserves the bound with factor $K$, since $\rho\leq K$. For finite $\mathcal A$, only finitely many $\vec t$ occur. Let $\mathcal A$ and $\mathcal U$ exhaust their index sets. By \Lemref{lem:annularreconstruction} and Fatou's lemma,
\[
 \norm{T_{\sum_{j\in\mathcal J}\sigma\psi(2^{-j}\cdot)}(\vec f)}_p\lesssim KA\prod_{i=1}^m\norm{f_i}_2.
\]
Finally take $\mathcal J=\{-N,\ldots,N\}$. Dominated convergence in \eqref{eq:operator} and Fatou's lemma give the same $K$-dependent operator bound for $T_\sigma$. Substituting \eqref{eq:critlogsum} and \eqref{eq:critgrowthsum} proves \eqref{eq:criticalupper110} and \eqref{eq:criticalupperSob110}.
\end{proof}

The strict gap \eqref{eq:propergap} gives \eqref{eq:critproper}, which is used in the central estimate \eqref{eq:centralfinal}.
\begin{proof}[Proof of \Lemref{lem:critdecay}]
Write $\alpha_i=s_i^0-{d}/r$. The loss factor in \eqref{eq:restrictedRF} is
\[
 \mathcal R_{r,I}(\va)=2^{{d}\int_0^\infty\gamma_{\#\{i\in I:a_i>t\}}\,\mathrm dt}\quad\text{and}\quad \gamma_q=((q-1)/2-q/r)_+\quad(0\leq q\leq m).
\]
For $J\subseteq\{1,\ldots,m\}$ set $g(\varnothing)=0$ and, when $J\ne\varnothing$,
\[
 g(J)\coloneqq\sum_{i\in J}\alpha_i-{d}\gamma_{|J|}=\min\left\{\sum_{i\in J}\alpha_i,\sum_{i\in J}s_i^0-\frac{(|J|-1){d}}{2}\right\}.
\]
For $\varnothing\ne J\subsetneq\{1,\ldots,m\}$, the two entries in the minimum are at least ${d}\eta|J|$ and ${d}\eta(m-|J|)$ by \eqref{eq:propergap}. Hence $g(J)\geq c_0|J|$ with $c_0={d}\eta/(m-1)$. For $J_x=\{i\in I:a_i>x\}$ the same bound holds even when $J_x=\varnothing$. Integrating in $x$ gives
\begin{align*}
 \sum_{i=1}^m\alpha_i a_i-\log_2\mathcal R_{r,I}(\va)
 &=\sum_{\substack{1\leq i\leq m\\i\notin I}}\alpha_i a_i+\int_0^\infty g(J_x)\,\mathrm dx\\
 &\geq c_0\left(\sum_{\substack{1\leq i\leq m\\i\notin I}}a_i+\int_0^\infty |J_x|\,\mathrm dx\right)
 =c_0\sum_{i=1}^m a_i .
\end{align*}
Here $\alpha_i\geq {d}\eta\geq c_0$, and $\eta$ has a positive lower bound on compact subsets of $\mathcal F_{m,{d},r}$.
\end{proof}

\begin{proof}[Proof of \Lemref{lem:criticalcentral}]
Let $I_0\subseteq I\subsetneq\{1,\ldots,m\}$ and $Z=\{1,\ldots,m\}\setminus I$. For $i\in Z$, the ball $|\xi_i|\leq 8\cdot2^{-a_i}$ meets $O_{d}(1)$ cubes $I_{a_i,k_i}$. Fix a choice of $\vec k_Z=(k_i)_{i\in Z}$ and denote the corresponding sum by $W_{j,\vec k_Z}^{\rm cen}$.

For $i\in I\setminus I_0$ the factor $1-\chi_0(2^{a_i-j}\cdot)$ excludes $|\xi|<4\cdot2^{j-a_i}$. For every $i\in I$, the projection supports lie in $\{c2^{j-a_i}\leq|\xi|\leq C2^j\}$ with bounded overlap in $k_i$. Thus \eqref{eq:frequencyoverlap} holds for the active indices of the modified projections. For $i\in Z$, $|k_i|\leq8+2\sqrt {d}$. After $t=2^{a_i-j}\xi$, the additional cutoff is $\chi_0(t)$, supported in a fixed ball. The translated local cutoff has bounded derivatives on that ball, uniformly over the finitely many $k_i$. The kernel estimate in the proof of \Lemref{lem:assembly} therefore gives the maximal bound \eqref{eq:central} for the modified projections.

Let $D_{\va,\vu}=\sup_{j\in\mathcal J}\norm{c_{j,\cdot}^{\va,\vu}}_{\ell^{r,\infty}}$, and let $Q>{d}$ be the even integer in \Lemref{lem:assembly}. For $|I|\geq2$, apply \eqref{eq:level} to the restricted array and use \eqref{eq:pointwise} and \eqref{eq:degreeL2} as in the proof of that lemma. This gives
\begin{equation}\label{eq:criticalcentralestimate}
 \left\|\sum_{j\in\mathcal J} W_{j,\vec k_Z}^{\rm cen}(\vec f)\right\|_p
 \lesssim D_{\va,\vu}\mathcal R_{r,I}(\va)\prod_{i\in I}(1+a_i)^{1/2}\prod_{i\in Z}(1+|u_i|)^Q\prod_{i=1}^m\norm{f_i}_2.
\end{equation}
For $I=\{i_0\}$, $M_{i_0}=C$ and the other frequencies satisfy $|\xi_l|\leq\delta2^j$. Hence $\supp\widehat W_{j,\vec k_Z}^{\rm cen}\subseteq\{2^j/8\leq|\zeta|\leq4\cdot2^j\}$. By \eqref{eq:synthesis}, as in the singleton case of \Lemref{lem:assembly}, \eqref{eq:criticalcentralestimate} holds with $\mathcal R_{r,I}=1$. By \eqref{eq:critblockcontrol} and \eqref{eq:coeffbound},
\begin{align*}
 \sup_{j\in\Z}\norm{c_{j,\cdot}^{\va,\vu}}_{\ell^{r,\infty}}
 &\lesssim_M\left(\rho\sup_{j\in\Z} A_j\right)
 \prod_{i=1}^m2^{-(s_i-{d}/r)a_i}(1+|u_i|)^{-2M}\\
 &\lesssim_M\left(\rho\sup_{j\in\Z} A_j\right)
 \frac{2^{-c_0\sum_{i=1}^m a_i}}{\mathcal R_{r,I}(\va)}
 \prod_{i=1}^m(1+|u_i|)^{-2M}.
\end{align*}
The second line uses \eqref{eq:critproper}, since $I$ is proper and $s_i\geq s_i^0$. The denominator cancels the loss in \eqref{eq:criticalcentralestimate}. Absorbing $\prod_{i\in I}(1+a_i)^{1/2}$ into half of the exponential decay gives
\[
 \left\|\sum_{j\in\mathcal J} W_{j,\vec k_Z}^{\rm cen}(\vec f)\right\|_p
 \lesssim_M\left(\rho\sup_{j\in\Z} A_j\right)
 2^{-(c_0/2)\sum_{i=1}^m a_i}\prod_{i=1}^m\big((1+|u_i|)^{-2M+Q}\norm{f_i}_2\big).
\]
Choose $M$ with $(2M-Q)p>{d}$. Summing the $p$th powers over $\va\in\mathcal A$, $\vu\in\mathcal U$, and the bounded number of choices of $\vec k_Z$ proves \eqref{eq:centralfinal} uniformly in $\varepsilon$.
\end{proof}

The square function of normalized derivatives controls the coefficient energies and gives the noncentral bound.
\begin{proof}[Proof of \Lemref{lem:critderivatives}]
Fix $\vec\nu=(\nu_1,\ldots,\nu_m)\in(\N^{d})^m$ with $|\nu_i|\leq2M$ for every $i$. In the definition \eqref{eq:critG}, the normalized derivative in variable $\xi_i$ is $2^{(s_i-|\nu_i|)a_i}\partial_i^{\nu_i}$. To bound the resulting square function, let $Q_{i,a_i}$ be the Fourier multiplier operator with symbol
\[
 2^{(s_i-|\nu_i|)a_i}(2\pi i \zeta_i)^{\nu_i}\varphi_{a_i}(\zeta_i)(1+4\pi^2|\zeta_i|^2)^{-s_i/2}.
\]
For $a_i\geq1$, rescaling gives uniform derivative bounds with bounded overlap of the original supports. The $a_i=0$ multiplier is smooth in a fixed ball. Mikhlin's multiplier theorem gives uniform $L^b$ bounds, $1<b<\infty$, for all finite signed sums in $a_i$.

As in the signed-sum argument for \eqref{eq:productsynthesis}, the sublinear operator
\[
 \mathcal S_{\vec\nu} V=\left(\sum_{\va\in\mathcal A}\left|\prod_{i=1}^m Q_{i,a_i}V\right|^2\right)^{1/2}
\]
satisfies $\norm{\mathcal S_{\vec\nu} V}_b\lesssim\norm V_b$ for $2<b<\infty$, uniformly in $\mathcal A$ (enlarge to a finite rectangle). Interpolation at $2<b_-<r<b_+<\infty$ by~\Fullcite[Theorem~1.4.19]{CFA} gives $\norm{\mathcal S_{\vec\nu} V}_{r,\infty}\lesssim\norm V_{r,\infty}$. Take $V=\prod_{i=1}^m(I-\Delta_{\xi_i})^{s_i/2}\sigma_j$ and sum over $|\nu_i|\leq2M$ ($1\leq i\leq m$).
It remains to pass from weak $L^r$ to $L^{r_0}$ on $D_{\vec0}$. For $F=(\sum_{\va\in\mathcal A}G_{j,\va}^2)^{1/2}$, let $F^*$ denote its decreasing rearrangement. Then
\[
 \norm F_{L^{r_0}(D_{\vec0})}^{r_0}
 \leq\int_0^{|D_{\vec0}|} F^*(t)^{r_0}\,\mathrm dt \leq\norm F_{L^{r,\infty}}^{r_0}\int_0^{|D_{\vec0}|} t^{-r_0/r}\,\mathrm dt =\frac{|D_{\vec0}|^{1-r_0/r}}{1-r_0/r}\norm F_{L^{r,\infty}}^{r_0}.
\]
The weak $L^r$ bound for $\mathcal S_{\vec\nu}$, summed over $\vec\nu$, therefore gives \eqref{eq:critsquareG}.

For \eqref{eq:critweightedG} we use the enlarged cutoffs in the proof of \Lemref{lem:localizationtools}. The kernel of $2^{-a_i|\nu_i|}\partial_i^{\nu_i}\widetilde\Delta_{a_i}^{(i)}$ is bounded by $C_N 2^{{d}a_i}(1+2^{a_i}|x_i|)^{-N}$, $N>{d}$. For $h$ on $(\R^{d})^m$, $\M_i h$ denotes the Hardy--Littlewood maximal operator in the $i$th variable with the other variables fixed. Explicitly,
\[
 \M_i h(\vec\xi)=\sup_{t>0}\frac{1}{|B(\xi_i,t)|}\int_{B(\xi_i,t)}|h(\xi_1,\ldots,\xi_{i-1},y,\xi_{i+1},\ldots,\xi_m)|\,\mathrm dy.
\]
Therefore,
\[
 2^{\sum_{i=1}^m(s_i-|\nu_i|)a_i}\left|\prod_{i=1}^m\partial_i^{\nu_i}U_{j,\vec a}\right|
 \lesssim \M_1\cdots\M_m\big(2^{\sum_{i=1}^m s_i a_i}|U_{j,\vec a}|\big).
\]
The vector-valued maximal inequality~\Fullcite[(2.3)]{GP} gives the strong $L^b(\ell^q)$ estimate for $1<b<\infty$ and $2\leq q<\infty$. At $q=\infty$, use $\sup_{\va\in\mathcal A}\M_i h_{\va}\leq\M_i(\sup_{\va\in\mathcal A}|h_{\va}|)$. To interpolate, for a finite family $(h_{\va})_{\va\in\mathcal A}$ set $H=\norm{(h_{\va})_{\va\in\mathcal A}}_{\ell^q}$ and $a_{\va}=h_{\va}/H$ on $\{H>0\}$, with $a_{\va}=0$ elsewhere. The scalar sublinear operator $g\mapsto\norm{(\M_i(a_{\va}g))_{\va\in\mathcal A}}_{\ell^q}$ is bounded on $L^{b_-}$ and $L^{b_+}$ uniformly in the family since $\norm{(a_{\va})_{\va\in\mathcal A}}_{\ell^q}\leq1$. Applying the same Lorentz interpolation theorem at $g=H$ gives the required $L^{r,\infty}(\ell^q)$ estimate. Iterating the $L^{r,\infty}(\ell^q)$ estimate over $i=1,\ldots,m$ on $(w_{\va}2^{\sum_{i=1}^m s_i a_i}U_{j,\va})_{\va\in\mathcal A}$ and restricting to $D_{\vec0}$ proves \eqref{eq:critweightedG}. The one-block case gives \eqref{eq:critblockG}.
\end{proof}

\begin{proof}[Proof of \Lemref{lem:criticalnoncentral}]
\proofdirection{Fourier masses and the coefficient estimate}
Fix $j\in\Z$, $\vu\in(\Z^{d})^m$, and $\vec t\in\N^m$ with $t_i=0$ on $I_0$. For each $\va\in\mathcal A(\vec t)$, $t_i\leq a_i$. Recall that $\widehat f_{i,j,t_i}(\xi)=\eta_i(2^{t_i-j}\xi)\widehat f_i(\xi)$ and that
\[
 W_{j,\va,\vec t,\vu}=\sum_{\vk\in\prod_{i=1}^m\Lambda_i}c_{j,\vk}^{\va,\vu}\prod_{i=1}^mP^{\va,\vec t}_{i,j,k_i}f_{i,j,t_i},
\]
where $P^{\va,\vec t}_{i,j,k_i}$ has symbol $F_i(2^{-j}\xi)e_{u_i}(2^{a_i-j}\xi-k_i)$. We use the same Fourier masses for all $\va\in\mathcal A(\vec t)$.

Assume $\norm{f_{i,j,t_i}}_2>0$ for each $i$ (otherwise the sum is zero). Define the probability measures and common domain by
\[
 \mathrm d\mu_i(\xi_i)=\omega_i(\xi_i)\,\mathrm d\xi_i,\quad \omega_i(\xi_i)=\frac{2^{j{d}}|\widehat{f_{i,j,t_i}}(2^j\xi_i)|^2}{\norm{f_{i,j,t_i}}_2^2},\quad\text{and}\quad D_{\vec t}=\prod_{i=1}^m B(0,C2^{-t_i}).
\]
Plancherel gives $\mu_i(\R^{d})=1$. By \eqref{eq:frequencycutoff}, $\mu_i$ is independent of $\va$. For $I_{a,k}=2^{-a}(k+[-2,2]^{d})$ and $\vk\in\prod_i\Lambda_i$ we have $Q_{\va,\vk}=\prod_i I_{a_i,k_i}\subseteq D_{\vec t}$. Assign each $\vk$ to the least index minimizing $\mu_i(I_{a_i,k_i})$, and write $E_i$ for the resulting disjoint sets and $W^{(i)}$ for their contributions to $W_{j,\va,\vec t,\vu}$. Write $P_{l,k_l}=P^{\va,\vec t}_{l,j,k_l}$ and $g_l=f_{l,j,t_l}$. Plancherel and bounded overlap give
\[
 \norm{P_{i,k_i}g_i}_2^2\lesssim\mu_i(I_{a_i,k_i})\norm{g_i}_2^2\quad\text{and}\quad\sum_{k_l\in\Lambda_l}\norm{P_{l,k_l}g_l}_2^2\lesssim\norm{g_l}_2^2.
\]
Extending the coefficients on $E_i$ by zero, we retain the dependence on $k_i$ by the Cauchy--Schwarz step in \eqref{eq:pointwise} and the first inequality in \eqref{eq:degreeL2}. H\"older's inequality in $x$ and Plancherel then give
\begin{align*}
 \norm{W^{(i)}}_p^2&\lesssim\prod_{l\ne i}\norm{g_l}_2^2\sum_{\vk\in E_i}|c_{j,\vk}^{\va,\vu}|^2\norm{P_{i,k_i}g_i}_2^2\\
 &\lesssim\prod_{l=1}^m\norm{g_l}_2^2\sum_{\vk\in E_i}|c_{j,\vk}^{\va,\vu}|^2\mu_i(I_{a_i,k_i}).
\end{align*}
Since $p=2/m\leq1$, the finite sum over $i$ satisfies
\begin{align}
 \norm{W_{j,\va,\vec t,\vu}}_p&\leq m^{1/p-1/2}\left(\sum_{i=1}^m\norm{W^{(i)}}_p^2\right)^{1/2}\notag\\
 &\lesssim\prod_{i=1}^m\norm{f_{i,j,t_i}}_2\left(\sum_{\vk\in\prod_l\Lambda_l}|c_{j,\vk}^{\va,\vu}|^2\min_{1\leq i\leq m}\mu_i(I_{a_i,k_i})\right)^{1/2}.\label{eq:critenergy}
\end{align}
\proofdirection{Decay away from equal resolutions}
Set $\theta_i^0\coloneqq1-2s_i^0/{d}$. The critical identity $\sum_{i=1}^m s_i^0=(m-1){d}/2$ gives
\[
 \sum_{i=1}^m\theta_i^0=1\quad\text{and}\quad {d}-2s_i^0-{d}\theta_i^0=0\qquad(1\leq i\leq m).
\]
Recall $\eta=\min_i\{s_i^0/{d}-1/r,\,1/2-s_i^0/{d}\}>0$. Choose $r_0$ and the conjugate exponent of $r_0/2$ by
\[
 1/r_0\coloneqq1/r+\eta/2,\qquad 2<r_0<r,\quad\text{and}\quad \kappa=r_0/(r_0-2).
\]
We perturb the weights $\theta_i^0$ to retain both $\theta_i>0$ and $\kappa\theta_i<1$, while gaining decay in $\max_i a_i-\min_i a_i$. By \eqref{eq:face},
\[
 \theta_i^0\geq2\eta,\quad \frac1\kappa-\theta_i^0=2\left(\frac{s_i^0}{{d}}-\frac1{r_0}\right)\geq\eta,\quad\text{and}\quad \sum_{i=1}^m\theta_i^0=1.
\]
Choose the first maximizing and minimizing indices $i_+$ and $i_-$ of $a_i$. With $\mathbf e_i$ the coordinate vectors in $\R^m$, set
\[
 \vec\theta=\vec\theta^{\,0}+\frac\eta2(\mathbf e_{i_+}-\mathbf e_{i_-}).
\]
Let $\Theta$ be the set of all such vectors as $i_+,i_-$ range over $\{1,\ldots,m\}$, including $\vec\theta^{\,0}$ when $i_+=i_-$. This set is independent of $\va$ and has at most $m(m-1)+1$ elements. For every $\vec\theta\in\Theta$,
\[
 \theta_i\geq3\eta/2,\qquad 1/\kappa-\theta_i\geq\eta/2\quad(1\leq i\leq m),\qquad\text{and}\qquad\sum_{i=1}^m\theta_i=1.
\]
For the particular $\vec\theta$ selected by $\va$, we use $s_i=s_i^0+\varepsilon/m$ and ${d}\theta_i^0={d}-2s_i^0$ to obtain
\begin{align}
 \sum_{i=1}^m({d}-2s_i-{d}\theta_i)a_i
 &=-{d}\sum_{i=1}^m(\theta_i-\theta_i^0)a_i-\frac{2\varepsilon}{m}\sum_{i=1}^m a_i\notag\\
 &=-\frac{{d}\eta}2(\max_{1\leq i\leq m} a_i-\min_{1\leq i\leq m} a_i)-\frac{2\varepsilon}{m}\sum_{i=1}^m a_i.\label{eq:critimbalanceenergy}
\end{align}
The lower bounds for $\eta$ and $1/\kappa-\theta_i$ are uniform on compact subsets of $\mathcal F_{m,{d},r}$.

For $Q_{\vec a,\vec k}=\prod_{i=1}^m I_{a_i,k_i}$, integration by parts in \eqref{eq:coeff} and $\xi_i=2^{-a_i}(k_i+y_i)$ yield
\begin{align*}
 |c_{j,\vec k}^{\vec a,\vec u}|&\lesssim_M\prod_{i=1}^m(1+|u_i|)^{-2M}\,2^{\sum_{i=1}^m {d}a_i}\sum_{\substack{\vec\nu\in(\N^{d})^m\\|\nu_i|\leq2M,\ 1\leq i\leq m}}\prod_{i=1}^m 2^{-a_i|\nu_i|}\int_{Q_{\vec a,\vec k}}\left|\prod_{i=1}^m\partial_i^{\nu_i}U_{j,\vec a}(\vec\xi)\right|\,\mathrm d\vec\xi\\
 &\lesssim_M\prod_{i=1}^m(1+|u_i|)^{-2M}\,2^{\sum_{i=1}^m({d}-s_i)a_i}\int_{Q_{\vec a,\vec k}} G_{j,\vec a}(\vec\xi)\,\mathrm d\vec\xi.
\end{align*}
Squaring and applying Cauchy--Schwarz on $Q_{\va,\vk}$ gives
\begin{align}
 |c_{j,\vk}^{\va,\vu}|^2
 &\lesssim_M\prod_{i=1}^m(1+|u_i|)^{-4M}\,2^{2\sum_{i=1}^m({d}-s_i)a_i}
 |Q_{\va,\vk}|\int_{Q_{\va,\vk}}G_{j,\va}^2\,\mathrm d\vec\xi\notag\\
 &\lesssim_M\prod_{i=1}^m(1+|u_i|)^{-4M}\,2^{\sum_{i=1}^m({d}-2s_i)a_i}
 \int_{Q_{\va,\vk}}G_{j,\va}^2\,\mathrm d\vec\xi ,\label{eq:critcell}
\end{align}
since $|Q_{\va,\vk}|=4^{m{d}}2^{-{d}\sum_{i=1}^m a_i}$.
For $\vec\xi\in Q_{\va,\vk}$, the cube $I_{a_i,k_i}$ lies in $B(\xi_i,5\sqrt {d}\,2^{-a_i})$. By the definition of the maximal operator in $\R^{d}$,
\[
 \mu_i(I_{a_i,k_i})\leq |B(\xi_i,5\sqrt {d}\,2^{-a_i})|\M\omega_i(\xi_i)\lesssim 2^{-{d}a_i}\M\omega_i(\xi_i).
\]
Since $\theta_i>0$ and $\sum_{i=1}^m\theta_i=1$,
\[
 \min_{1\leq i\leq m}\mu_i(I_{a_i,k_i})
 \leq\prod_{i=1}^m\mu_i(I_{a_i,k_i})^{\theta_i} \lesssim 2^{-{d}\sum_{i=1}^m\theta_i a_i}\prod_{i=1}^m(\M\omega_i(\xi_i))^{\theta_i}.
\]
Inserting the bound for $\min_i\mu_i(I_{a_i,k_i})$ and \eqref{eq:critcell} into \eqref{eq:critenergy}, we obtain the weighted energy estimate by bounded overlap and \eqref{eq:critimbalanceenergy}:
\begin{align}\label{eq:critweightedenergy}
 \norm{W_{j,\vec a,\vec t,\vec u}}_p&\lesssim_M
 \prod_{i=1}^m\big((1+|u_i|)^{-2M}\norm{f_{i,j,t_i}}_2\big)\notag\\
&\quad\cdot d_{\va}
 \left(\int_{D_{\vec t}}G_{j,\vec a}^2\prod_{i=1}^m(\M\omega_i)^{\theta_i}\,\mathrm d\vec\xi\right)^{1/2}.
\end{align}
\proofdirection{A common integrable weight}
Taking the square root in \eqref{eq:critenergy} changes the power of two from \eqref{eq:critimbalanceenergy} to $d_{\va}$ in \eqref{eq:criticalK}. The densities $\omega_i$ and domain $D_{\vec t}$ are independent of $\va$. To dominate all products in \eqref{eq:critweightedenergy}, set
\[
 \Omega_{j,\vec t}\coloneqq\sum_{\vec\theta\in\Theta}\prod_{i=1}^m(\M\omega_i)^{\theta_i}\quad\text{and}\quad E_{\vec a}\coloneqq\left(\int_{D_{\vec t}}G_{j,\vec a}^2\Omega_{j,\vec t}\,\mathrm d\vec\xi\right)^{1/2}.
\]
For $\omega\geq0$ with $\int_{\R^{d}}\omega=1$, $0<{\tau}<1$, and $0<|E|<\infty$, the weak $(1,1)$ bound gives
\begin{align*}
 \int_E(\M\omega)^{\tau}\,\mathrm dx
 &={\tau}\int_0^\infty\lambda^{{\tau}-1}|E\cap\{\M\omega>\lambda\}|\,\mathrm d\lambda\\
 &\lesssim {\tau}|E|\int_0^{1/|E|}\lambda^{{\tau}-1}\,\mathrm d\lambda
 +{\tau}\int_{1/|E|}^\infty\lambda^{{\tau}-2}\,\mathrm d\lambda
 =\frac{|E|^{1-{\tau}}}{1-{\tau}}.
\end{align*}
Take ${\tau}=\kappa\theta_i$ on $B_i=B(0,C2^{-t_i})$. We have $0<\kappa\theta_i<1$ and $1-\kappa\theta_i\geq\kappa\eta/2$. The weak $(1,1)$ integral bound with $E=B_i$ gives
\[
 \left(\int_{B_i}(\M\omega_i)^{\kappa\theta_i}\,\mathrm d\xi_i\right)^{1/\kappa}\lesssim |B_i|^{1/\kappa-\theta_i}\lesssim 2^{-{d}t_i(1/\kappa-\theta_i)}.
\]
Since $\kappa>1$ and $D_{\vec t}=\prod_{i=1}^m B_i$, Fubini and the triangle inequality in $L^\kappa$ give
\begin{align}
 \norm{\Omega_{j,\vec t}}_{L^\kappa(D_{\vec t})}^{1/2}
 &\leq\left(\sum_{\vec\theta\in\Theta}
 \prod_{i=1}^m\left(\int_{B_i}(\M\omega_i)^{\kappa\theta_i}\,\mathrm d\xi_i\right)^{1/\kappa}\right)^{1/2}\notag\\
 &\lesssim\max_{\vec\theta\in\Theta}
 \prod_{i=1}^m 2^{-{d}t_i(1/\kappa-\theta_i)/2}
 \leq 2^{-b\sum_{i=1}^m t_i},
 \qquad b={d}\eta/4 .\label{eq:commonweight}
\end{align}
Here $|\Theta|\leq m(m-1)+1$, and $\eta$ stays positive on compact subsets of \eqref{eq:face}.

\proofdirection{Summation in the resolution indices}
Recall $d_{\va}$ from \eqref{eq:criticalK}. For the Besov norm, $\varepsilon=0$ and $s_i=s_i^0$. Applying H\"older, \eqref{eq:commonweight}, and \eqref{eq:critblockG} to each block before taking the sequence quasi-norm gives, even for $q<1$,
\begin{align}
 E_{\va}
 &\leq\norm{G_{j,\va}}_{L^{r_0}(D_{\vec0})}
      \norm{\Omega_{j,\vec t}}_{L^\kappa(D_{\vec t})}^{1/2} \lesssim 2^{-b\sum_{i=1}^m t_i}
    2^{\sum_{i=1}^m s_i^0a_i}\norm{U_{j,\va}}_{L^{r,\infty}},\label{eq:critbesovenergy}\\
 \text{and}\quad \norm{(w_{\va}E_{\va})_{\va\in\mathcal A(\vec t)}}_{\ell^q}
 &\lesssim 2^{-b\sum_{i=1}^m t_i}
    \mathcal B_{X,q,w}(\sigma_j)
 =2^{-b\sum_{i=1}^m t_i}A_j .\label{eq:critgrouped}
\end{align}
For the Sobolev and pointwise norms ($q\geq2$), the measure $\mu$ is independent of $\va$:
\[
 \mathrm d\mu(\vec\xi)=\boldsymbol1_{D_{\vec t}}(\vec\xi)\Omega_{j,\vec t}(\vec\xi)\,\mathrm d\vec\xi\quad\text{and}\quad E_{\va}=\norm{G_{j,\va}}_{L^2(\mu)}.
\]
Minkowski's inequality in $\ell^{q/2}$ for finite $q$, or the supremum inside the integral for $q=\infty$, and H\"older's inequality with $2/r_0+1/\kappa=1$ give
\begin{align}\label{eq:critmeasuregain}
 \norm{(w_{\va}E_{\va})_{\va\in\mathcal A(\vec t)}}_{\ell^q}
 &\leq\left(\int_{D_{\vec t}}\norm{(w_{\va}G_{j,\va})_{\va\in\mathcal A(\vec t)}}_{\ell^q}^{2}\Omega_{j,\vec t}\,\mathrm d\vec\xi\right)^{1/2}\notag\\
 &\leq\big\|\norm{(w_{\va}G_{j,\va})_{\va\in\mathcal A(\vec t)}}_{\ell^q}\big\|_{L^{r_0}(D_{\vec0})}
       \norm{\Omega_{j,\vec t}}_{L^\kappa(D_{\vec t})}^{1/2}
 \notag\\
 &\lesssim A_j2^{-b\sum_{i=1}^m t_i}.
\end{align}
\eqref{eq:critmeasuregain} follows from \eqref{eq:commonweight} and either \eqref{eq:critsquareG} for Sobolev norms or \eqref{eq:critweightedG} for $\mathcal T$. For $\mathcal B$, the weighted sequence estimate is \eqref{eq:critgrouped}. In each case \eqref{eq:seqexact} with sequence $d_{\va}E_{\va}$ and weights $w_{\va}/d_{\va}$ gives
\begin{equation}\label{eq:critbesovembed}
 \norm{(d_{\va}E_{\va})_{\va\in\mathcal A(\vec t)}}_{\ell^p}
 \leq\norm{(d_{\va}/w_{\va})_{\va\in\mathcal A(\vec t)}}_{\ell^v}
 \norm{(w_{\va}E_{\va})_{\va\in\mathcal A(\vec t)}}_{\ell^q} \lesssim K A_j2^{-b\sum_{i=1}^m t_i}.
\end{equation}
Now $\prod_i(\M\omega_i)^{\theta_i}\leq\Omega_{j,\vec t}$. Taking the $\ell^p$ quasi-norm in \eqref{eq:critweightedenergy} and using \eqref{eq:critbesovembed} proves \eqref{eq:noncentralfinal}.
\end{proof}

\subsection[Proof of Lemma~\ref*{lem:criticallower110}]{\texorpdfstring{Proof of \Lemref{lem:criticallower110}}{Proof of Lemma~\ref*{lem:criticallower110}}}\label{sec:criticalgridproof}
The full lattice gives the lower bounds in \eqref{eq:criticallowerSob110} and \eqref{eq:criticallower110} for $\mathcal B$ and for $\mathcal T$ when $q\geq2$. For $\mathcal T$ with $q<2$, disjoint frequency strips give the lower bound $H_2(w)$ in \eqref{eq:criticallower110} with the same test functions.
\begin{proof}[Proof of \Lemref{lem:criticallower110}]
Fix $0<q\leq\infty$ and weights satisfying $D^{-1}\leq w_{k+1}/w_k\leq D$. Take $S=(m-1){d}/2$, $0<{\mu}<\min\{1,q\}$, and $L\in\mathbb N$ with $2L>S+\log_2 D+{d}/{\mu}+2$. Set
\[
 \vartheta=(-\Delta)^L\vartheta_0,\qquad
 0\leq\vartheta_0\in C_c^\infty((0,1/4)^{d}),\quad\text{and}\quad \vartheta_0\ne0.
\]
Since $\check\vartheta(x)=(2\pi|x|)^{2L}\check\vartheta_0(x)$ and $\check\vartheta_0(0)>0$, choose $E=\{x:c\leq|x|\leq2c\}$ with $\inf_E|\check\vartheta|>0$. Fix $\vec f=(g,\ldots,g)$, where $\widehat g\in C_c^\infty((1/2,5/2)^{d})$ equals one on $[3/4,9/4]^{d}$. This choice is independent of the parameters, scales, and signs. For $R=4^l$, $l\geq1$, let $\Lambda_R=\{R,\ldots,2R-1\}^{d}$ and set
\begin{equation}\label{eq:critgrid}
 \tau_R(\vec\xi)\coloneqq R^{-(m-1){d}/2}\sum_{\vk\in\Lambda_R^m}
 e_{l,k_1+\cdots+k_m}\prod_{i=1}^m\vartheta(R\xi_i-k_i).
\end{equation}
Here $e_{l,z}$ are independent Rademacher signs indexed by the scale and the sum $z$. For finitely supported $b_l\geq0$, let $V_e=\sum_{l\geq1} b_l\tau_{4^l}$.

\proofdirection{Lattice multiplicities and the operator lower bound}
For fixed $R$, the cubes $B_{R,k}=R^{-1}(k+[-1/4,1/4]^{d})$ are disjoint. At most one summand of \eqref{eq:critgrid} is nonzero on each product cube. Fixing $z,k_1,\ldots,k_{m-1}$ determines $k_m$. For $d_z\coloneqq\#\{\vk\in\Lambda_R^m:\sum_{i=1}^m k_i=z\}$,
\[
 \norm{\tau_R}_\infty\lesssim R^{-(m-1){d}/2},\quad \sum_{z\in\Z^{d}}d_z=R^{m{d}},\quad d_z\leq R^{(m-1){d}},\quad\text{and}\quad \#\{z:d_z>0\}\leq(m(R-1)+1)^{d}.
\]
By Cauchy--Schwarz,
\[
 m^{-{d}}R^{(2m-1){d}}\leq\frac{R^{2m{d}}}{(m(R-1)+1)^{d}}\leq\sum_{z\in\Z^{d}} d_z^2\leq R^{m{d}}\max_{z\in\Z^{d}} d_z\leq R^{(2m-1){d}}.
\]
Since $\widehat f_i=1$ on every cube $B_{R,k_i}$ in \eqref{eq:critgrid}, the substitution $t_i=R\xi_i-k_i$ in \eqref{eq:operator} gives
\begin{equation}\label{eq:critexact}
 T_{\tau_R}(f_1,\ldots,f_m)(x)=R^{-(m-1){d}/2-m{d}}\check\vartheta(x/R)^m\sum_{\substack{z\in\Z^{d}\\d_z>0}} e_{l,z}d_z e^{2\pi i z\cdot x/R}.
\end{equation}
Write $R_l=4^l$ and $d_{l,z}=d_z$ at scale $R_l$. Khintchine's inequality for $\sum_l b_l T_{\tau_{R_l}}(\vec f)$ and \eqref{eq:critexact} give
\[
 \E_e|T_{V_e}(\vec f)(x)|^p
 \gtrsim_p\left(\sum_{l\geq1}\sum_{z\in\Z^{d}} b_l^2 R_l^{-2(S+m{d})}|\check\vartheta(x/R_l)|^{2m}d_{l,z}^2\right)^{p/2}.
\]
Restricting to the terms with $R=4^l$ on $RE$ and substituting $x=Ry$, we obtain
\begin{align*}
 \E_e\int_{RE}|T_{V_e}(\vec f)(x)|^p\,\mathrm dx
 &\gtrsim b_l^p R^{{d}-p(S+m{d})}
 \left(\sum_{z\in\Z^{d}} d_z^2\right)^{p/2}\int_E|\check\vartheta(y)|^{mp}\,\mathrm dy\\
 &\gtrsim b_l^p R^{{d}-p(S+m{d})+p(2m-1){d}/2} =b_l^p R^{{d}-pm{d}/2}=b_l^p .
\end{align*}
Since $S=(m-1){d}/2$ and $mp=2$, summing over the disjoint sets $4^lE$ before selecting signs gives
\begin{equation}\label{eq:critlower}
 \E_e\norm{T_{V_e}(\vec f)}_p^p
 \geq\sum_{l=1}^\infty\E_e\int_{4^lE}|T_{V_e}(\vec f)(x)|^p\,\mathrm dx
 \gtrsim\sum_{l=1}^\infty b_l^p.
\end{equation}
Combining the uniform bound on each $\tau_R$ with \eqref{eq:critlower} gives
\begin{equation}\label{eq:gridlowerfinal}
 \norm{V_e}_{\infty}\lesssim\sum_{l=1}^\infty b_l4^{-lS}
 \quad\text{and}\quad
 \sup_e\norm{T_{V_e}(\vec f)}_p\gtrsim\norm{(b_l)}_{\ell^p}.
\end{equation}
The symbol bounds below hold for all signs and all subsums of \eqref{eq:critgrid}.

To normalize the test once, choose $h\in\Z$ with $2^{h-1}<\sqrt{m{d}}\leq2^h$. For any such grid sum $V$ set
\[
 V^{(h)}(\vec\xi)\coloneqq V(2^h\vec\xi)
 \quad\text{and}\quad f(x)\coloneqq2^{-h{d}/2}g(2^{-h}x)/\norm g_2.
\]
Since $\supp V\subseteq(1,2)^{m{d}}$, $V^{(h)}$ is supported in $\{1/2<|\vec\xi|<2\}$. The localization index shifts from $j$ to $j+h$. By $1/p=m/2$,
\[
 \sup_{j\in\Z}\mathcal N(V^{(h)}(2^j\cdot)\psi)=\sup_{j\in\Z}\mathcal N(V(2^j\cdot)\psi)
 \quad\text{and}\quad
 \norm{T_{V^{(h)}}(f,\ldots,f)}_p=\norm g_2^{-m}\norm{T_V(\vec f)}_p.
\]
Thus $\norm f_2=1$ independently of the grid.
\proofdirection{The Besov estimate}
Since $\supp\tau_R\subsetneq(1,2)^{m{d}}$, only a fixed finite set $\mathcal J_0$ of dilations meets the cutoff. In particular $2^{\pm j}$ is bounded on $\mathcal J_0$. For $R=4^l$ and $j\in\mathcal J_0$, every subsum of \eqref{eq:critgrid} satisfies
\begin{equation}\label{eq:commonweightgrid}
 \|\Delta_{\va}[\tau_R(2^j\cdot)\psi]\|_r
 \lesssim_L R^{-S}\prod_{i=1}^m 2^{-2L|a_i-2l|}.
\end{equation}
Let $I=\{i:a_i\leq2l\}$, $J=\{i:a_i>2l\}$, and $D_i=(-\Delta_{\xi_i})^L$. Replace $\vartheta$ by $\vartheta_0$ for $i\in I$ in $\tau_R(2^j\cdot)$ to obtain $P$. Then
\[
 \tau_R(2^j\cdot)=(2^jR)^{-2L|I|}\prod_{i\in I}D_iP\quad\text{and}\quad\Delta_{a_i}^{(i)}=2^{-2La_i}K_{a_i}^{(i)}D_i\quad(i\in J),
\]
where the kernels of $K_{a_i}^{(i)}$ are dilates of a fixed Schwartz function since $a_i>2l$ on $J$. For each subsum indexed by $\mathcal K_l\subseteq\Lambda_R^m$, set $\mathcal C_{l,j}=\bigcup_{\vk\in\mathcal K_l}\prod_{i=1}^m2^{-j}B_{R,k_i}$. The disjoint rectangles give $|\partial_J^\lambda P|\lesssim_L R^{-S+2L|J|}\boldsymbol1_{\mathcal C_{l,j}}$ for $|\lambda_i|\leq2L$ in each variable $i\in J$. The product rule in the variables of $J$ and integration by parts in the variables of $I$ transfer the derivatives in $I$ to $\psi$ and the convolution kernel. A kernel derivative of order $h\leq2L$ costs at most $2^{a_i h}\leq2^{2La_i}$. Consequently, for arbitrary $B>{d}$,
\begin{align*}
 |\Delta_{\va}[\tau_R(2^j\cdot)\psi](\vec\xi)|
 &\lesssim_{L,B} R^{-S}\prod_{i\in I}(2^{a_i}/R)^{2L}\prod_{i\in J}(R/2^{a_i})^{2L}\\
 &\quad\cdot\int_{\mathcal C_{l,j}}\prod_{i=1}^m2^{{d}a_i}(1+2^{a_i}|\xi_i-y_i|)^{-B}\,\mathrm d\vec y.
\end{align*}
Young's inequality and $|\mathcal C_{l,j}|\lesssim1$ give \eqref{eq:commonweightgrid}.
By \eqref{eq:commonweightgrid}, $w_{k(\va)}\leq w_{2l}D^{|k(\va)-2l|}$, and $\sum_{i=1}^m s_i^0=S$, we obtain
\begin{align}
 w_{k(\va)}2^{\sum_{i=1}^m s_i^0a_i}\norm{\Delta_{\va}[V_e(2^j\cdot)\psi]}_r
 &\lesssim\sum_{l=1}^\infty w_{2l}b_l D^{|k(\va)-2l|}
 2^{\sum_{i=1}^m[s_i^0(a_i-2l)-2L|a_i-2l|]}\notag\\
 &\leq\sum_{l=1}^\infty w_{2l}b_l 2^{-\sum_{i=1}^m|a_i-2l|}.\label{eq:critgridconvolution}
\end{align}
Here $|k(\va)-2l|\leq\sum_i|a_i-2l|$ and $2L-\max_{1\leq i\leq m}s_i^0-\log_2 D>1$. The convolution on $\Z^m$ has masses $w_{2l}b_l$ at $(2l,\ldots,2l)$. For $0<q<1$, subadditivity of the $q$th power bounds the $\ell^q$ quasi-norm of the convolution in \eqref{eq:critgridconvolution} by
\[
 \sum_{l\geq1}(w_{2l}b_l)^q\left(\sum_{h\in\Z}2^{-q|h|}\right)^m\lesssim_q \norm{(w_{2l}b_l)_{l\geq1}}_{\ell^q}^q.
\]
Young's inequality on $\Z^m$ bounds the convolution in \eqref{eq:critgridconvolution} in $\ell^q$ for $1\leq q\leq\infty$. Uniformly in the signs,
\begin{equation}\label{eq:critbesovlowernorm}
 \sup_{j\in\Z}\mathcal B_{L^r,q,w}(V_e(2^j\cdot)\psi)\lesssim\norm{(w_{2l}b_l)}_{\ell^q}.
\end{equation}
For each $b$ choose the signs in \eqref{eq:gridlowerfinal}. By \eqref{eq:critbesovlowernorm} and \eqref{eq:seqexact}, for $X=L^r$ or $L^{r,\infty}$,
\[
 C(\mathcal B_{X,q,w})
 \gtrsim\sup_{\substack{b=(b_l)_{l\geq1}\\0<\#\supp b<\infty}}
 \frac{\norm{(b_l)_{l\geq1}}_{\ell^p}}{\norm{(w_{2l}b_l)_{l\geq1}}_{\ell^q}} =\norm{(w_{2l}^{-1})_{l\geq1}}_{\ell^{v_q}}\eqsim H_q(w).
\]
The ratio condition compares $w_{2l+1}$ with $w_{2l}$ and $w_0,w_1$ with $w_2$.

\proofdirection{The Sobolev constant above the boundary}
For \eqref{eq:criticallowerSob110}, fix $q=2$, ${\mu}=1/2$, and $D=2$ in the construction of the grid. Take $0<\varepsilon\leq1/2$ and $\vec s\geq0$ with $\sum_{i=1}^m s_i=S+\varepsilon$. By \eqref{eq:commonweightgrid},
\[
 2^{\sum_{i=1}^m s_i a_i}\norm{\Delta_{\va}[V_e(2^j\cdot)\psi]}_r
 \lesssim\sum_{l=1}^\infty 4^{l\varepsilon}b_l\,
 2^{\sum_{i=1}^m[s_i(a_i-2l)-2L|a_i-2l|]} \leq\sum_{l=1}^\infty 4^{l\varepsilon} b_l\,2^{-\sum_{i=1}^m|a_i-2l|},
\]
since $s_i\leq S+1/2<2L-1$. Write $V_{e,j}=V_e(2^j\cdot)\psi$. Applying \eqref{eq:productsynthesis}, Minkowski in $L^{r/2}$, and Young's inequality to the same convolution as in \eqref{eq:critgridconvolution}, we obtain
\begin{align}
 \sup_{j\in\Z}\norm{V_{e,j}}_{L^r_{\vec s}}
 &\lesssim\sup_{j\in\Z}\left\|\left(\sum_{\va\in\N^m}
 2^{2\sum_{i=1}^m s_i a_i}|\Delta_{\va}V_{e,j}|^2\right)^{1/2}\right\|_r\notag\\
 &\leq\sup_{j\in\Z}\left(\sum_{\va\in\N^m}
 2^{2\sum_{i=1}^m s_i a_i}\norm{\Delta_{\va}V_{e,j}}_r^2\right)^{1/2} \lesssim\norm{(4^{l\varepsilon}b_l)_{l\geq1}}_{\ell^2}.\label{eq:critrandomsob}
\end{align}
The constants in \eqref{eq:productsynthesis} are uniform for $0\leq s_i\leq S+1/2$. Let $N=\lfloor1/\varepsilon\rfloor$ and $b_l=N^{-1/2}\boldsymbol1_{\{1,\ldots,N\}}(l)$. Since $4^{l\varepsilon}\leq4$ for $l\leq N$,
\[
 \norm{(4^{l\varepsilon}b_l)_{l\geq1}}_{\ell^2}\leq4
 \quad\text{and}\quad
 \norm{(b_l)_{l\geq1}}_{\ell^p}=N^{1/p-1/2}\eqsim E(\varepsilon).
\]
Choose the signs in \eqref{eq:gridlowerfinal} once for this $N$. By \eqref{eq:critrandomsob} and the fixed dilation above, $\sigma_\varepsilon=c_0 V_e^{(h)}$ with a sufficiently small constant $c_0>0$ independent of $\varepsilon$ satisfies
\[
 \sup_{\substack{\vec s\geq0\\\sum_i s_i=S+\varepsilon}}\ \sup_{j\in\Z}
 \norm{\sigma_\varepsilon(2^j\cdot)\psi}_{L^r_{\vec s}}\leq1
 \quad\text{and}\quad
 \norm{T_{\sigma_\varepsilon}(f,\ldots,f)}_p\gtrsim\varepsilon^{-(m-1)/2}.
\]
This proves \eqref{eq:criticallowerSob110} on the path \eqref{eq:approach}.
\proofdirection{Pointwise sequence norms}
Return to the original $q,D$ and the associated ${\mu},L$. For $R=4^l$ let $\mathcal K_l\subseteq\Lambda_R^m$ and write $\tau_R$ for the corresponding subsum of \eqref{eq:critgrid}. For $j\in\mathcal J_0$ set $\mathcal C_{l,j}=\bigcup_{\vk\in\mathcal K_l}\prod_{i=1}^m 2^{-j}B_{R,k_i}$.
Choose $c_*>0$ with $2^jc_*\leq1/4$ for all $j\in\mathcal J_0$. Fix a box $B_*$ large enough to allow
\[
 \mathcal C_{l,j}+\prod_{i=1}^m B(0,c_*/R)\subseteq P_{l,j}\subseteq B_*.
\]
For every such measurable $P_{l,j}$ we claim that
\begin{equation}\label{eq:localizedcommonweight}
 w_{k(\va)}2^{\sum_{i=1}^m s_i^0a_i}
 |\Delta_{\va}[\tau_{4^l}(2^j\cdot)\psi](\vec\xi)|
 \lesssim w_{2l}2^{-\sum_{i=1}^m|a_i-2l|}
       [\M_1\cdots\M_m\boldsymbol{1}_{P_{l,j}}(\vec\xi)]^{1/{\mu}}.
\end{equation}
\par
To prove \eqref{eq:localizedcommonweight}, we use the kernel bound underlying \eqref{eq:commonweightgrid} with $B>{d}+{d}/{\mu}$.
For $\vec y\in\mathcal C_{l,j}$ the product of the balls $B(y_i,c_*/R)$ lies in $P_{l,j}$. Averaging over $B(\xi_i,|\xi_i-y_i|+c_*/R)$ successively in each variable gives
\[
 M(\vec\xi)\coloneqq\M_1\cdots\M_m\boldsymbol{1}_{P_{l,j}}(\vec\xi)
 \gtrsim\prod_{i=1}^m(1+R|\xi_i-y_i|)^{-{d}}.
\]
Since $R=2^{2l}$, this gives
\[
 1\lesssim M(\vec\xi)^{1/{\mu}}\prod_{i=1}^m(1+R|\xi_i-y_i|)^{{d}/{\mu}}
 \leq M(\vec\xi)^{1/{\mu}}2^{({d}/{\mu})\sum_{i=1}^m|a_i-2l|}\prod_{i=1}^m(1+2^{a_i}|\xi_i-y_i|)^{{d}/{\mu}}.
\]
Inserting the bound for $1$ in terms of $M(\vec\xi)^{1/{\mu}}$ into the kernel integral leaves integrable kernels. Since $B-{d}/{\mu}>{d}$, the remaining kernels have uniformly bounded $L^1$ norms. As in \eqref{eq:critgridconvolution}, the inequality $2L-\max_i s_i^0-\log_2D-{d}/{\mu}>1$ gives \eqref{eq:localizedcommonweight}.

For finitely supported $b_l\geq0$, set $V_e=\sum_{l=1}^\infty b_l\tau_{4^l}$. For fixed $\vec\xi$, apply the discrete convolution bound after \eqref{eq:critgridconvolution} to the masses
\[
 w_{2l}b_l[\M_1\cdots\M_m\boldsymbol1_{P_{l,j}}(\vec\xi)]^{1/{\mu}}
 \qquad(l\geq1).
\]
The kernel $2^{-\sum_i|a_i-2l|}$ is summable in $\ell^q$ when $q<1$ and in $\ell^1$ otherwise. Thus the argument applies also to quasi-norms. Raising the pointwise sequence bound to the ${\mu}$th power and using $r/{\mu}>1$ and $q/{\mu}>1$, we obtain
\begin{align}
 \mathcal T_{L^r,q,w}(V_e(2^j\cdot)\psi)
 &\lesssim \big\|\big(\M_1\cdots\M_m[(w_{2l}b_l)^{\mu}\boldsymbol1_{P_{l,j}}]\big)_{l\geq1}
 \big\|_{L^{r/{\mu}}(\ell^{q/{\mu}})}^{1/{\mu}}\notag\\
 &\lesssim\big\|\big((w_{2l}b_l)^{\mu}\boldsymbol1_{P_{l,j}}\big)_{l\geq1}
 \big\|_{L^{r/{\mu}}(\ell^{q/{\mu}})}^{1/{\mu}}\notag\\
 &=\big\|\big(w_{2l}b_l\boldsymbol1_{P_{l,j}}\big)_{l\geq1}
 \big\|_{L^r(\ell^q)}.\label{eq:localizedpointwisenorm}
\end{align}
Here we use the vector-valued maximal inequality, with the scalar supremum bound $\sup_{l\geq1}\M_i h_l\leq\M_i(\sup_{l\geq1}|h_l|)$ when $q=\infty$.

If $q\geq2$, take $\mathcal K_l=\Lambda_{4^l}^m$ and $P_{l,j}=B_*$ for each $l\geq1$. Then \eqref{eq:localizedpointwisenorm} is bounded by $C\norm{(w_{2l}b_l)}_{\ell^q}$. Exactly as for \eqref{eq:critbesovlowernorm},
\[
 C(\mathcal T_{X,q,w})\gtrsim\norm{(w_{2l}^{-1})_{l\geq1}}_{\ell^{v_q}}\eqsim H_q(w).
\]
\proofdirection{Disjoint strips for the range $0<q<2$}
Since $\mathcal T_{X,2,w}\leq\mathcal T_{X,q,w}$, we have $C(\mathcal T_{X,q,w})\leq C(\mathcal T_{X,2,w})$. For the lower bound by $H_2(w)$, we make the sets $P_{l,j}$ disjoint in $l$ for fixed $j$.
Choose $l_0\in\mathbb N$ with $4^{l_0}\geq32m$ and $64m\sum_{l\geq l_0}4^{-l}\leq1/2$. For $v=v_2$ and a finite nonempty $F\subseteq\{l\in\N:l\geq l_0\}$, set
\[
 H\coloneqq\sum_{l\in F}w_{2l}^{-v},\quad
 \delta_l\coloneqq w_{2l}^{-v}/H,\quad\text{and}\quad
 F'\coloneqq\{l\in F:4^l\delta_l\geq64m\}.
\]
The identity $p/v+p/2=1$ and the choice of $l_0$ give
\[
 w_{2l}^{-p}\delta_l^{p/2}=H^{p/v}\delta_l
 \quad\text{and}\quad
 \sum_{l\in F\setminus F'}\delta_l\leq64m\sum_{l\geq l_0}4^{-l}\leq\tfrac12.
\]
Thus $\sum_{l\in F'}\delta_l\geq1/2$ and $\sum_{l\in F'}\delta_l/8\leq1/8$.
Choose disjoint half-open intervals $I_l\subseteq[3m/2-1/16,3m/2+1/16]$ of length $\delta_l/8$ for $l\in F'$. We retain only sums in the concentric halves $I_l^*$ to leave room for the enlargement required in \eqref{eq:localizedcommonweight}. With $R=4^l$, $z=\sum_{i=1}^m k_i$, and the superscript $(1)$ denoting the first coordinate, set
\[
 \mathcal K_l=\{\vk\in\Lambda_R^m:z^{(1)}/R\in I_l^*\}
 \quad\text{and}\quad
 P_{l,j}=\{\vec\xi\in B_*:2^j\textstyle\sum_{i=1}^m\xi_i^{(1)}\in I_l\}.
\]
For $\vk\in\mathcal K_l$ and $\vec\xi\in\prod_{i=1}^m\big(2^{-j}B_{R,k_i}+B(0,c_*/R)\big)$,
\[
 \left|2^j\sum_{i=1}^m\xi_i^{(1)}-z^{(1)}/R\right|
 \leq\frac{m(1/4+2^jc_*)}R\leq\frac{\delta_l}{128}<\frac{\delta_l}{32}
 \leq\operatorname{dist}(z^{(1)}/R,\partial I_l).
\]
Thus for fixed $j$ the sets $P_{l,j}$ are disjoint and contain the required enlargements. We use disjointness only after applying the maximal inequality in \eqref{eq:localizedpointwisenorm}.

For a lower bound, count only those $z$ with $|z^{(h)}/R-3m/2|\leq1/16$ for $2\leq h\leq {d}$. The interval $RI_l^*$ for $z^{(1)}$ has length $R\delta_l/16$ and each remaining coordinate interval has length $R/8$. Since $R\delta_l\geq64m$ and $R\geq32m$, these intervals contain at least $R\delta_l/32$ and $R/16$ integers, respectively. For each of the $\gtrsim\delta_l R^{d}$ resulting $z$, choose $k_1,\ldots,k_{m-1}$ with $|k_i^{(h)}-3R/2|\leq R/(16m)$ ($1\leq h\leq {d}$). There are $\gtrsim R^{(m-1){d}}$ choices, and $k_m=z-\sum_{i=1}^{m-1}k_i$ satisfies
\[
 |k_m^{(h)}-3R/2|\leq R/16+(m-1)R/(16m)<R/8,
\]
hence $k_m\in\Lambda_R$. The multiplicities $d_z=\#\{\vk\in\mathcal K_l:\sum_i k_i=z\}$ thus satisfy
\[
 \sum_{z\in\Z^{d}}d_z^2\gtrsim\delta_l R^{d}\big(R^{(m-1){d}}\big)^2=\delta_l R^{(2m-1){d}}.
\]
Take $b_l=w_{2l}^{-1}\boldsymbol1_{F'}(l)$ and $\mathcal K_l=P_{l,j}=\varnothing$ outside $F'$. By disjointness,
\[
 \norm{(w_{2l}b_l\boldsymbol1_{P_{l,j}})_{l\geq1}}_{\ell^q}
 =\boldsymbol1_{\bigcup_{l\in F'}P_{l,j}}\leq\boldsymbol1_{B_*}.
\]
Hence \eqref{eq:localizedpointwisenorm} is bounded by a constant times $|B_*|^{1/r}$. For the restricted grid use \eqref{eq:critexact} with multiplicities $d_{l,z}$. Khintchine's inequality for the entire $V_e$ and the restricted count give, with $R_l=4^l$,
\begin{align*}
 \E_e\int_{R_lE}|T_{V_e}(\vec f)(x)|^p\,\mathrm dx
 &\gtrsim b_l^p R_l^{{d}-p(S+m{d})}\left(\sum_{z\in\Z^{d}}d_{l,z}^2\right)^{p/2}\int_E|\check\vartheta(y)|^{mp}\,\mathrm dy\\
 &\gtrsim b_l^p\delta_l^{p/2} R_l^{{d}-pm{d}/2}=b_l^p\delta_l^{p/2}.
\end{align*}
Summing over the disjoint annuli and then selecting one sign family, with $\vec f$ fixed on every annulus, gives
\[
 \sup_e\norm{T_{V_e}(\vec f)}_p^p
 \geq\E_e\norm{T_{V_e}(\vec f)}_p^p
 \gtrsim\sum_{l\in F'}w_{2l}^{-p}\delta_l^{p/2}
 =H^{p/v}\sum_{l\in F'}\delta_l\geq\tfrac12 H^{p/v}.
\]
Together with \eqref{eq:localizedpointwisenorm}, this gives $C(\mathcal T_{X,q,w})\gtrsim H^{1/v}$ uniformly in $F$.
Let the finite sets $F$ exhaust $\{l\in\mathbb N:l\geq l_0\}$. By $w_k^{-1}\leq D^{2l_0}/w_{2l_0}$ for $0\leq k<2l_0$ and $w_{2l+1}^{-1}\leq D/w_{2l}$ for $l\geq l_0$,
\[
 C(\mathcal T_{X,q,w})\gtrsim\norm{(w_{2l}^{-1})_{l\geq l_0}}_{\ell^v}\eqsim H_2(w).
\]
\proofdirection{Passage to a fixed multiplier}
Suppose the relevant $H_q(w)$ or $H_{\max\{q,2\}}(w)$ is infinite. To apply \Lemref{lem:fixedsymbol}, we choose finite grids with $\norm{V_e}_\infty+\sup_{j\in\Z}\mathcal N(V_e(2^j\cdot)\psi)$ bounded and $\norm{T_{V_e}(g,\ldots,g)}_p\to\infty$, where $\mathcal N$ is the corresponding norm in \eqref{eq:commonweightnorms} with $X=L^r$.
\proofcase{1}{$\inf_{k\geq0} w_k>0$}
For $\mathcal B$ at any $q$, or $\mathcal T$ at $q\geq2$, $H_q(w)=\infty$. By \eqref{eq:seqexact} and the ratio condition, choose finite sequences on the full grids with
\[
 \norm{(w_{2l}b_l)}_{\ell^q}=1\quad\text{and}\quad\norm{(b_l)}_{\ell^p}\longrightarrow\infty.
\]
For $\mathcal T$ at $q<2$, take $F$ increasing with $H\to\infty$ and use the strips with $b_l=w_{2l}^{-1}\boldsymbol1_{F'}(l)$. In both cases $\sup_{l\geq1} b_l\leq(\inf_{k\in\N}w_k)^{-1}$.
\proofcase{2}{$\inf_{k\geq0} w_k=0$}
By the ratio condition, choose $l_1<l_2<\cdots$ with $w_{2l_j}\leq2^{-j}$. Take $P_{l,j}=B_*$ in \eqref{eq:localizedpointwisenorm}, valid also for $q<2$. For $b_l=\boldsymbol1_{\{l_1,\ldots,l_N\}}(l)$, the full grids satisfy, by \eqref{eq:critbesovlowernorm}, \eqref{eq:localizedpointwisenorm}, and \eqref{eq:critlower},
\[
 \norm{(w_{2l}b_l)}_{\ell^q}\leq\norm{(2^{-j})_{j\geq1}}_{\ell^q}<\infty
 \quad\text{and}\quad\sup_e\norm{T_{V_e}(g,\ldots,g)}_p\gtrsim N^{1/p}.
\]
In either case select signs for each finite sum. Since $\sup_l b_l\lesssim_w1$,
\[
 \norm{V_e}_\infty\lesssim_w\sum_{l\geq1}4^{-l(m-1){d}/2}<\infty.
\]
The supports of $V_e$ and $\prod_i\widehat g(\xi_i)$ lie in $\sqrt{m{d}}/2\leq|\vec\xi|\leq5\sqrt{m{d}}/2$. \Lemref{lem:fixedsymbol}, applied with tests $g/\norm g_2$, $Y=L^p$, and the corresponding strong norm $\mathcal N$ in \eqref{eq:commonweightnorms}, yields one $\sigma\in C^\infty\cap C_0$ with $\sum_{j\in\Z}\mathcal N(\sigma(2^j\cdot)\psi)<\infty$. The dilated tests in \eqref{eq:fixedtestend} give the infinite operator norm.
\end{proof}

\Needspace{4\baselineskip}
\smallskip
\noindent{\bf Funding }
Not applicable.
\smallskip

\noindent{\bf Data Availability} This manuscript has no associated data.

\smallskip
\noindent{\bf\Large Declarations}\par
\nopagebreak[4]

\noindent\textbf{Conflicts of Interest}\space The author declares no conflicts of interest.

\medskip
\Needspace{20\baselineskip}
\noindent\textbf{AI Use}\par
\noindent\textit{Research questions.} Drawing on years of research in multilinear harmonic analysis, the author formulated the research objectives of this paper and developed the historical account and motivation in \Secref{sec:intro}. With \Probref{prob:original} and \Probref{prob:lorentz} of Grafakos and Park as motivation, the author studied the sharp product Sobolev regularity conditions, the obstructions to isotropic Lorentz--Sobolev estimates, and the dependence of the best constants on the distance to the critical total order.

\smallskip
\noindent\textit{Assistance with the proofs.} The author used OpenAI's ChatGPT and Codex to explore proof strategies and develop and draft parts of the mathematical arguments. In \Secref{sec:aux}, these tools assisted with the subset inequalities equivalent to \eqref{eq:local}, the choice of the interpolation parameter in \eqref{eq:newparameter}, and the treatment of the factors with $p_i=\infty$. In \Secref{sec:counterexamples} and \Secref{sec:isotropic}, they assisted with the lattice and quadratic-phase constructions, the assembly of a fixed multiplier in \eqref{eq:fixedassembly}, and the counterexamples at the critical Lorentz--Sobolev index, including the distinction between strong and weak type. In \Secref{sec:critical}, they assisted with the upper and lower estimates for the best constants.

\smallskip
\noindent\textit{Calculations and exposition.} ChatGPT and Codex helped check the exponential sum in \eqref{eq:chirpgauss}, the Lorentz norm estimate in \eqref{eq:outside_lorentz}, and the randomization in \eqref{eq:critlower}. They also assisted with the sequence identity \eqref{eq:seqexact}, the comparison of \eqref{eq:gridlowerfinal} with \eqref{eq:critrandomsob}, and the checks of the intermediate estimates and exponent conditions. The author used these tools to assist with reference checking, the organization of the auxiliary lemmas and their proofs, the local restatement of notation, and the revision of the English exposition and LaTeX.

\smallskip
\noindent\textit{Author responsibility.} The author takes full responsibility for the manuscript, including the verification of all mathematical statements and proofs.

\end{document}